\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[a4paper,textwidth=148mm,textheight=231mm,centering,headsep=7mm]{geometry}
\usepackage{microtype,enumitem,booktabs}
\usepackage[dvipsnames]{xcolor}
\definecolor{ink}{RGB}{26,52,87}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,breaklinks=true,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Boston's unramified Fontaine-Mazur conjecture for positive characteristic coefficients},pdfauthor={Yufan Luo},pdfpagelayout=OneColumn}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)},itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\A}{\mathbf A}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Cyc}{\mathscr C}
\newcommand{\DD}{\mathscr D}
\newcommand{\XX}{\mathscr X}
\newcommand{\YY}{\mathscr Y}
\newcommand{\LL}{\mathscr L}
\newcommand{\GG}{\mathcal G}

\newcommand{\TT}{\mathbb T}
\newcommand{\UU}{\mathcal U}
\newcommand{\mm}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\bb}{\mathfrak b}
\newcommand{\eps}{\epsilon}
\newcommand{\rhobar}{\overline{\rho}}
\newcommand{\Wbar}{\overline W}

\newcommand{\wt}{\widetilde}

\newcommand{\htens}{\mathbin{\widehat{\otimes}}}
\newcommand{\rowrad}{\mathfrak u}

\newcommand{\free}{\mathcal F}
\newcommand{\sa}{\mathrm{sa}}

\newcommand{\Rfree}{\mathcal R}

\newcommand{\sA}{\mathscr A}

\newcommand{\Ac}{A_{\mathrm c}}
\newcommand{\At}{A_{\mathrm t}}
\newcommand{\Aa}{A_{\mathrm{all}}}
\newcommand{\GalQ}{G_{\Q}}

\newcommand{\vpi}{\varpi}
\newcommand{\restr}[2]{#1\vert_{#2}}

\newcommand{\ol}{\overline}

\newcommand{\sspart}{\mathrm{ss}}

\newcommand{\Hc}{H_{\mathrm c}}
\newcommand{\triv}{\mathbf 1}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Mat}{M}
\DeclareMathOperator{\charp}{char}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}

\DeclareMathOperator{\GSp}{GSp}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Tor}{Tor}

\DeclareMathOperator{\ad}{ad}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Art}{Art}

\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\HT}{HT}

\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\St}{St}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\proofstep}[2]{\par\addvspace{.55\baselineskip}%
  \noindent\textit{Step #1. #2.}\enspace\ignorespaces}
\newcommand{\firststep}[1]{\textit{Step 1. #1.}\enspace\ignorespaces}

\title[Boston's unramified Fontaine-Mazur conjecture]%
{Boston's unramified Fontaine-Mazur conjecture for\\
 positive characteristic coefficients}
\author{Yufan Luo}
\address{Shanghai Institute for Mathematics and Interdisciplinary Sciences
(SIMIS), Shanghai 200433,~China}
\address{Research Institute of Intelligent Complex Systems,
Fudan University, Shanghai 200433,~China}
\email{yufanluo@hotmail.com}
\date{}
\subjclass[2020]{11F80, 11R32}
\keywords{Unramified Fontaine--Mazur conjecture, Galois representations,\newline
deformation rings}

\begin{document}
\begin{abstract}
Let \(K\) be a number field, let \(p\) be a prime number and let \(S\)
be a finite set of primes of \(K\) containing no prime above \(p\).
Let \(G_{K,S}\) be the Galois group of the maximal extension of
\(K\) unramified outside \(S\).
Let \(A\) be a complete Noetherian commutative local ring of
positive characteristic with finite residue field of characteristic
\(p\). We prove that every continuous representation
\(\rho\colon G_{K,S}\to\GL_n(A)\) has finite image for any \(n\geq 1\).
This proves Boston's generalization of the unramified Fontaine--Mazur
conjecture for positive characteristic coefficients.
\end{abstract}
\maketitle
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

\subsection{Main results}\label{subsec:main}

Let \(p\) be a prime number. Let \(K\) be a number field and let
\(S\) be a finite set of primes of \(K\). Let \(G_{K,S}\) be the Galois
group of the maximal extension of \(K\) unramified outside \(S\).
Let \(\Q_p\) be the field of \(p\)-adic numbers and let
\(\ol\Q_p\) be a fixed algebraic closure of \(\Q_p\).
Let \(n\) be a positive integer. The unramified Fontaine--Mazur conjecture
\cite[Conjecture~5a]{FM95} is the following.

\begin{conjecture}\label{conj:ufm}
Suppose that \(S\) contains no prime above \(p\). Then every
continuous representation
\[
             \rho\colon G_{K,S}\longrightarrow\GL_n(\ol\Q_p)
\]
has finite image.
\end{conjecture}

By a \emph{pro-\(p\) ring} we mean a complete Noetherian commutative
local ring with finite residue field of characteristic \(p\).
Motivated by the deformation theory of Galois representations,
Boston \cite[Conjecture~2]{Bos99} proposed the following
generalization of the unramified Fontaine--Mazur conjecture.

\begin{conjecture}\label{conj:bufm}
Suppose that \(S\) contains no prime above \(p\) and \(A\) is
a pro-\(p\) ring. Then every continuous representation
\[
             \rho\colon G_{K,S}\longrightarrow\GL_n(A)
\]
has finite image.
\end{conjecture}

Our main result is the following.

\begin{theorem}\label{thm:main}
Let \(K\) be a number field, let \(p\) be a prime and let \(S\)
be a finite set of primes of \(K\) containing no prime above \(p\).
Let \(A\) be a pro-\(p\) ring of positive characteristic.
Then every continuous representation
\[
             \rho\colon G_{K,S}\longrightarrow\GL_n(A)
\]
has finite image.
\end{theorem}

Combining Theorem~\ref{thm:main} with
\cite[Theorem~1.2]{Luo26Remarks}, we obtain the following corollary.

\begin{corollary}\label{cor:equivalence}
Suppose that \(S\) contains no prime above \(p\). Then
Conjectures~\ref{conj:ufm} and~\ref{conj:bufm} are equivalent.
\end{corollary}

Let \(\OO\) be the ring of integers of a finite extension of
\(\Q_p\) with residue field \(k\).
For a continuous absolutely irreducible
representation \(\rhobar\colon G_{K,S}\to\GL_n(k)\),
denote by \(R_{\rhobar,S}^{\OO}\) its universal deformation ring
in the category of complete Noetherian local \(\OO\)-algebras
with residue field \(k\) (see~\cite{Maz89}). Then we have the
following consequence of Theorem~\ref{thm:main} and
\cite[Theorem~1.4(1)]{Luo26Remarks}.

\begin{corollary}\label{cor:deformation}
Suppose that \(S\) contains no prime above \(p\). Let
\(\rhobar\colon G_{K,S}\to\GL_n(k)\) be a continuous absolutely
irreducible representation. Then \(R_{\rhobar,S}^{\OO}\) is finite
as an \(\OO\)-module.
\end{corollary}

\subsection{Previous work}

By Kisin and Wortmann \cite[Proposition~3.2]{KW03} and Moonen
\cite[Theorem~1]{Moo19}, Conjecture~\ref{conj:ufm} follows from
the Fontaine--Mazur conjecture \cite[Conjecture~1]{FM95} and the Tate
conjecture on algebraic cycles \cite[Conjecture~1]{Tat65}. For \(n=1\), both
Conjectures~\ref{conj:ufm} and~\ref{conj:bufm} follow from class field theory.
See also Serre \cite{Ser98} on abelian \(p\)-adic representations.
Over \(\Q\), Kisin \cite{Kis09} and Pan \cite{Pan22} proved cases of
the Fontaine--Mazur conjecture for odd two-dimensional representations
with distinct Hodge--Tate weights. For the connection with \(p\)-adic
local-global compatibility, see Emerton~\cite{Eme06}.

For \(n>1\), one can already ask whether the Galois group of
the maximal everywhere unramified pro-\(p\) extension of \(K\)
admits an infinite \(p\)-adic analytic quotient
\cite[Conjecture~5b]{FM95}. By the work of Golod and Shafarevich
\cite{GS64}, the group itself may be infinite (see also
\cite[Chapter~X, \S10]{NSW08}). According to Calegari
\cite[p.~611, footnote~4]{Cal23}, Serre tried to use this construction
to find a counterexample to Conjecture~\ref{conj:ufm}.

Boston \cite{Bos92,Bos99} studied the existence of such quotients by considering
the action of automorphisms of order prime to \(p\) on unramified
pro-\(p\) extensions. For related results see Hajir \cite{Haj97},
Wingberg \cite{Win02} and Maire \cite{Mai07}. For a survey of this
approach, see Abdellatif, Pisolkar, Rougnant and Thomas \cite{APRT24}.
For example, Abdellatif and Pisolkar \cite{AP26} proved that the
Galois group of the maximal everywhere unramified pro-\(3\)
extension of \(\Q(\sqrt{-26},\sqrt{229})\) has no infinite
\(3\)-adic analytic quotient.

Hajir and Maire \cite{HM22} extended Boston's method to allow tame
ramification and nontrivial fixed points under the action of the
automorphism. Labute \cite{Lab14} used the linking numbers of the ramified
primes to study representations of the maximal pro-\(p\)
quotient of \(G_{\Q,S}\). In \cite[Theorem~1.5]{Luo25} the author proved
the following result for odd \(p\). Suppose that \(p\notin S\)
and that every finite prime \(q\in S\) satisfies \(q\not\equiv1\pmod{p^2}\) and is a
\(p\)-th power modulo every other finite prime in \(S\).
Then every continuous representation \(G_{\Q,S}\to\GL_n(\Z_p)\)
which is trivial modulo \(p\) is trivial.

For \(K=\Q\) and \(n=2\), the work of Buzzard and Taylor
\cite{BT99} and Buzzard \cite{Buz03} on modular forms of weight
one gives cases of Conjecture~\ref{conj:ufm} for odd representations.
See also Pilloni and Stroh \cite{PS16} and Calegari \cite{Cal18}.
For \(p>2\), Calegari and Geraghty
\cite[Corollary~1.6]{CG18} proved Conjecture~\ref{conj:bufm} for minimal
deformations of odd irreducible residual representations
unramified at \(p\). Deo and Wiese \cite[Corollary~1.6]{DW20}
proved cases of Conjecture~\ref{conj:bufm} for dihedral residual
representations over number fields.

Of particular relevance to this paper is the work of Allen and
Calegari \cite{AC14}. Let \(K\) be totally real and \(p>2\).
They proved Corollary~\ref{cor:deformation} if \(p>2n^2-1\)
and \(\ad^0(\rhobar|_{G_{K(\zeta_p)}})\) is absolutely
irreducible, or if \(n=2\), \(\rhobar\) is totally odd and
\(\rhobar|_{G_{K(\zeta_p)}}\) has adequate image.
Under the same hypotheses, they proved the equivalence of the
two conjectures for lifts of \(\rhobar\)
\cite[Theorem~1 and Corollary~2]{AC14}.

An earlier conjecture of Boston \cite[Conjecture~B]{Bos91} would
imply that every topologically finitely generated closed pro-\(p\)
subgroup of \(\GL_n(\F_p[[T]])\) has finite Pr\"ufer rank.
Examples of infinite rank are given by Lubotzky and Shalev
\cite[\S6]{LS94}.

For representations over local fields of positive characteristic,
B\"ockle \cite{Boc02} formulated a related finiteness conjecture
over totally real fields, motivated by the work of de Jong
\cite{dJ01} over function fields. For the finiteness of the
image of the geometric fundamental group in de Jong's conjecture,
see B\"ockle and Khare \cite{BK06} and Gaitsgory \cite{Gai07}.
Koshikawa \cite[Proposition~1.2]{Kos17} proved the analogous finiteness
result for semisimple absolutely unit-root \(p\)-adic representations
of the fundamental group of a smooth projective geometrically connected
curve over a finite field of characteristic \(p\).

The author's Ph.D. thesis \cite[Chapters~3--6]{LuoThesis}
studies both conjectures and their relation to Galois deformation
rings. In \cite[Theorems~3.1.1 and~3.4.1]{LuoThesis} the author proved
Conjecture~\ref{conj:bufm} for virtually solvable images and,
over local fields of characteristic \(p\), for \(p\)-adic analytic
images. In \cite[Theorem~6.2.1]{LuoThesis} the author showed that
Corollary~\ref{cor:deformation} for \(\OO=W(k)\) follows from
the finite image conjecture over local fields of characteristic
\(p\).

In \cite[Theorem~1.2]{Luo26Remarks} the author reduced
Conjecture~\ref{conj:bufm}, for fixed \(K,S,p,n\), to the two
cases of representations over \(\ol\Q_p\) and over
\(\ol{\F_p((T))}\). Moreover, to prove that the universal
deformation ring is finite over \(W(k)\), it suffices to show
that the representation associated to each of its
\(\ol{\F_p((T))}\)-valued points has finite image
\cite[Theorem~1.4(1)]{Luo26Remarks}.

In \cite{LuoTits} the author proved a topological Tits alternative for
linear groups over commutative profinite rings. In \cite{LuoII}
the author applied this result to Galois groups and reduced
Conjecture~\ref{conj:bufm} to the case of certain hereditarily
just infinite pro-\(p\) groups. Recently, in \cite[Corollary~1.3]{Luo26Boston}
the author proved Conjecture~\ref{conj:bufm} for odd two-dimensional
representations over \(\Q\) for every odd \(p\), without any
assumption on the residual image. The proof of this result is based
on the work of Zhang~\cite{Zha26}.

\subsection{Outline of the proof}

Following Allen and Calegari \cite{AC14}, we use ordinary deformations
and automorphic forms on definite unitary groups. The difficulty in
Theorem~\ref{thm:main} is already present when the residual
representation is trivial. In that case the residual matrices span
only the scalars, so the traces of words do not determine the
matrices of a deformation. We retain the matrices in the deformation
problem. We pass to traces on the automorphic side and compare the
two at points where the matrices span the full matrix algebra.

\proofstep{1}{Two representations with the same reduction}
Suppose that Theorem~\ref{thm:main} is false. In
\S\ref{sec:reduction} we obtain a representation over \(k[[u]]\)
with infinite image which is everywhere unramified. Its generic
fibre is absolutely irreducible even after restriction to
\(G_{K(\mu_{p^\infty})}\). We twist it by a character ramified
at one prime, induce, and adjoin a dual representation. For
\(p=2\) we also add a line. In this way we obtain a polarized
representation \(W_1\) of dimension \(N\). The character separates
the different inducing summands on the cyclotomic kernel. On the
generic fibre the algebra they span is a product \(\Ac\) of
matrix algebras, each simple module occurring once.

In \S\ref{sec:preparation} we construct an automorphic representation
giving rise to a \(p\)-adic representation \(W_0\) with the same
polarized reduction as \(W_1\). The image of the cyclotomic kernel
under \(W_0\) spans \(\Aa=\Mat_N\) on the generic fibre. We use
the potential automorphy results of \cite{BLGGT14} and the families
of \cite{Qia23}. The case \(p=2\) requires a separate argument,
which we give in Appendix~\ref{sec:dyadic}.

\proofstep{2}{The local conditions at the auxiliary primes}
Our aim is to show that \(W_1\) belongs to the support of an
ordinary Hecke algebra containing the automorphic point \(W_0\).
In \S\S\ref{sec:marked}--\ref{sec:regularity} we study the
deformation problems used to compare these points. At a split
auxiliary prime, let \(M\) be the matrix of an arithmetic
Frobenius. We require a generator of tame inertia to act by
\[
                  1+\sum_{i=0}^{N-1} b_i(M-1)^i.
\]
We keep all \(N\) coefficients as variables even when the
powers of \(M-1\) are linearly dependent. By local duality,
the annihilator of the tangent condition satisfies the
linearization of the same identity with the coefficients fixed.
Applying this observation to a square-zero extension of the
matrix algebra gives a finite set of elements of the cyclotomic
kernel which works at every precision. We use determinants and
Kummer theory to control the lifting obstructions.

\proofstep{3}{The components containing the two points}
In \S\S\ref{sec:dimension}--\ref{sec:components} we vary the
ordinary flags at the primes above \(p\). Let \(F\) be the totally
real field over which we work, \(d=[F:\Q]\) and \(D_v=[F_v:\Q_p]\).
For the reduction \(B\) of a saturated lattice in an image algebra,
the term in our dimension estimate which depends on the flags is
given, together with the contribution at infinity, by
\[
        \sum_{v\mid p}D_v\dim(B\cap\bb_v)
                    -d\,\rank(1-*\mid B).
\]
Here \(\bb_v\) is the stabilizer of a flag and \(*\) is the
adjoint involution of the residual pairing. We choose the flags
so that equality with the bound for the full algebra forces \(B\)
to contain a set of generators of that algebra. We also need
this argument for a block upper triangular algebra \(\At\)
between \(\Ac\) and \(\Aa\). It allows us to pass from the
component containing \(W_1\) in the block diagonal problem to a
specified component of the full problem. To obtain distinct
Frobenius eigenvalues at the generic points of the components,
we choose the auxiliary primes in two stages.

\proofstep{4}{The support of the Hecke algebra}
In \S\S\ref{sec:ordinary}--\ref{sec:traces} we impose the same
polynomial condition on ordinary automorphic forms and patch the
traces of words in the Galois group. We use the ordinary theory
of \cite{CHT08,Tho12,Tho15}. The cases of reducible residual
representations and of repeated Frobenius eigenvalues at auxiliary
primes have been studied in \cite{Tho15,ANT20} and \cite{MT23},
respectively.

At a point where the matrices span \(\Mat_N\), we use the trace
pairing to recover matrices over a square-zero thickening.
Proposition~\ref{prop:height} gives the lower bound
\(1+N(d+t)+sN^2\) for the dimension of the support, where \(s\)
is the number of fixed finite primes and \(t\) is the number of
auxiliary primes. This is precisely the dimension of the components
in Step~3. In \S\ref{sec:patching} we change the tame type as in
\cite{Tay08} and deduce that \(W_1\) lies in the support.
Since \(W_1\) is unramified above \(p\) and the auxiliary
coefficients vanish at \(W_1\), all its traces lie in a finite
field. Each matrix factor of \(\Ac\) occurs with multiplicity one.
Consequently the trace pairing on \(\Ac\) is nondegenerate, even
when \(p\mid N\). Pairing with a basis of group elements now shows
that \(W_1\) has finite image, a contradiction.

For Corollary~\ref{cor:equivalence} we prove a uniform assertion
about the kernel. Assuming the \(\Q_p\)-valued case of
Conjecture~\ref{conj:ufm}, reduction modulo a single power of \(p\),
depending only on \(A\), is injective on the image of every
representation over \(A\) in Conjecture~\ref{conj:bufm}
(Lemma~\ref{lem:uniform-kernel}).

\subsection{Notation and conventions}\label{subsec:notation}

\emph{Fields and primes.}
We write \(\Z,\Q\) and \(\C\) for the integers, the rational
numbers and the complex numbers, respectively. For a prime
\(\ell\), let \(\Z_\ell\) be the ring of \(\ell\)-adic integers and
\(\Q_\ell\) the field of \(\ell\)-adic numbers. We use \(\Z/m\) as shorthand
for \(\Z/m\Z\). We write \(\F_q\) for a field with \(q\) elements.
For a field \(L\), we fix an algebraic closure \(\ol L\) and
write \(G_L=\Gal(\ol L/L)\) for its absolute Galois group.
For algebraic extensions of a number field we take compatible
closures. The Galois groups carry their Krull topologies.
In the notation \(G_{L,S}\) of \S\ref{subsec:main}, \(S\) may
contain infinite primes. A real prime outside \(S\) must remain
real. Equivalently, the field defining \(G_{L,S}\) is the compositum
of the finite Galois extensions of \(L\) in which the ramification
index at each finite prime outside \(S\) is one and every real
embedding outside \(S\) extends only to real embeddings.

For a prime \(v\) of a number field \(L\) we write \(L_v\)
for the completion. At a finite prime, \(\OO_{L_v}\) is its
valuation ring, \(\mathfrak m_v\) its maximal ideal and
\(q_v=\#(\OO_{L_v}/\mathfrak m_v)\). We normalize
\(|x|_v=q_v^{-\ord_v(x)}\) with \(\ord_v\) equal to one on a
uniformizer. We write \(\OO_L\) for the ring of integers of \(L\).
If \(L\) is itself a non-Archimedean local field, \(\OO_L\)
denotes its valuation ring. For \(w\mid v\) we choose compatible
embeddings into algebraic closures of the completions. Thus
\(G_{L_v}\) is identified with a decomposition group in \(G_L\).
We write \(I_v\), or \(I_{L_v}\), for its inertia group, the kernel of the action on
the algebraic closure of the residue field. Arithmetic Frobenius
acts there by \(x\mapsto x^{q_v}\). Geometric Frobenius is its
inverse. The local reciprocity map \(\Art_{L_v}\colon L_v^\times
\to G_{L_v}^{\mathrm{ab}}\) sends a uniformizer to geometric
Frobenius modulo inertia. Here \({}^{\mathrm{ab}}\) denotes the
maximal Hausdorff abelian quotient. On inertia the notation \(\Art_{L_v}^{-1}\) means the
map to \(\OO_{L_v}^\times\) induced by abelianization and
the inverse of reciprocity on the units. We indicate when we use
arithmetic Frobenius.

\smallskip
\noindent\emph{Characters and representations.}
For \(m\geq1\), let \(\mu_m\) be the group of \(m\)-th roots
of unity, write \(\mu_m(L)\) for its subgroup in \(L\), and let \(\zeta_m\) be a primitive \(m\)-th root in
characteristic zero. We put \(i=\zeta_4\) and
\(\mu_{\ell^\infty}=\bigcup_{a\geq1}\mu_{\ell^a}\).
We write \(\mu_{\ell^\infty}(L)\) for the subgroup in \(L\).
Write \(\eps_\ell\colon G_\Q\to\Z_\ell^\times\) for the
character defined by \(g(\zeta)=\zeta^{\eps_\ell(g)}\) on
\(\mu_{\ell^\infty}\), and use the same notation for its
restrictions. We put
\[
 \eps=\eps_p,\qquad \Cyc=\Q(\mu_{p^\infty}),\qquad
 H_L=\ker(\eps|_{G_L})=G_{L\Cyc}
\]
for \(L\) algebraic over \(\Q\), where \(L\Cyc\) denotes the compositum. For a CM field \(E\), \(E^+\)
is its maximal totally real subfield. We denote complex
conjugation by \(c\), both on \(E\) and for a chosen lift of
order two to \(G_{E^+}\). We write \(w^c=c(w)\) and
\(r^c(g)=r(cgc^{-1})\) for \(g\in G_E\).
A character of a totally real field is totally odd if it takes
the value \(-1\) at every complex conjugation. For a
two-dimensional representation in odd characteristic or in
characteristic zero this means that its determinant is totally odd.

Unless we explicitly pass to an abstract group, all representations,
cochains and homomorphisms of profinite groups are continuous.
We denote the trivial character by \(\triv\) and the
characteristic function of a set \(D\) by \(\triv_D\). We write
\(V\chi=V\otimes\chi\) for a character twist and
\(V(j)=V\eps_\ell^j\) for the \(j\)-th Tate twist at the
coefficient prime \(\ell\). Our convention for Hodge--Tate weights
is \(\HT(\eps_\ell)=-1\). A bar on an integral representation
or character denotes reduction modulo the maximal ideal, without
semisimplification. We denote semisimplification by
\({}^{\sspart}\). We write \(\Ind_D^G V\) for induction from a
finite-index subgroup \(D\), realized on functions
\(f\colon G\to V\) with \(f(dg)=d f(g)\), with \(G\) acting by
right translation.

\smallskip
\noindent\emph{Coefficients.}
We write \(\OO\) for the ring of integers of a sufficiently
large finite extension of \(\Q_p\), \(\vpi\) for a uniformizer
and \(k=\OO/(\vpi)\). Let \(W(k)\) be the ring of infinite Witt vectors over \(k\).
We may enlarge the coefficient field and use the same notation after enlargement. For a local ring \(B\)
we write \(\mm_B\) for its maximal ideal. Unless otherwise specified,
the topology and completion of a Noetherian local coefficient ring
are taken with respect to this ideal. We give matrices the product
topology and the general linear group the induced topology. For a discrete
valuation ring \(\DD\) with uniformizer \(\pi\), \(v_\pi\) denotes
the valuation with \(v_\pi(\pi)=1\). On \(\ol\Q_p\) we normalize
\(v_p\) by \(v_p(p)=1\) and denote the completion by \(\C_p\).
We write \(B/J\) for the quotient by an ideal \(J\), and
\(B/a\) for \(B/(a)\). We use \(B^\times\) for the group of units,
\(B[[u]]\) for a formal power series ring and \(k((u))=\Frac(k[[u]])\)
for a Laurent series field. Here \(\Frac\) denotes the fraction field.
\par For a profinite group \(U\), we put
\(\OO[[U]]=\varprojlim_{a,J}(\OO/\vpi^a)[U/J]\), where \(J\)
runs through the open normal subgroups of \(U\). The augmentation
sends all group elements to \(1\). We write \(\htens\) for the
tensor product completed at the indicated ideals.
Two lifts of the same residual representation to \(\GL_n(B)\)
are strictly equivalent if they are conjugate by an element
of \(1+\Mat_n(\mm_B)\). The universal deformation ring
represents the functor of strict equivalence classes of lifts
with the specified ramification conditions.
\par For a \(B\)-module \(M\), \(\Ann_B(M)\) is its annihilator, and
\(\Ann_B(x)\) denotes the annihilator of an element \(x\).
For a finite \(B\)-module \(M\), we put \(M^\vee=\Hom_B(M,B)\)
with the contragredient action. If \(B\) is a finite principal
local ring of residue characteristic \(p\), choose an additive
character \(B\to\Q_p/\Z_p\) nonzero on its socle
\(\{x:\mm_B x=0\}\). Composition identifies \(M^\vee(1)\)
with the Tate dual \(\Hom(M,\Q_p/\Z_p)(1)\). For a finite
length module we write \(\ell_B(M)\), or \(\ell M\), for its
length over the indicated coefficient ring.

\smallskip
\noindent\emph{Matrices and flags.}
For a commutative ring \(B\), \(\Mat_n(B)=\End_B(B^n)\),
\(\GL_n(B)=\Mat_n(B)^\times\) and
\(\SL_n(B)=\ker(\det\colon\GL_n(B)\to B^\times)\).
We omit the ring from the notation when it is clear. We write
\(\Gm\) for the multiplicative group, \(\PGL_n=\GL_n/\Gm\)
for the quotient by the scalar subgroup and \(\GSp_{2m}\) for the
group preserving a fixed perfect alternating form up to a unit,
called the multiplier. We write \(1\), or \(1_j\) in size \(j\), for the identity matrix,
\({}^tD\) for the transpose of \(D\) and \(e_{ij}\) for the
matrix unit in position \((i,j)\). For a representation \(r\)
on \(V\), \(\ad r\) denotes \(\End(V)\) with the action
\(D\mapsto r(g)Dr(g)^{-1}\) of \(g\). Its trace-zero submodule
is \(\ad^0 r\). For a representation on a vector space over a
field, absolute irreducibility means irreducibility after extending
scalars to an algebraic closure. A full flag on a vector bundle \(V\) of rank
\(n\) is a chain \(0=V_0\subset V_1\subset\cdots\subset V_n=V\)
of subbundles, with \(V_j\) of rank \(j\). Its stabilizer algebra
consists of the endomorphisms preserving each \(V_j\). A
sublattice is saturated if its quotient is torsion-free.

\smallskip
\noindent\emph{Cohomology.}
For a profinite group \(G\) and a topological \(G\)-module \(M\),
we write \(C^j(G,M)\) for the continuous inhomogeneous cochains,
\(Z^j(G,M)\) for the cocycles and \(H^j(G,M)\) for cohomology.
In particular \(H^0(G,M)=M^G\) and
\(z(gh)=z(g)+gz(h)\) for a \(1\)-cocycle \(z\).
For a field \(D\), \(H^j(D,M)\) means \(H^j(G_D,M)\).
The map \(\operatorname{res}_v\) is restriction to a decomposition
group at \(v\). We abbreviate \(H^j(G_{L_v},M)\) to \(H^j_v(M)\).
A lower-case \(h^j\) denotes the length of the corresponding
cohomology group, or its dimension over a coefficient field.
We use Tate cohomology at the real primes in compactly supported
cohomology, with the convention of \S\ref{subsec:obstruction}.

\smallskip
\noindent\emph{Geometry.}
\(\Spec B\) denotes the prime spectrum of \(B\).
For an ideal \(J\subset B\), \(V_B(J)\), or simply \(V(J)\),
is the set of primes containing \(J\). We write \(\operatorname{ht}\)
for height and \(\dim B\) for Krull dimension. We write \(B_{\pp}\) for localization at
a prime \(\pp\) and \(\kappa(\pp)=\Frac(B/\pp)\) for its residue
field. The support of a \(B\)-module \(M\) is the set of \(\pp\)
for which \(M_{\pp}\ne0\). For a scheme \(X\)
over a discrete valuation ring \(\DD\) with fraction field \(L\)
and residue field \(k\), \(X_L\) and \(X_k\) are the generic and
special fibres. A geometric fibre is obtained by extending the
residue field of the base point to an algebraic closure. The
reduced subscheme \(X_{\mathrm{red}}\) is defined by the nilradical.
For an integral \(X\), its function field is the residue field
of its generic point.

\smallskip
\noindent\emph{Adeles and local factors.}
Let \(\A_L\) be the adele ring of a number field \(L\),
\(\A_L^\infty\) its finite part and \(L_\infty=L\otimes_\Q\mathbf R\),
where \(\mathbf R\) is the field of real numbers.
For an idele \(x\), \(x_v\) denotes its component at \(v\) and
\(x_\ell=(x_v)_{v\mid\ell}\).
We write \(|x|_{L,f}=\prod_{v\nmid\infty}|x_v|_v\), and
\(|x|_L\) for the product over all primes, with the square of
the usual absolute value at a complex prime.
We write \(\Nm_{L'/L}\) and \(\operatorname{Tr}_{L'/L}\) for
norm and trace, respectively. The global reciprocity map
\(\Art_L\colon\A_L^\times/L^\times\to G_L^{\mathrm{ab}}\)
has the above local normalization. For a quadratic extension
\(E/F\), we use \(\delta_{E/F}\) for the character with kernel
\(G_E\) and also for the corresponding idele class character.
The superscript \(\infty\) on an adelic character denotes its
restriction to the finite ideles. We write \(\pi_v\) and \(\chi_v\)
for the local factors of an automorphic representation \(\pi\)
and an idele class character \(\chi\), respectively.
The notation \(r_\ell(\pi)\) and our normalization of the
local correspondence are given in \S\ref{subsec:seed}.

\smallskip
\noindent\emph{The comparison.}
The index \(0\) on a representation refers to characteristic
zero and \(1\) to the given positive-characteristic family. The
indices \(1,\chi\) on a deformation ring or support refer to
the two choices of tame type.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llr@{}}
\toprule
Notation & Meaning & Section\\
\midrule
\(n,N\) & Rank in Lemma~\ref{lem:curve} and polarized rank & \ref{sec:reduction}\\
\(W_0,W_1,\Wbar\) & Two polarized lifts and their common reduction & \ref{sec:preparation}\\
\(\DD_i,\varpi_i\) & Coefficient ring of \(W_i\) and a uniformizer & \ref{subsec:fields}\\
\(E/F,\Gamma\) & CM extension and \(\eps(G_E)\) & \ref{subsec:fields}\\
\(R,T\) & Old tame primes and \(R\cup\{v:v\mid p\}\) in \(F\) & \ref{subsec:fields}\\
\(d,s,t\) & \([F:\Q]\), \(\lvert T\rvert\) and the number of markings outside \(T\)
                       & \ref{subsec:markedgroups}\\
\(\Pi^+,\Pi,H\) & Marked limit, subgroup over \(E\), cyclotomic kernel in \(\Pi\)
                       & \ref{subsec:markedgroups}\\
\(\phi_w,\tau_w\) & Arithmetic Frobenius and the chosen inertia generator
                       & \ref{subsec:markedgroups}\\
\(\Ac,\At,\Aa\) & Block diagonal, triangular and full matrix algebras
                       & \ref{subsec:pattern}\\
\(\Lambda,\mathbf b\) & Ordered weight ring and auxiliary polynomial coefficients
                       & \ref{subsec:frames}\\
\(M_w,U_w,f_w\) & Matrices at \(\phi_w,\tau_w\) and the polynomial in \eqref{eq:poly}
                       & \ref{subsec:frames}\\
\(\XX_B,\YY_B\) & Relative tangent module and dual Selmer group & \ref{subsec:obstruction}\\
\(\mathfrak D\) & Product of discriminants in \eqref{eq:disc}
                       & \ref{sec:discriminants}\\
\(\mathcal M,\Omega\) & Global matrix space and comparison open & \ref{subsec:closedimages}\\
\(\mathcal Z_\theta,\mathcal Z_k\) & Closed images after forgetting the flags
                       & \ref{subsec:closedimages}\\
\(\Delta_c,\Delta_R,\Delta_Q\) & Diagonal quotients at \(p\), \(R\) and \(Q\)
                       & \ref{subsec:ordinarytower}\\
\(\vartheta_i,\lambda_{v,i}\) & Ordered unit and inertia characters at \(v\mid p\)
                       & \ref{subsec:order}\\
\(\mathcal X_i,X_i,\delta_i\) & Translation, twisted inverse and unit operators
                       & \ref{subsec:translation}\\
\(\mathcal V,\Rfree\) & Trace variables and free matrix coordinates with frames
                       & \ref{sec:traces}\\
\(\TT_\theta,\mathcal Y_\theta\) & Operator algebra and its support in \(\Spec\Rfree\)
                       & \ref{sec:traces}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Use of generative AI and the history of this work}\label{subsec:history}
\noindent\emph{Conditional formalization in Lean.}
Theorem~\ref{thm:main} has been formally verified in Lean, conditional
on six explicit inputs. The declaration
\texttt{BUFM.Theorem13.via\_origins} gives the precise implication.
The first four inputs concern
\textup{(i)} the local Langlands correspondence,
\textup{(ii)} its compatibility with changes of coefficients and
duality, together with transfer from a definite unitary group,
\textup{(iii)} the attachment of Galois representations over CM fields
and \textup{(iv)} potential automorphy with matching Frobenius traces.
The other two concern the odd- and even-rank families used to construct
the initial automorphic representation. They include the geometric
realizations, the trace identities and the comparison at nonzero
parameters near the Fermat fibre.

The passage from Theorem~\ref{thm:main} and the \(\Q_p\)-valued case
of Conjecture~\ref{conj:ufm} to Conjecture~\ref{conj:bufm} is also
formalized, using Lemma~\ref{lem:uniform-kernel}. The combined
implication is \texttt{BUFM.Full.boston\_conditional}.

The repository for the Lean formalization is
\begin{center}
\url{https://github.com/yufanluo-math/BUFM-positive-characteristic}.
\end{center}
The \texttt{lean419} branch contains both conditional proofs.
The \texttt{main} branch isolates Lemma~\ref{lem:uniform-kernel}
and the deduction of Conjecture~\ref{conj:bufm} from the two
coefficient cases.

\smallskip
\noindent\emph{Use of generative AI.}
I used ChatGPT and Codex (OpenAI) extensively in the research and
writing of this paper. Their contributions included proposing arguments,
looking for counterexamples, checking steps in the proofs, locating
references, drafting and revising the text, and writing Lean code.
Work on the formalization also led to simplifications in the proof.

\smallskip
\enlargethispage{2\baselineskip}
\noindent\emph{How I came to this problem.}
Around 2020, while studying \(p\)-adic cohomology with my doctoral
adviser, Prof.~Dr.~Elmar Große-Klönne, I came across the function
field analogue of the unramified
Fontaine--Mazur conjecture. Out of curiosity, I asked myself
whether there was a number field analogue. That was how I first heard of
Conjecture~\ref{conj:ufm}. The conjecture and its generalizations
became the subject of my doctoral thesis \cite{LuoThesis}.

I spent much of my time trying to deduce Conjecture~\ref{conj:ufm}
from the Fontaine--Mazur conjecture without assuming the Tate conjecture
on algebraic cycles. I tried, in particular, to exploit the relationship
between the Galois groups of function fields and those of number fields.

I then spent more than a year trying to construct a counterexample.
For a time I thought I had one. On checking the construction, I found
an error in a paper on which it depended. The Euler--Poincar\'e formula
for Galois cohomology used there did not hold under the ramification
conditions I needed. Trying to understand what went wrong led to
my work on the second partial global Euler--Poincar\'e characteristic.\footnote{Y.~Luo, \emph{On the second partial global
Euler--Poincar\'e characteristics for Galois cohomology},
\href{https://arxiv.org/abs/2509.03218}{arXiv:2509.03218}.}

\begingroup
\linespread{0.95}\selectfont
Learning Galois deformation theory drew me to Boston's conjecture.
The positive characteristic case seemed more accessible, but my first
attempts failed. In one of our discussions, Nigel Boston suggested
that I read Allen and Calegari's \emph{Finiteness of unramified
deformation rings} \cite{AC14}. I then spent a long time trying
to remove their additional hypotheses while retaining only absolute
irreducibility of the residual representation. I also considered using
pseudodeformation rings.

The turning point came in September 2026, when Xinyao Zhang shared
a preprint with me. I first used one of his results to prove the
sufficiency direction of McLeman's \((3,3)\)-conjecture for \(p>3\).
Soon afterwards I saw how to deduce Boston's conjecture for odd
two-dimensional representations over \(\Q\) for every odd \(p\)
\cite[Corollary~1.3]{Luo26Boston}.

As it happened, a mathematical earthquake followed about a fortnight
later. On 6~October 2026 OpenAI released
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/README.md\#L14}{722 manuscripts} in 372 families.
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/overview.tex\#L96}{Family~010}
included proposed proofs of \(2\)-adic pro-modularity and of many
cases of the Fontaine--Mazur conjecture at \(p=2\). I realized that
if these proofs were correct, my result would extend to \(p=2\).
In particular, this would settle Conjecture~\ref{conj:bufm} for all
two-dimensional representations of \(G_{\Q,S}\) over pro-\(2\) rings of positive characteristic.
Taken together, these developments convinced me that the
methods at hand could settle the positive characteristic case in
general. I gave the problem my full attention. I began to use AI
extensively in my efforts to prove Boston's conjecture for positive
characteristic coefficients.

By the end of October, with the help of GPT, I had come close to
proving Boston's conjecture in positive characteristic for all
representations with absolutely irreducible reduction.

In November I tried to turn a putative counterexample with trivial
reduction into one with absolutely irreducible reduction.

On 10 December 2026 I arrived at a complete candidate proof of
Theorem~\ref{thm:main}, with no restriction on the residual
representation. The key was to allow the reduction to remain trivial.

On 29 December 2026 I learned of a proposed proof of the unramified
Fontaine--Mazur conjecture in the Lean repository
\href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\texttt{constantterm/gln}}.%
\footnote{See the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/WeightZeroStatement.lean\#L7-L15}{statement}
and the \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/WeightZeroFiniteImage.lean\#L16}{proof}
of \texttt{weightZeroImpliesFiniteImage} at commit \texttt{9924a353}.}
If this proof of Conjecture~\ref{conj:ufm} is correct, then
Corollary~\ref{cor:equivalence} implies that Conjecture~\ref{conj:bufm}
holds in full.

\enlargethispage{2\baselineskip}
For me, the news was an earthquake. It prompted me to make this
draft public in haste. I have not yet read the entire manuscript,
and I do not yet understand all its arguments. I am sharing it
solely as material for further research.

\smallskip
\noindent\emph{Looking ahead.}
Subject to the six inputs above, we now have a machine-checked proof
of Boston's conjecture (Conjecture~\ref{conj:bufm}) in full.%
\footnote{For Conjecture~\ref{conj:ufm}, see the
\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/WeightZeroFiniteImage.lean\#L16}{Lean proof}
cited above.}
In time, I hope to read the proof from beginning to end,
understand every step, and write it up for publication in a form
that other mathematicians will find easier to follow.

Let \(G_{K,S}^{\mathrm{tr}}\) be the Galois group of the maximal
tamely ramified extension of \(K\) unramified outside \(S\).
For me, the significance of Boston's conjecture has always been
that it reveals how little of the structure of this intricate group
one can hope to see through linear representations over profinite
rings alone.

I therefore believe that studying this conjecture will inspire us
to develop new theories and new tools to probe the structure of
the Galois group \(G_{K,S}^{\mathrm{tr}}\). A full understanding
of this conjecture will lead us into a new world.

It took me only a moment to ask myself that first question.
I have spent more than six years following where it led.
In this new age, I still believe that curiosity matters most.

\begin{flushright}
\itshape
``We are all children, yet we press forward, full of strength and courage.''\\*[3pt]
\upshape--- \'Evariste Galois\footnote{Freely translated from the
account of Galois's trial in the
\href{https://gallica.bnf.fr/ark:/12148/bpt6k437343w/f4.item}{\emph{Journal
des d\'ebats politiques et litt\'eraires}}, 16 June 1831, p.~4.}
\end{flushright}
\endgroup

\clearpage

\section{Reduction to a polarized comparison}\label{sec:reduction}

\subsection{Reduction to an everywhere unramified representation}

For a subspace of matrices spanned by the image of a group, we take
the linear span of the group elements, including the identity. This
is already an algebra. We will use the following elementary fact.
On a direct sum of pairwise nonisomorphic absolutely simple modules
over a field the group algebra induces the product of their full
endomorphism algebras. This follows by passing to the finite-dimensional
image algebra and using the structure theorem for semisimple algebras.

We first recall that if \(L\) is a non-Archimedean local field
and \(G\) is a profinite group, then any continuous representation
\(G\to\GL_n(\ol L)\) is conjugate to one with values in
\(\GL_n(\OO_{L'})\) for some finite extension \(L'/L\).
Indeed, there are only countably many finite extensions of \(L\)
in \(\ol L\). For separable extensions this follows from
Krasner's lemma by approximating defining polynomials over a
countable dense subfield. In characteristic \(p\), one then takes
\(p^a\)-th roots in these extensions for \(a\geq 0\), since
every finite extension of \(L\) is contained in \(E^{1/p^a}\)
for some finite separable extension \(E/L\) and some \(a\),
and \([E^{1/p^a}:E]=p^a\).
Each finite extension \(L'\) is complete, hence closed in
\(\ol L\). The inverse images of the groups \(\GL_n(L')\)
therefore form a countable closed cover of \(G\). By the Baire
category theorem one of these subgroups has nonempty interior and
is thus open. Adjoining the matrix entries of the images of a set
of coset representatives gives a finite field of definition over
\(L\). Over this field the orbit of the standard lattice is finite,
since its stabilizer is open. The sum of the lattices in the orbit
is a stable lattice.

\begin{lemma}\label{lem:curve}
If Theorem~\ref{thm:main} is false, there exist a number field
\(K\), a finite field \(k\) of characteristic \(p\), an integer
\(n\geq2\) and a continuous representation
\[
        \rho_1\colon G_K\longrightarrow\GL_n(\DD_1),
              \qquad \DD_1=k[[u]],
\]
with infinite image satisfying the following conditions.
\begin{enumerate}
\item \(\rho_1\) is everywhere unramified and \(\bar\rho_1\) is trivial.
\item The restriction of \(\rho_1\) to \(H_K\) is absolutely
irreducible over \(\Frac\DD_1\).
\item \(\mu_p\subset K\) and, if \(p=2\), \(i\in K\).
\end{enumerate}
\end{lemma}

\begin{proof}
\firststep{Reduction to \(k[[u]]\)}
By \cite[Theorem~1.2(2)]{Luo26Remarks}, there is a continuous
representation of \(G_{K,S}\) over \(\ol{\F_p((T))}\) with
infinite image. By the preceding observation and the structure
theorem for complete discrete valuation rings of equal
characteristic, we may take its coefficients in \(k[[u]]\).

\proofstep{2}{Eliminating the ramification}
Pass to the finite extension cut out by the residual representation,
and replace \(S\) by the primes above \(S\). The image is now
pro-\(p\), since the successive congruence quotients embed in the
additive group of \(\Mat_n(k)\). At a finite prime of residue
characteristic different from \(p\), wild inertia acts trivially
and the image of tame inertia is procyclic. A topological
generator \(U\) of this image is conjugate to \(U^q\) by a lift
of arithmetic Frobenius, where \(q\) is the residue cardinality.
Raising to the \(q\)-th power therefore permutes the eigenvalues
of \(U\). They are roots of unity. Some power of \(U\) has the
form \(1+D\) with \(D^n=0\), and \((1+D)^{p^b}=1\) for
\(p^b\geq n\). Thus the whole inertia image is finite.

There are only finitely many ramified primes, all away from \(p\).
Choose \(a\) such that reduction modulo \(u^a\) is injective on
one inertia image above each such prime. The kernel of reduction
is normal, so restriction to it kills every conjugate inertia
group as well. Adjoin the roots of unity in (iii). The resulting
field is totally imaginary, also when \(p=2\). At each step the
new image has finite index in the old one and is therefore infinite.

\proofstep{3}{Irreducibility after finite base change}
Among all everywhere unramified representations over \(k[[u]]\)
with infinite image and trivial reduction, allowing \(k\) and
the number field \(K\) satisfying (iii) to vary, choose one of
least dimension \(n\). By class field theory,
\(n\geq2\). Suppose that the geometric generic fibre has a
nonzero proper subspace stable under an open subgroup of \(G_K\).
After finite extensions of the base field and the coefficient
field we may assume that this subspace is defined and stable.
Its intersection with the lattice is saturated. If the lattice is
\(M\), the intersection is \(M'\) and the new uniformizer is
\(\pi\), then \(M'\cap\pi M=\pi M'\). Thus \(M'\) and the free
quotient \(M/M'\) both have trivial reduction. Both representations
remain everywhere unramified. Hence both have finite image by
minimality. Their common kernel then acts through an abelian
group of upper unitriangular block matrices. By class field
theory this image is finite, a contradiction.

\proofstep{4}{Restriction to \(H_K\)}
Write \(V\) for the geometric generic fibre and put \(H=H_K\).
Suppose that \(V|_H\) is reducible. Choose a maximal proper
\(H\)-submodule and a simple \(H\)-submodule of \(V\).
By irreducibility some \(G_K\)-translate of the latter is
complementary to the former. Thus \(\End_H(V)\) contains a
nonscalar projector. The conjugation action of \(G_K\) on
\(\End_H(V)/(\ol{\Frac\DD_1}\cdot 1)\) factors through the
abelian group \(G_K/H\), so there is a common eigenline.
Lifting a generator gives a nonscalar \(X\) such that
\[
           gXg^{-1}=a_g X+b_g 1,\qquad a_g\ne0
           \qquad(g\in G_K).
\]
Consequently \(G_K\) permutes the finitely many eigenspaces of
\(X\). The stabilizer of each eigenspace is closed, since the
eigenspace is defined over a finite extension of the coefficient
field. The stabilizer has finite index, so it is open. Since \(X\)
is nonscalar, any of its nonzero eigenspaces is proper, even if it
has only one eigenvalue. This contradicts Step~3.
\end{proof}

We fix \(K\) and \(\rho_1\) as in Lemma~\ref{lem:curve}.

\subsection{Separating the inducing summands}\label{subsec:separate}

Choose an odd prime \(r\ne p\) prime to the class number of \(K\).
There exists a character \(\beta\) of \(G_K\) of order \(r\) ramified
at exactly one finite prime \(\mathfrak l\), over a rational prime
\(l\) which splits completely in the normal closure of \(K\).
We choose \(l\) distinct from \(p\) and \(r\) and require that it
also split completely in the normal closure
of the extension obtained by adjoining \(\mu_r\) and the \(r\)-th
roots of a set of generators of \(\OO_K^\times\). In the ray class
sequence for \(\mathfrak l\) the local cyclic group has a quotient
of order \(r\) killing the units, and its \(r\)-primary image is
the whole \(r\)-primary ray class group. This gives the character
by Chebotarev and class field theory. We regard \(\beta\) as
\(k^\times\)-valued.

Put \(K_0=K\cap\Cyc\) and
\[
                 V_0=\Ind_{G_K}^{G_{K_0}}(\rho_1\beta).
\]
Use the direct sum lattice indexed by cosets. On restricting to
\(G_{\Cyc}\) these cosets form a single orbit. Each projection onto
an inducing summand is in the integral image algebra of
\(G_{\Cyc}\). Indeed, use an inertia subgroup over \(l\) acting
nontrivially on that summand. There is an element acting by a
nontrivial \(r\)-th root on this summand alone and by the identity
on the others. It belongs to \(G_{\Cyc}\), since \(l\ne p\). If \(D\) is its
matrix and \(\xi\) the nontrivial eigenvalue, the required
projector is \((D-1)/(\xi-1)\). The same proof applies to induction
all the way to \(\Q\). When the reciprocal inertia character occurs
as well, the projector for \(\xi\) is
\[
             \frac{(D-1)(D-\xi^{-1})}
                  {(\xi-1)(\xi-\xi^{-1})}.
\]
Both denominators are units, since \(r\) is odd and \(r\ne p\).
This also proves the assertion after reduction.

It follows that \(V_0\) is absolutely irreducible on \(G_{\Cyc}\)
on the generic fibre. On the residual fibre the restriction is the sum of \(n\)
copies of a single simple module. Indeed it is obtained by taking
\(n\) copies of the induction of the line \(\bar\beta\), and the
projections and transitivity prove simplicity for that induction.
We enlarge the finite coefficient field as needed.

\subsection{Polarizations}\label{subsec:polarization}

We use the group
\[
 \GG_N=(\GL_N\times\Gm)\rtimes\langle j\rangle,\qquad
     j(g,\nu)j^{-1}=(\nu\,{}^tg^{-1},\nu),\qquad j^2=1,
\]
with multiplier \((g,\nu)\mapsto\nu,\ j\mapsto-1\). If \(E/F\)
is a CM quadratic extension and \(\eta\) is a fixed totally odd
character of \(G_F\), a polarized representation with multiplier
\(\eta\) has the form \((W,\eta)\) on \(G_E\), and sends a fixed
complex conjugation \(c\) to \((P,1)j\). Thus
\begin{equation}\label{eq:polar}
  P={}^tP,\qquad W(cgc)=\eta(g)P\,{}^tW(g)^{-1}P^{-1}
                              \quad(g\in G_E).
\end{equation}
Change of basis by \(B\) sends \(P\) to \(BP\,{}^tB\).
The involution on matrices will be \(D^*=P\,{}^tD P^{-1}\).
In particular,
\begin{equation}\label{eq:star}
          W(g)^*=\eta(g)W(cg^{-1}c).
\end{equation}
We specify the component map to \(\langle j\rangle\) even in
characteristic two.
It is the quotient map \(G_F\to\Gal(E/F)\), identifying
the nontrivial element with \(j\).

\paragraph{Odd \(p\).}
Set \(V=\Ind_{G_K}^{G_\Q}(\rho_1\beta)\), \(m=n[K:\Q]\),
\(N=2m\). Write \(\omega\) for the Teichm\"uller lift of
\(\eps\bmod p\), and take \(\eta=\omega^{1-N}\). We use the same
notation for characters and their reductions where the coefficient
ring determines which is intended. Put
\[
                   W_1=V\oplus V^\vee\eta .
\]
This is a symplectic similitude representation of \(G_\Q\) with
alternating matrix \(J\) satisfying
\(W_1(g)J\,{}^t W_1(g)=\eta(g)J\). Over a CM extension it gives
\eqref{eq:polar} with \(P=W_1(c)J\), which is symmetric since
\(\eta(c)=-1\). Denote the halves by \(X,Y\), respectively.

Here \(G_{\Cyc}\) has \(b=[K_0:\Q]\) orbits on the inducing cosets.
Index the orbits by \(1\leq\alpha\leq b\). Write \(X_\alpha\) for the orbit summands in \(X\).
They have dimension \(n[K:K_0]\). They are absolutely simple
on \(G_{\Cyc}\) in the generic fibre, by the argument for \(V_0\).
The same holds for the summands in \(Y\). Label them \(Y_\alpha\)
so that \(P\) pairs \(X_\alpha\) with \(Y_\alpha\).
As the cyclotomic quotient is abelian the action on the two sets
of blocks is the same cyclic permutation action. Distinct blocks
are inequivalent by the inertia projections, using inverse
characters to distinguish the two halves. The residual representation
of \(G_\Q\) on each half is \(n\) copies of a simple module, again
by these projections and transitivity.

\paragraph{\(p=2\).}
Put \(E_0=K_0(i)\), a CM field, and let \(F_0=E_0^+\).
Take \(V=V_0|_{G_{E_0}}\), \(m=n[K:K_0]\), \(N=2m+1\),
and
\[
            W_1=V\oplus\triv\oplus(V^c)^\vee .
\]
Use \(\eta=\delta_{E_0/F_0}\), the quadratic character, and in
\eqref{eq:polar} take \(P\) to exchange the two outer blocks
and to be one on the middle line. There are now just three blocks in the order \(X,Z,Y\), where
\(Z\) is the middle line. The outer blocks are absolutely simple
on \(G_{\Cyc}\) in the generic fibre. Since \(K_0\) contains \(i\),
the prime of \(K_0\) below \(\mathfrak l\) differs from its complex
conjugate. The separating inertia groups distinguish the two outer
blocks and the trivial line. On each outer block the residual
restriction to \(G_{\Cyc}\) is \(n\) copies of a simple module.

\paragraph{The two fibres.}
Take bases of the \(X_\alpha\) and use the paired bases of the
\(Y_\alpha\), writing \(X=X_1\), \(Y=Y_1\) in the dyadic case.
The symmetric matrix becomes the permutation matrix \(P_*\)
exchanging paired basis indices \(a,a^*\), with the single fixed
index \(o\) on \(Z\) at two. It follows that the generic image
algebra of \(G_{\Cyc}\) is
\begin{equation}\label{eq:coarse}
 \Ac=\prod_{\alpha}\big(\End(X_\alpha)\times\End(Y_\alpha)\big),
 \qquad\text{with a further factor \(\End(Z)\) at two}.
\end{equation}
We use this notation over any coefficient ring by specifying matrix
positions. Every outer block has dimension at least two. We will
only use the spanning assertion in \eqref{eq:coarse} on the generic
fibre. On the residual fibre we use the actual polarized model,
including its multiplicities. The image of \(W_1\) is infinite,
since on the inducing subgroup the original representation occurs
up to finite twist. It remains infinite on every open subgroup.

\section{The automorphic point and the choice of fields}\label{sec:preparation}

We will work over a CM field \(E\) with maximal totally real subfield
\(F\). We construct a second polarized representation \(W_0\), in
characteristic zero, with the same residual representation as
\(W_1\). We need control of both representations on the full
cyclotomic kernel. In particular we will specify the required local
congruences only after finding the two representations.

\subsection{Preserving the cyclotomic image}

We begin with two criteria for preserving images under restriction.

For a finite quotient of an absolute Galois group the field
\emph{cut out} by the quotient is the fixed field of its kernel.
We call a finite extension from which a subsequent base change
is required to be linearly disjoint an avoidance field.
\begin{lemma}\label{lem:avoid}
Let \(L\) be a number field and consider the joint image \(J\) of
\(G_L\) under finitely many finite quotients and \(\eps\).
There is a finite Galois extension \(L'/L\) such that restriction
to \(G_{L''}\) preserves \(J\) whenever \(L''/L\) is linearly
disjoint from \(L'/L\). It then preserves the image of \(H_L\)
in the specified finite quotients.
\end{lemma}

\begin{proof}
The intersection of the kernels of the finite quotients is open.
Its cyclotomic image is open in \(\Z_p^\times\), so \(J\) contains
\(Z=\{1\}\times(1+p^e\Z_p)\) for some \(e\geq2\). Let \(L'\)
be the extension cut out by \(J/Z^p\). By disjointness, the image
\(J'\) of \(G_{L''}\) surjects onto \(J/Z^p\). Thus \(J'\cap Z\)
surjects onto \(Z/Z^p\). As \(Z\simeq\Z_p\) and \(J'\cap Z\)
is closed, it equals \(Z\). Hence \(J'=J\). Intersecting both
images with the kernel of the last projection proves the assertion
about \(H_L\).
\end{proof}

Suppose an integral representation over a complete discrete valuation
ring spans a specified coordinate matrix algebra on \(H_L\) over the
fraction field. Choose group elements giving a basis, and let \(c_L\)
be the valuation of the determinant of their coordinate columns.
By the lemma we can preserve this valuation under restriction, by
retaining the representation modulo the \((c_L+1)\)-st power of
the uniformizer. Indeed, the new columns can be chosen congruent
to the old ones to that precision. Their determinant still has
valuation \(c_L\). Multiplication by the adjugate shows that the
integral span contains the specified algebra multiplied by the
\(c_L\)-th power of the uniformizer.

For an algebraic group \(G\), let \(G^\circ\) be the connected
component of the identity and \(G^{\mathrm{der}}\) the derived
subgroup.
\begin{lemma}\label{lem:coset}
Let \(\mathcal G\) be a profinite group, let
\(\alpha\colon\mathcal G\to D\) be a homomorphism to an abelian group
and let \(r\colon\mathcal G\to\GL(V)\) be irreducible over an
algebraically closed field of arbitrary characteristic.
Write \(G\) for the Zariski closure of the image.
Suppose \(G^\circ\) contains a unipotent element \(u\) with a single
Jordan block and an element \(M\) preserving the full flag of \(u\)
such that \(M^n\) has distinct eigenvalues for every \(n>0\).
Then \(r\) stays irreducible on every open subgroup of \(\ker\alpha\).
In each coset of such a subgroup in \(\ker\alpha\) there is an
element whose matrix has distinct eigenvalues.
\end{lemma}

\begin{proof}
In each dimension there is just one \(u\)-stable subspace.
A \(G^\circ\)-stable subspace and each of its \(G\)-translates
are \(u\)-stable, hence equal. Thus \(G^\circ\) acts irreducibly.
Its unipotent radical is trivial, since the nonzero fixed space of
this radical is \(G^\circ\)-stable. Its centre acts by scalars.
Consequently each element of \(G^\circ\) is a scalar multiple of
an element of \(G_1=(G^\circ)^{\mathrm{der}}\). Here and below
we use algebraic groups on geometric points
\cite[6.20, 16.30, 17.9, 17.34, 21.60]{Mil17}.

Let \(U\) be an open subgroup of \(\ker\alpha\). Choose an open
subgroup \(U'\) of \(\mathcal G\) with \(U'\cap\ker\alpha\subset U\).
The closure of \(r(U')\) contains \(G^\circ\), by finite index.
Since \(D\) is abelian, \([U',U']\subset U\). The commutator
morphism on \(G\times G\) takes the closure of
\(r(U')\times r(U')\) into the closure of \(r(U)\). The latter
therefore contains \(G_1\). As the centre acts by scalars, this
proves irreducibility.

For \(g\in r(\ker\alpha)\) choose a Borel subgroup \(B\) of \(G^\circ\)
containing \(u\). Triangularization shows that \(B\) fixes the
unique full flag of \(u\). By conjugacy of Borel subgroups there
is \(z\in G^\circ\) such that \(zg\) normalizes \(B\). It carries
the \(B\)-stable flag to another \(B\)-stable flag. Both are
\(u\)-stable and hence coincide. Replace \(z,M\) by scalar multiples
\(z_1,M_1\) in \(G_1\). For each pair of graded lines the two
eigenvalues of \(M_1^e z_1g\) can coincide for at most one
integer \(e\). The discriminant is therefore nonzero somewhere
on \(G_1g\), and hence on \(r(U)g\).
\end{proof}

\begin{lemma}\label{lem:singleblock}
Let \(R\) be an absolutely irreducible \(p\)-adic representation of
\(G_L\). Suppose that at a prime of residue characteristic different
from \(p\) the monodromy operator of \(R\) is a single nilpotent Jordan
block. Then \(R\) stays absolutely irreducible on \(H_{L'}\) for
every finite extension \(L'/L\). In every coset of an open subgroup
of \(H_L\) there is an element whose matrix has distinct eigenvalues.
\end{lemma}

\begin{proof}
Over an algebraic closure a sufficiently deep inertia element
acts as a regular unipotent \(u\). Some positive power belongs to
the identity component of the Zariski closure, and is still regular
unipotent in characteristic zero. A local Frobenius preserves its
flag, since it scales \(\log u\) by \(q\) or \(q^{-1}\), where \(q\)
is the residue cardinality. The ratios of eigenvalues on consecutive
graded lines are all \(q\) or all \(q^{-1}\). A positive power of
Frobenius in the identity component therefore serves as \(M\) in
Lemma~\ref{lem:coset}. Apply that lemma with \(\alpha=\eps\).
\end{proof}

\subsection{An ordinary point}\label{subsec:seed}

For each coefficient prime \(\ell\) fix an isomorphism
\(\C\simeq\ol\Q_\ell\). When \(\pi\) is a regular algebraic
cuspidal representation of \(\GL_N(\A_L)\) to which the
Galois representation theorem applies, \(r_\ell(\pi)\) denotes
the associated semisimple \(\ell\)-adic representation of
\(G_L\). We write \(\operatorname{rec}\) for the local Langlands
correspondence for general linear groups, with characters
transported by the inverse of local reciprocity. Our normalization
is that at an unramified \(v\nmid\ell\) the parameter of
\(r_\ell(\pi)|_{G_{L_v}}\) is
\(\operatorname{rec}(\pi_v\otimes|\det|_v^{(1-N)/2})\).
Here \(|\det|_v(g)=|\det g|_v\). Weight zero means that the
labelled Hodge--Tate weights are \(0,\ldots,N-1\) at every embedding.
We use \(\pi\) for the automorphic representation before the
auxiliary \(p\)-adic twist.

We give the local argument for cyclic base change. In particular,
at the primes over \(p\) we can test monodromy using a different
coefficient prime.

\begin{lemma}\label{lem:cyclic}
Let \(D'/D\) be cyclic of prime degree, with \(D\) totally real
or CM and \(D'\) CM. Let \(\pi\) be regular algebraic cuspidal of
weight zero over \(D\), self-dual in the totally real case and
conjugate self-dual in the CM case. Suppose that
\(r_p(\pi)|_{G_{D'}}\) is absolutely irreducible. Then the base
change of \(\pi\) is cuspidal, conjugate self-dual and of weight
zero. At every finite prime its Weil--Deligne parameter has the
inertial representation and monodromy of the restricted parameter.
\end{lemma}

\begin{proof}
A self-twist by a character of \(\Gal(D'/D)\) gives the same
self-twist of \(r_p(\pi)\), by comparison at good primes,
Chebotarev and Brauer--Nesbitt. The intertwiner is scalar
by the hypothesis on \(G_{D'}\), so the character is trivial.
Apply \cite[Ch.~3, Theorem~4.2(a)]{AC89}. The lift has weight
zero by archimedean base change \cite[Ch.~3, Theorem~5.1]{AC89}.
It is conjugate self-dual by comparison at almost all primes and
strong multiplicity one \cite[Theorem~4.2, pp.~806--807]{JS81}.

Fix finite primes \(w\mid v\) of \(D'/D\) and a prime
\(\ell\) different from the residue characteristic of \(v\).
By \cite[Theorem~2.1.1(2)]{BLGGT14} the two \(\ell\)-adic
realizations agree after restriction to \(G_{D'}\) at almost
all Frobenius classes. Indeed the new Frobenius acts there
by the residue-degree power of the old one. Restriction to
a normal subgroup preserves semisimplicity, since the translates
of a simple submodule in an irreducible summand span it.
Thus the two representations are isomorphic over \(D'\).
On inertia write each action as
\(\rho_{\rm fin}(g)\exp(t_\ell(g)\mathcal N)\). Here
\(\rho_{\rm fin}\) is the finite inertia action in the
Weil--Deligne representation, \(\mathcal N\) is its nilpotent
monodromy operator and \(t_\ell\) is the projection of tame inertia
to \(\Z_\ell(1)\). Choose \(\ell\nmid[D':D]\). Since
\(t_{\ell,v}|_{I_w}=e(w/v)t_{\ell,w}\) and the ramification
index \(e(w/v)\) is an \(\ell\)-adic unit, we can choose bases
so that the two tame characters agree on \(I_w\).
Identify the two representations of \(G_{D'}\) by an intertwiner.
Choose \(g\in I_w\) with \(t_\ell(g)\ne0\) and a positive integer
\(a\) killing both finite inertia images. The logarithm of the
common action of \(g^a\) is \(a\,t_\ell(g)\mathcal N\) in either
description. Thus the intertwiner identifies the two monodromy
operators. Cancelling the exponentials for each element of \(I_w\)
then identifies the two finite inertia actions. Frobenius
semisimplification changes neither datum, so the same
local-global compatibility gives the assertion.
\end{proof}

The argument with an auxiliary coefficient prime also applies to
a finite-order twist of a polarized form. The finite factor on
inertia is twisted by the character and monodromy is unchanged.

We record a choice of cyclotomic degrees for both constructions.
Write \(\Phi_j\) for the \(j\)-th cyclotomic polynomial.
For coprime integers \(a,q\) with \(q>1\), let
\(\ord_q(a)\) be the order of \(a\) in \((\Z/q\Z)^\times\).

\begin{lemma}\label{lem:primitive-pair}
Let \(a>1\) and \(D\ge1\) be integers. For each prime \(r>a^D\),
every prime divisor \(q\) of \(\Phi_{Dr}(a)\) satisfies
\(\ord_q(a)=Dr\), and such a divisor exists.
Consequently, for arbitrarily large multiples \(d\) of \(D\)
there are primes at which \(a\) has orders \(d\) and \(2d\),
respectively.
\end{lemma}

\begin{proof}
The distance from \(a\) to any primitive \(Dr\)-th root of unity
is strictly greater than \(a-1\), so \(\lvert\Phi_{Dr}(a)\rvert>1\).
The polynomial \(\Phi_{Dr}(X)\) divides
\((X^{Dr}-1)/(X^D-1)=\Phi_r(X^D)\).
If \(q=r\), then \(a^D\equiv a^{Dr}\equiv1\pmod r\),
contrary to \(1<a^D<r\). Thus \(a^D\) has order \(r\) modulo
\(q\), so \(q>r>D\). In particular \(q\nmid Dr\). The
factorization of \(X^{Dr}-1\) into cyclotomic polynomials is
square-free modulo \(q\), proving the order assertion.
Apply it with \(D\) and \(2D\) to the same prime \(r>a^{2D}\)
and take \(d=Dr\).
\end{proof}

We give the auxiliary induction used at the second coefficient
prime. The distinct weights at a single split prime will also give
absolute irreducibility on the residual cyclotomic kernel.

\begin{lemma}\label{lem:monomial}
Let \(L\) be totally real, let \(N\) be positive and even and
let \(M\ge1\). For arbitrarily large primes \(\ell\equiv1\pmod M\)
there is a representation
\[
      T\colon G_L\longrightarrow\GSp_N(\Z_\ell)
      \qquad\text{of multiplier }\nu=\eps_\ell^{1-N}
\]
such that \(\ol T\) is absolutely irreducible on
\(G_{L(\zeta_\ell)}\). Over every finite totally real extension
\(L'/L\) preserving the joint image of \((\ol T,\ol\eps_\ell)\),
the pair \((T,\nu)\) is ordinarily automorphic of weight zero
with trivial automorphic polarization character.
\end{lemma}

\begin{proof}
\firststep{A Hecke character of a cyclic CM extension}
Take a prime \(q\equiv1+N\pmod{2N}\) unramified in \(L\).
The degree \(N\) subfield of \(\Q(\zeta_q)\) is imaginary
since \((q-1)/N\) is odd. By total ramification at \(q\) its
compositum \(C\) with \(L\) is cyclic of degree \(N\) over \(L\).
Write \(c\) for CM conjugation and \(C^+\) for its fixed field.
For each embedding of \(L\), label its extensions \(\tau\) to
\(C\) bijectively by \(a_\tau\in\{0,\ldots,N-1\}\), in pairs
with \(a_{\tau c}=N-1-a_\tau\).

Apply \cite[Lemma A.2.4]{BLGGT14} with empty set of local
conditions to obtain a character \(\phi\) of the finite ideles
of \(C\) with open kernel and values in \(\ol\Q^\times\), satisfying
\[
  \phi(\alpha)=\prod_\tau\tau(\alpha)^{a_\tau}
  \quad(\alpha\in C^\times),\qquad
  \restr{\phi}{(\A^\infty_{C^+})^\times}
     =\delta^\infty_{C/C^+}\lvert\,\cdot\,\rvert_{C^+,f}^{1-N}.
\]
Here \(\delta^\infty\) is the finite part of the quadratic
character. On \(x\in(C^+)^\times\) it gives the sign of
\(\Nm_{C^+/\Q}x\), so both prescriptions give
\((\Nm_{C^+/\Q}x)^{N-1}\). Since \(\delta^\infty\) kills norms,
\(\phi\phi^c=\lvert\,\cdot\,\rvert_{C,f}^{1-N}\).
The values of \(\phi\) lie in a number field by the formula on
principal ideles, compactness of the unit group of the finite
integral adeles and finiteness of the ideal class group.

\proofstep{2}{The symplectic induction}
Choose \(\ell>2(N+1)\) outside the conductor of \(\phi\),
split completely in a common normal closure of this value
field, \(C\) and \(\Q(\zeta_M)\). Fix an embedding into
\(\ol\Q_\ell\). For a finite idele \(x\) of \(C\), the factor of
\(x_\ell\) in \(\tau(x_\ell)\) is selected by \(\tau\) and this
embedding. The character \(\theta\) of \(G_C\) defined by
\[
      \theta(\Art_C x)=\phi(x)\prod_\tau\tau(x_\ell)^{-a_\tau}
\]
takes values in \(\Z_\ell^\times\) and satisfies
\(\theta\theta^c=\restr{\nu}{G_C}\).
In \(T=\Ind_{G_C}^{G_L}\theta\) choose representatives \(s_i\)
of the cosets \(i\) with \(s_{ci}=s_i\wt c\) for a complex
conjugation \(\wt c\). In the inducing basis \(g\) sends
\(e_i\) to \(\theta(s_{gi}^{-1}gs_i)e_{gi}\).
Put \(\langle e_{ci},e_i\rangle=\nu(s_i)\) and set all other
entries equal to zero. This is perfect and alternating since
\(\nu(\wt c)=-1\). The two factors for a paired set of columns
multiply to \(\nu(s_{gi}^{-1}gs_i)\), giving multiplier \(\nu(g)\).

\proofstep{3}{Irreducibility on the residual cyclotomic kernel}
Take \(x\) in inertia at one prime over \(\ell\) with
\(z=\ol\eps_\ell(x)^{-1}\) generating \(\F_\ell^\times\).
Complete splitting and the formula for \(\theta\) give diagonal
entries \(z^{a_i}\) on \(x\), with \(a_i\) a permutation of
\(0,\ldots,N-1\). The commutators \(g^{-1}xg x^{-1}\) lie in
\(G_{L(\zeta_\ell)}\) and have entries \(z^{a_{gi}-a_i}\).
If they fail to separate two lines with \(a_i>a_j\), then
\[
           a_{gi}-a_{gj}\equiv a_i-a_j\pmod{\ell-1}
           \qquad(g\in G_L).
\]
This is equality in \(\Z\) since \(\ell-1>2(N-1)\).
Taking \(g\) with \(a_{gi}=0\) gives a contradiction.
Every invariant subspace is therefore a sum of coordinate lines,
even over \(\ol\F_\ell\). The kernel acts transitively on them
since any \(g\) can be multiplied by a power of \(x\) to lie in
the kernel.

\proofstep{4}{Automorphic induction after base change}
Finally, the permutation of the inducing lines is visible in
\(\ol T\). Thus \(L'\) is disjoint from \(C\) over \(L\), and
\(\restr{T}{G_{L'}}\) is induced from \(CL'\).
Pull the Hecke character with finite part \(\phi\) back by
the norm to \(CL'\) and make it unitary by twisting by
\(\lvert\,\cdot\,\rvert^{(N-1)/2}\). We induce it to \(L'\)
along a tower of prime degrees, as in \cite[p.~550]{BLGGT14}.

Consider a step \(B/A\) of prime degree \(d\). Above each embedding
of \(L'\) the weights on the conjugates of the preceding induction
are indexed by distinct cosets in \(\Gal(CL'/L')\). They are
disjoint since the original labelling is bijective. Hence the
cuspidal representation over \(B\) is inequivalent to every
nontrivial conjugate. By \cite[Ch.~3, Theorem~4.2(e)]{AC89} the
isobaric sum of its conjugates is a weak lift of a cuspidal
representation over \(A\) fixed by twisting by a character
cutting out \(B/A\). Theorem~5.1 of the same chapter gives
the direct sum of the archimedean parameters upon restriction.
This proves the assertion about weights inductively. It also
gives unramifiedness above \(\ell\), since those primes split
completely in \(CL'/L'\).

For clarity, at every stage use the arithmetic shift
\((N-1)/2\) on the unitary parameters. In the usual normalization
for rank \(r\) this amounts to first twisting the representation
by \(\lvert\det\rvert^{(r-N)/2}\). At a good prime of \(A\)
write \(P\) for the shifted Satake matrix and \(\gamma\) for
geometric Frobenius in \(\Gal(B/A)\). The self-twist implies
\(\tr(P^m)=0\) if \(\gamma^m\ne1\). If \(e\) is the order of
\(\gamma\), weak lifting identifies the characteristic polynomial
of \(P^e\) with that of the direct sum of the \(d\) conjugate
parameters at a prime above it. The shifts agree because the
residue norm is raised to the power \(e\). Taking traces of all
positive powers gives the induction formula also when \(e\mid m\).
Thus the final parameters agree at almost all primes with those
of \(\restr{T}{G_{L'}}\).

\proofstep{5}{Polarization and ordinarity}
The identity \(\phi\phi^c=\lvert\,\cdot\,\rvert_{C,f}^{1-N}\)
makes the conjugate of the unitary inducing character its
inverse. Strong multiplicity one \cite{JS81} gives self-duality.
The weights over every embedding are exactly \(0,\ldots,N-1\)
in the arithmetic normalization, giving regularity of weight
zero. The unramified parameters and Chebotarev identify the
attached representation with \(\restr{T}{G_{L'}}\).
Above \(\ell\) the Galois representation splits as unramified twists of
\(\eps_\ell^{-j}\), \(0\le j<N\). In the decreasing filtration
of \cite[pp.~528--529]{BLGGT14} put the line of weight \(j\)
in degree \(N-j\). The exponents on units then increase from
\(1-N\) to \(0\). Ordinarity of the automorphic representation
follows from \cite[Theorem 2.1.1(7)]{BLGGT14}.
\end{proof}

For odd \(p\), \(\eps/\omega\) takes values in \(1+p\Z_p\).
We interpret a half-integral power of this character by the
unique square root in \(1+p\Z_p\).
\begin{proposition}\label{prop:seed}
There exist a CM field \(E_*\), with maximal totally real subfield
\(F_*\), and a regular algebraic conjugate self-dual cuspidal
automorphic representation \(\pi_*\) of \(\GL_N(\A_{E_*})\) of
weight zero with the following properties.
\begin{enumerate}
\item For odd \(p\) we have \(E_*\cap\Cyc=\Q\). At \(2\) we have
\(E_*\supset E_0\) and \(\eps(G_{E_*})=\eps(G_{E_0})\).
The finite images in Lemma~\ref{lem:avoid} for \(W_1\), including a
truncation preserving the span \(\Ac\), can be retained.
\item At all primes above \(p\) and above one further rational
prime \(l_*\ne p\), \(\pi_*\) is a twist of Steinberg. Its associated
semisimple \(p\)-adic representation \(r_p(\pi_*)\) is absolutely
irreducible and satisfies Lemma~\ref{lem:singleblock}.
\item Put
\begin{equation}\label{eq:xi}
 \xi=\begin{cases}
   (\eps/\omega)^{(N-1)/2} & p>2,\\
   \eps^m & p=2 .
 \end{cases}
\end{equation}
Then \(W_0=r_p(\pi_*)\xi\) admits an integral polarized model
with multiplier \(\eta\) whose reduction as a polarized representation
is that of \(W_1\). In the dyadic case \(\eta=\delta_{E_*/F_*}\).
\end{enumerate}
\end{proposition}

\begin{proof}
For \(p=2\) this is Proposition~\ref{prop:dyadic} in the appendix,
with the avoidance field supplied by Lemma~\ref{lem:avoid}.
For odd \(p\) apply \cite[Theorem 3.1.2]{BLGGT14} to the symplectic
representation \(\Wbar_1\) of \(G_\Q\) with multiplier
\(\bar\eps^{1-N}\). The theorem allows an arbitrary residual
representation with this multiplier in even rank. Choose the
avoidance field over \(\Q\) by Lemma~\ref{lem:avoid}.

\proofstep{1}{The degree of the Dwork family}
For clarity, if the residual field is \(\F_{p^b}\), we can take
the Dwork degree to be a prime \(M>N+1\), distinct from \(p\)
and unramified in the avoidance field, with \(2b\mid\ord_M(p)\).
Apply Lemma~\ref{lem:primitive-pair} with \(D=2b\).
The real cyclotomic field \(\Q(\zeta_M)^+\) is linearly
disjoint from the avoidance field by total ramification at \(M\).
If \(f\) is its residue degree at \(p\), then
\(p^f\equiv\pm1\pmod M\). Thus \(b\mid f\), as required for
the isomorphism of residual lattices after extension of scalars.

\proofstep{2}{The auxiliary prime and the residual identification}
For the second coefficient prime \(\ell\ne p\) use
Lemma~\ref{lem:monomial} over \(L=\Q(\zeta_M)^+\) in the
construction of \cite[pp.~547--550]{BLGGT14}. Enlarge the
avoidance field over \(L\) by the extension cut out by
\((\ol T,\ol\eps_\ell)\). We specify two further details.

First, at the application of \cite[Proposition 3.1.1]{BLGGT14}
on page 549, choose the Dwork parameter to have negative valuation
also above an odd prime \(l_*\) away from the two coefficient primes,
the Dwork degree and the original ramification. This is the same
local condition as at \(p\). It is open and has points over a
finite local Galois extension, since over a geometric parameter
of negative valuation the finite \'etale cover of isomorphisms
has a point. One can take a single local Galois extension for all
conjugates and the invariant union of the indicated open sets.
The avoidance condition is unchanged.

Second, the isomorphism in this construction identifies the actual
symplectic reduction of the Dwork lattice with \(\Wbar_1\).
This is the point of the symplectic isomorphism cover specified
in \cite[p.~549]{BLGGT14}. Write \(\ell\) for the auxiliary
coefficient prime of that construction, chosen larger than
\(2(N+1)\). The two odd residue characteristics \(p,\ell\)
are distinct and prime to the Dwork degree. The joint geometric
image is the product of the two symplectic groups
\cite[Corollary 4.8]{BLGHT11}. It acts transitively on the
pairs of isometries by left composition, giving geometric
connectedness. At each real prime the involutions on both sides
of each isometry have multiplier \(-1\). Their two eigenspaces
are complementary Lagrangians in perfect duality. Identifying
the positive eigenspaces and using the inverse dual maps on the
negative ones gives a real point over the parameter zero.

\proofstep{3}{The full \(p\)-adic representation}
To use the lattice we must identify the full \(p\)-adic realization
with the semisimple representation attached to the automorphic
form. First work at \(\ell\). The disjointness just imposed
retains the image of \(\ol T\) on the mod \(\ell\) cyclotomic
kernel. Thus the Dwork realization at \(\ell\) has absolutely
irreducible reduction on this kernel by Lemma~\ref{lem:monomial}.
In particular the full realization at \(\ell\) is absolutely
irreducible. Indeed a proper invariant subspace would, by intersection
with the lattice, give a nonzero proper residual subspace. The bound
on \(\ell\) gives adequacy by
\cite[Proposition 2.1.2]{BLGGT14}. At every prime above \(\ell\) the
parameter has positive valuation, so its \(M\)-th power minus
one is a unit. As \(\ell\equiv1\pmod M\), the realization is
crystalline and ordinary of weight zero by
\cite[Lemma~5.3(2), (3)]{BLGHT11}. Thus the character on the
\(i\)-th graded line of the decreasing filtration agrees on
the entire unit group with \(u\mapsto\prod_\tau \tau(u)^{i-N}\),
where \(\tau\) runs over the local embeddings
\cite[pp.~528--529]{BLGGT14}. The ordinary lift \(T\) of its reduction over
the chosen field supplies residual automorphy. Hence
\cite[Theorem 2.4.1]{BLGGT14} applies as on page 550 of
that paper. By
\cite[Lemma 5.1(2)]{BLGHT11} the monodromy is a single block above
\(l_*\) as well as above \(p\). Local-global compatibility
\cite[Theorem 2.1.1]{BLGGT14} gives the Steinberg twists at these
primes. To compare the two realizations, choose complex identifications
agreeing on \(\Q(\zeta_M)^+\). In the projector of
\cite[\S4]{BLGHT11} the character and its inverse occur with
equal coefficients, and the other factor is the average of the
identity and coordinate reversal. Thus its coefficients agree
under the two identifications. At a good prime of norm \(Q\), let
\(\Phi_Q\) denote the \(Q\)-power Frobenius of the special fibre.
For each automorphism \(g\) in the projector and \(d\geq 1\),
the differential of \(\Phi_Q^d\circ g\) vanishes, so its fixed
points are simple. By \cite[Theorem~1.1]{Hoy14}, their number
is the alternating trace of \(g^*(\Phi_Q^*)^d\).
The middle degree \(M-2\) is odd. In the other degrees the
hyperplane classes contribute \(\sum_{i=0}^{M-2}Q^{di}\),
since \(g\) preserves the hyperplane class
\cite[proof of Theorem~8.1]{Del74}. Consequently the trace in the middle degree is
\[
      \sum_{i=0}^{M-2}Q^{di}
          -\#\operatorname{Fix}(\Phi_Q^d\circ g).
\]
It is an integer independent of the coefficient prime. Multiply
these identities by the coefficients of the common projector and
sum over \(g\). After the Tate twist \((M-1-N)/2\) the two traces
still agree at every power of geometric Frobenius. By Chebotarev
and Brauer--Nesbitt the semisimplification of the \(p\)-adic
realization is the automorphic Galois representation.

Applying \cite[Theorem 2.1.1]{BLGGT14} at \(l_*\) to this semisimplification
shows that it too has single-block monodromy. On a direct sum the kernel of the monodromy operator has
dimension at least the number of nonzero summands. Its dimension
here is one. The semisimplification is therefore irreducible,
so the full realization is irreducible and isomorphic to it. In
particular the lattice furnished by the family is a lattice in
the automorphic Galois representation. Its reduction is the given
representation before semisimplification.

\proofstep{4}{Base change and the multiplier}
The construction gives a self-dual cuspidal representation over a
totally real field \(F_*\). Let \(B/\Q\) be the finite Galois
extension used for avoidance. Choose a rational prime \(q\)
such that \(\sqrt{-q}\notin BF_*\). Such a prime exists since
the quadratic fields \(\Q(\sqrt{-q})\) are pairwise distinct
and a number field has only finitely many subfields. Set
\(E_*=F_*(\sqrt{-q})\). Then
\([BE_*:E_*]=[BF_*:F_*]=[B:\Q]\).
In particular the avoidance required in (i) is preserved.
The \(p\)-adic realization stays absolutely irreducible over
\(E_*\) by Lemma~\ref{lem:singleblock}, applied at \(l_*\).
Lemma~\ref{lem:cyclic} gives the desired cuspidal representation
over \(E_*\) with single-block monodromy at all primes over
\(l_*\) and \(p\). We impose splitting above \(p\) and \(l_*\) in Lemma~\ref{lem:fields}.

The character in the first line of \eqref{eq:xi} is well-defined
since \(2\) is invertible in \(\Z_p\). It is residually trivial and
changes the symplectic multiplier \(\eps^{1-N}\) into
\(\omega^{1-N}\). Using \(W_0(c)J\) as in
\S\ref{subsec:polarization} gives the claimed integral polarized
model. The twist \(\xi\) is made only on the Galois side.
\end{proof}

\subsection{The final base field}\label{subsec:fields}

For \(i=0,1\) let \(\varpi_i\) be a uniformizer of the coefficient
discrete valuation ring of \(W_i\), denoted by \(\DD_i\). We use
\(\DD_0=\OO\) after extending coefficients if necessary. Write
\[
          H=G_{E\Cyc},\qquad \Gamma=\eps(G_E)
\]
for the groups after the base change below. By
Lemma~\ref{lem:singleblock} and \S\ref{sec:reduction} we may first
choose valuations \(c_i\) of basis determinants for the spans of
\(W_i\) on \(H_{E_*}\), for the full matrix algebra at \(i=0\)
and \(\Ac\) at \(i=1\). Fix a nonidentity element \(\gamma\) of
\(\eps(G_{E_*})\) of infinite order. Set
\[
  C_0=4c_0+v_{\varpi_0}(\gamma-1),\qquad C_1=4c_1 .
\]
We choose integers \(L_i>2C_i\), \(n_i\ge L_i+C_i\) with
\(n_i-C_i>c_i\). The reason for these bounds will appear in
Lemma~\ref{lem:path}. After extending coefficients, valuations
and precision bounds already imposed can all be multiplied by the
ramification index.

Let \(R\) be the set of primes away from \(p\) of the totally
real field lying below the finite ramification of \(W_1\) and
\(\pi_*\), together with the primes above \(l_*\). We may first
enlarge it by taking all primes over the same rational primes.
We use the same letter for its inverse image under subsequent base
changes. At the end of the construction put
\[
       T=R\cup\{v:v\mid p\},\qquad s=|T|,\qquad
       d=[F:\Q],\qquad D_v=[F_v:\Q_p]\quad(v\mid p).
\]
Fix an integer \(h\) with \(p^h>N\). Choose \(u_0\ge 2h\) so large that
every \(p\)-power root of unity of degree at most \(N\) over
\(E_*\) has order dividing \(p^{u_0}\). The same bound works over
extensions preserving \(\eps(G_{E_*})\). We allow ourselves
to increase \(u_0\) after prescribing the local fields at \(p\).

\begin{lemma}\label{lem:fields}
We may take a totally real tower \(F_*\subset F'\subset F\)
of soluble Galois extensions and
\(E=FE_*\), and use the base change \(\pi_0\) of \(\pi_*\), with
the following properties.
\begin{enumerate}
\item \(E/F\) is unramified at all finite primes and split at \(T\).
The joint residual and cyclotomic images and the two valuations
\(c_i\) are preserved. We have
\[
      G_F/H=\Gamma\times\langle c\rangle,\qquad
      \Gamma=
       \begin{cases}
         \Z_p^\times & p>2,\\
         1+2^\nu\Z_2,\quad \nu\ge2 & p=2 .
       \end{cases}
\]
In this product the representative \(c\) is complex conjugation,
whose cyclotomic value is \(-1\).
\item The residual representations are trivial locally on the
CM side at all primes above \(T\). At each prime above \(p\)
the local field contains \(\mu_{p^2}\).
The restrictions of \(W_i\) are trivial modulo \(\varpi_i^{n_i}\).
The representation \(\pi_0\) is an unramified twist of Steinberg
at each such prime. At these primes \(W_1\) is unramified and,
after a finite extension of the coefficient field, admits a full
stable integral flag on each block.
\item At primes above \(R\), \(W_1\) is unramified, \(W_0\) has
unipotent inertia, and the residue cardinality satisfies
\(q_v\equiv1\bmod p^{h+u_0}\). We may simultaneously require
\[
       u_0\ \ge\ \max_{v\mid p}
          \#\Mat_N(\OO_{F_v}/p^2\OO_{F_v}).
\]
\item The numbers \(d/s\) and \(\min_{v\mid p}D_v\) can be made
arbitrarily large. We can also require \(4\mid d\) and divide
the primes above \(p\) into \(2^a\) sets of identical lists of
local degrees for any prescribed \(a\ge2\).
\end{enumerate}
\end{lemma}

\begin{proof}
\firststep{The field to be avoided}
We give the order of the choices. After Proposition~\ref{prop:seed}
apply Lemma~\ref{lem:avoid} over \(E_*\), using the two residual
representations and the two finite truncations just specified.
Include the normal closure over \(F_*\) of the resulting field in
the field to be avoided over \(F_*\).

\proofstep{2}{The local extensions}
Prescribe finite Galois local extensions at the primes below \(T\)
and the primes of finite ramification of \(E_*/F_*\).
Include the completions of \(E_*\) at the latter primes as well
as at \(T\). At \(p\) include the fields for the desired congruences,
the roots of unity in (ii), and extensions killing the finite inertia
of the Steinberg twisting characters. We may require that the
absolute local groups on restriction lie in a fixed normal open
subgroup of \(G_{\Q_p}\) which fixes the inducing cosets and
kills the finite characters in the construction of \(W_1\).
By Lemma~\ref{lem:curve}(i) each summand is then unramified.
After a finite coefficient extension, triangularize Frobenius
on each block and intersect the resulting flag with the lattice.
These intersections are saturated, so they give an integral flag.
Finish the choices at \(p\), including the lower bounds on
the degrees, by taking sufficiently large unramified extensions
and then local normal closures. Compute the maximum in (iii)
using these fields and increase \(u_0\) accordingly.

At the old primes in \(R\) kill the entire residual action
and restrict further to make \(W_1\) unramified and the inertia
of \(W_0\) unipotent. This is possible by finiteness of inertia
on \(W_1\) and the monodromy theorem for \(W_0\). Enlarge by an
unramified local extension to impose the residue cardinality
condition and the required degree bounds, again taking local
normal closures.

\proofstep{3}{The totally real extensions}
Apply \cite[Lemma A.2.1]{BLGGT14}, prescribing split extensions at
all real primes. This realizes the prescribed completions
\emph{up to isomorphism}, so the upper bound in (iii) remains
valid. It also gives the required avoidance. To see the product
decomposition in (i), the restriction of \(\eps\) identifies
\(G_E/H\) with \(\Gamma\). The commutator of \(c\) with \(G_E\)
is contained in \(G_E\cap\ker\eps=H\), and \(c\) splits the
quotient of order two. Thus the product decomposition holds even
when \(-1\in\Gamma\). For
\(p=2\), \(E=F(i)\), so that this image is open in \(1+4\Z_2\).
For each of the finitely many rational primes involved in \(T\),
the sum of the local degrees over it is \(d\). Thus making the
local degrees large gives the required bound on \(s/d\). Finally
apply \cite[Lemma A.2.2]{BLGGT14} over this first field \(F'\)
with degree \(2^a\), requiring all real primes and all primes above
\(T\) to split. For avoidance take the compositum of \(F'\)
with the original avoidance field. Each prime above \(p\)
then contributes \(2^a\) copies of its completion. Both \(s\)
and \(d\) are multiplied by \(2^a\), proving (iv).

\proofstep{4}{Soluble base change}
Refine the two real extensions by subnormal series with
factors of prime order. After adjoining \(E_*\), each step is
cyclic of prime degree or trivial. At a step \(D'/D\) the
\(p\)-adic realization over \(D\) is \(r_p(\pi_*)|_{G_D}\)
by induction and comparison at good primes. Its restriction
to \(G_{D'}\) is absolutely irreducible by
Lemma~\ref{lem:singleblock}. Lemma~\ref{lem:cyclic} therefore
applies throughout the tower. The Steinberg twists persist,
since monodromy still has a single block. An unramified parameter
remains unramified, including at primes at which the field
extension ramifies. In particular \(\pi_0\) is spherical at
the primes above every inert prime.
\end{proof}

We now fix \(E/F\), taking the bounds in
\S\S\ref{sec:local}, \ref{sec:dimension} into account. At each
\(v\in T\) choose a prime \(\wt v\) of \(E\) above \(v\).
All local matrix conditions will be recorded on this side.
The other side is determined by \eqref{eq:polar}. We continue to
write \(W_0,W_1\) for the restricted, twisted representations.
Use an identification of their reductions with the representation
\(\Wbar\) and pairing \(P_*\) from \S\ref{subsec:polarization}.

\section{Marked deformation problems}\label{sec:marked}

We vary a fixed number of auxiliary primes, with residue
cardinalities tending to \(1\) in \(\Z_p\). Our limiting group is
characterized by its maps to finite groups. This permits us to
solve lifting problems at finite arithmetic levels, one Artin
quotient at a time. We retain the coefficients of the auxiliary
polynomials as part of the deformation data even when the local
representation does not determine them.

\subsection{The groups}\label{subsec:markedgroups}

Here and in the subsequent deformation problems over \(F\),
a subscript \(T\cup Q\) on an arithmetic Galois group lists the
finite primes. More precisely, \(G_{F,T\cup Q}\) abbreviates
\(G_{F,T\cup Q\cup\{v\mid\infty\}}\) in the notation of
\S\ref{subsec:main}, and similarly for \(Q=\varnothing\).
The integers \(s\) and \(t\) count only finite primes.\par
Take a finite quotient \(\Delta\) of \(G_{F,T}\) recording
\(E/F\), the polarized residual representation, the permutations
of the blocks in \eqref{eq:coarse}, and \(\eps\bmod p\). For a finite set
\(Q\) of additional primes write \(\Pi^+_{T\cup Q}\) for the
quotient of \(G_{F,T\cup Q}\) in which the kernel of the map to
\(\Delta\) is replaced by its maximal pro-\(p\) quotient.
The subgroup over \(E\) is denoted by \(\Pi_{T\cup Q}\) and the
kernel there of \(\eps\) by \(H_{T\cup Q}\). 
Thus \(\Pi^+_{T\cup Q}/H_{T\cup Q}=
\Gamma\times\langle c\rangle\). The representations under
consideration factor through these quotients. This is also true
of extensions of their images by finite \(p\)-group kernels,
in particular of the semidirect products used to record
one-cocycles. We will compute global cohomology on the arithmetic
groups \(G_{F,T\cup Q}\).

Fix \(h_1,\ldots,h_t\in H_T\), to be chosen in
\S\S\ref{sec:duality}--\ref{sec:discriminants}. Choose sets
\(Q_n\) of \(t\) distinct primes of \(F\) outside \(T\) split
in \(E\), with a labelling and choices of decomposition groups.
Here \(n\geq1\) indexes the levels and \(1\leq w\leq t\)
is a label. Let \(q_{w,n}\) denote the residue cardinality at
the prime with this label. At every split prime the chosen
prime of \(E\) above it is called the chosen side.
At the prime labelled \(w\) require that
\begin{equation}\label{eq:qaux}
   q_{w,n}\equiv1\pmod {p^n},\qquad
   \phi_{w,n}\longrightarrow h_w\quad\text{in }\Pi^+_T ,
\end{equation}
where \(\phi_{w,n}\) is arithmetic Frobenius on the chosen side.
Also require \(\phi_{w,n}\) to have trivial block permutation.
These requirements follow from Chebotarev applied to successively
larger finite quotients, choosing a representative in the prescribed
conjugacy class. We can take the underlying rational primes distinct
and outside any prescribed finite set. Choose as \(\tau_{w,n}\) the image of a generator of the
pro-\(p\) tame inertia quotient on this side.
In the relative quotient all other inertia at the prime dies.
Choose the lifts of the \(\phi_{w,n}\) with local
abelianization \(\Art(\varpi_{w,n})^{-1}\) for the uniformizers
used in the split Hecke operators. We match the image of
\(\tau_{w,n}\) in the local abelianization with a generator of
the \(p\)-part of the residue field units via reciprocity. This choice does not change
their images in the unramified quotients of the local groups.

\begin{lemma}\label{lem:marked}
After passage to a subsequence there is a finitely generated
profinite group \(\Pi^+\) with fixed markings at \(T\), at infinity,
and at \(1,\ldots,t\). It has the following properties.
\begin{enumerate}
\item There are surjections from a fixed finitely generated free
profinite group to \(\Pi^+\) and to all
\(\Pi^+_{T\cup Q_n}\). A homomorphism of the free group to a
finite group factors through \(\Pi^+\) if and only if it factors
through \(\Pi^+_{T\cup Q_n}\) for all sufficiently large \(n\).
Equivalently it suffices that it do so for infinitely many \(n\).
\item At an auxiliary marking the elements \(\phi_w,\tau_w\)
commute. The quotient by the closed normal subgroup generated by
the \(\tau_w\) is canonically \(\Pi^+_T\) with
\(\phi_w\mapsto h_w\). The maps from the fixed decomposition groups
are compatible with this quotient.
\end{enumerate}
\end{lemma}

\begin{proof}
\firststep{A common set of generators}
The group \(\Pi_T^+\) is finitely generated by the finiteness of
\(H^1\) with finite coefficients over the field cut out by
\(\Delta\) and the pro-\(p\) basis theorem. Lift a list of
generators to \(G_F\). Include in the list \(c\), each of the
chosen real conjugations, and generators of the local relative
quotients at \(T\). The local absolute Galois groups are finitely
generated \cite{JS23}. Adjoin the
\(2t\) moving generators. This list generates each
\(\Pi^+_{T\cup Q_n}\). In fact the kernel of the map to
\(\Pi^+_T\) is normally generated by the indicated inertia
images, by the universal property of the relative quotient.
In the Frattini quotient of the pro-\(p\) kernel over \(\Delta\)
all conjugates of these images are obtained using representatives
of \(\Delta\) from the fixed list of generators and their words.
The subgroup generated by the list thus intersects the pro-\(p\)
kernel in a subgroup surjecting onto its Frattini quotient.

\proofstep{2}{Passage to a subsequence}
Let \(\mathcal F\) be the free profinite group on this list and put
\(J_n=\ker(\mathcal F\to\Pi^+_{T\cup Q_n})\). A finitely generated
profinite group has only finitely many open normal subgroups of
each index. Passing to a diagonal subsequence, we may therefore
suppose that \(J_nU/U\) is eventually constant for every open
normal subgroup \(U\) of \(\mathcal F\). Write \(J(U)\) for this
constant value. For \(V\subset U\) the map \(J(V)\to J(U)\) is
surjective, as one sees by taking \(n\) large enough for the two
images to have stabilized. Thus \(J=\varprojlim_U J(U)\) has image
\(J(U)\) in every \(\mathcal F/U\). A map with kernel \(U\)
factors through \(\mathcal F/J\) precisely when \(J(U)=1\).
This proves \textup{(i)} for \(\Pi^+=\mathcal F/J\). Testing
the relations of the fixed local groups in the same finite
quotients gives the asserted local maps.

\proofstep{3}{The unramified quotient}
The tame relation
\(\phi_{w,n}\tau_{w,n}\phi_{w,n}^{-1}=\tau_{w,n}^{q_{w,n}}\)
becomes commutation by \eqref{eq:qaux}. Mapping the list to
\(\Pi_T^+\) by the prescribed limits gives a surjection killing
auxiliary inertia. Any finite quotient killing these elements
factors at all large levels through \(\Pi_T^+\), and the map out
of \(\Pi_T^+\) is determined on the fixed generators. Its values
on the auxiliary Frobenii are therefore the values at the \(h_w\).
This proves (ii).
\end{proof}

Write \(\Pi\) for the subgroup over \(E\) and \(H\) for the
cyclotomic kernel in \(\Pi\), using the quotient of
Lemma~\ref{lem:marked}(ii). Thus the notation \(H\) for the image
of \(G_{E\Cyc}\) on the two fixed representations is consistent.
Both \(\phi_w\) and \(\tau_w\) belong to \(H\). The kernel
of \(\Pi^+\to\Delta\) is pro-\(p\), as can be checked in each
finite quotient taken jointly with \(\Delta\). The same finite
quotient argument gives a useful approximation. For any \(g\in J\)
there are \(g_n\in J_n\) with \(g_n\to g\) in \(\free\). Indeed one
may match the projection of \(g\) to a successively larger finite
quotient for which stabilization has occurred.

\subsection{The three matrix algebras}\label{subsec:pattern}

Use \(\Ac\) as in \eqref{eq:coarse}, and set \(\Aa=\Mat_N\).
Define the strictly upper block ideal \(\rowrad\) by
\[
 \rowrad=\begin{cases}
 \Hom(Y,X) & (p>2),\\
 \Hom(Y,X)\oplus\Hom(Z,X)\oplus\Hom(Y,Z)&(p=2),
 \end{cases}
 \qquad \At=\Ac\oplus\rowrad .
\]
Here \(\Hom(Y,X)\) contains \emph{every} position from \(Y\)
to \(X\), including positions between different block labels.
We call \(\Ac,\At,\Aa\) the prescribed algebras. Each is spanned
by matrix units, contains the diagonal and is stable under
\(D\mapsto P_*{}^t D P_*\). For a prescribed algebra \(A\),
let \(D_A\) be its rank, \(f_A\) the number of indices \(a\)
for which \(e_{a,a^*}\) belongs to it, and
\[
          u_A=(D_A-f_A)/2,\qquad
          B_j=j(j+1)/2,\qquad u_j=j(j-1)/2 .
\]
Thus \(u_A\) is the rank of the difference between the identity
and this involution over every field. The diagonal blocks of
\(\At\) are those of \(\Ac\), whereas \(\Aa\) has a single
diagonal block. We write \(A_B\) for the specified algebra with
coefficients in \(B\).

Let \(P_g\) be the permutation matrix of \(g\in\Pi\) on the
blocks of \(\Ac\), using compatible numberings in paired blocks. These
matrices normalize \(A\), represent the group of permutations
and commute with \(P_*\). A lift of type \(A\) has fixed multiplier
\(\eta\), fixed component map, and satisfies
\begin{equation}\label{eq:cosets}
      r(g)\in A^\times P_g\quad(g\in\Pi),\qquad
      P\in A^\times P_*,\quad P={}^tP
\end{equation}
in the notation of \eqref{eq:polar}. The conditions are compatible
with the group law since \(P_*\,{}^t A P_*=A\). In particular
\(\Pi^+\) acts on \(A\) through the fixed-multiplier adjoint action,
by conjugation on \(\Pi\) and by \(X\mapsto-P\,{}^tX P^{-1}\)
on \(c\). All local permutations at \(T\) and at the auxiliary
markings are trivial. For a real conjugation \(c_v\), one has
\(c_vc\in H\), so its symmetric matrix \(P_v\) belongs to
\(A^\times P_*\) as well.

\subsection{Rings and frames}\label{subsec:frames}

Henceforth \(A\) in a subscript of a deformation ring stands
for one of \(\Ac,\At,\Aa\), whereas \(B\) usually denotes a
coefficient algebra.\par
Our coefficient category consists of complete Noetherian local
\(\OO\)-algebras with residue field \(k\) and local continuous
homomorphisms inducing the identity there. We may extend the
coefficient ring and residue field. A framed lift of type \(A\)
is a lift as in \eqref{eq:cosets} together with \(s\) frames
\(B_v\in A^\times\) reducing to \(1\), up to a common change of
basis in the strict congruence subgroup of \(A^\times\).
Our local matrix at \(v\in T\) is \(B_v^{-1}r|_{G_{E_{\wt v}}}B_v\).
Equivalently set the first frame to \(1\) and make no further
identifications. No quotient by scalar conjugations is taken.

At every auxiliary marking put
\begin{equation}\label{eq:poly}
 M_w=r(\phi_w),\quad U_w=r(\tau_w),\qquad
 U_w=1+f_w(M_w),\qquad f_w(X)=\sum_{j=0}^{N-1}b_{wj}(X-1)^j .
\end{equation}
The \(b_{wj}\) are independent parameters in the maximal ideal,
subject to the displayed matrix equation. Only the chosen side
carries this condition. It is invariant under change of basis,
and admits an unramified specialization \(b_{wj}=0\).
We write \(\mathbf b=(b_{wj})_{1\leq w\leq t,\,0\leq j<N}\)
for the full tuple.

Let \(L_A^\square\) be the completed tensor product over \(\OO\)
of the unrestricted framed local rings for \(A^\times\) at \(T\).
Include also in this base the weight ring
\begin{equation}\label{eq:lambda}
  \Lambda=\OO\Big[\!\Big[
     \prod_{v\mid p}\big(\OO_{F_v}^\times/
                         (\OO_{F_v}^\times)_{\rm tors}\big)^N
                      \Big]\!\Big],
\end{equation}
a power series ring in \(Nd\) variables over \(\OO\).
Here \({}_{\rm tors}\) denotes the torsion subgroup.
For each \(v\mid p\) and \(1\leq j\leq N\), the \(j\)-th
universal weight is the composite from \(\OO_{F_v}^{\times}\)
to the corresponding factor in \eqref{eq:lambda} and then to
\(\Lambda^\times\) by the group-like elements.
The weight variables are for the moment free. The global ring
\(R_A^{\rm pol}\) represents framed lifts with \eqref{eq:poly}
and these weight variables. It is an \(L_A^\square\)-algebra by
the chosen frames. We also use the unrestricted ring
\(R_A^{\rm big}\) with the \(b_{wj}\) retained and the last
matrix conditions in \eqref{eq:poly} omitted. Both are complete
Noetherian local rings. Indeed after the first frame is fixed,
use independent entries on the marked generators, subject to
the coset conditions and the closed ideal of relations. The
local and global groups in this presentation are finitely
generated. All conditions can equivalently be imposed on local
Artin rings.

Here are two useful consequences of Lemma~\ref{lem:marked}.
At finite level use exactly the same definitions on
\(\Pi^+_{T\cup Q_n}\), including the tame relation with
\(q_{w,n}\). In a common power series presentation the ideals
of both problems stabilize at every finite truncation, to the
corresponding ideals for \(\Pi^+\). In fact the truncated ambient
ring is finite and has only finitely many ideals. For each ideal,
test the tautological assignment in the corresponding quotient,
using Lemma~\ref{lem:marked}\textup{(i)} and the marked equations.
The defining ideal is the least ideal for which the test succeeds.
Since there are finitely many tests, they stabilize simultaneously.
The local structure maps stabilize in the same sense.

Secondly, if we solve a lifting problem with fixed
finite source and target rings at all sufficiently large arithmetic
levels, a solution over the limit group follows by retaining a
repeated assignment on the fixed list. We need no assertion about
\(H^2\) of a limit of profinite groups.

\begin{remark}\label{rem:localchange}
We will study base changes of \(R_A^{\rm pol}\) along maps out
of \(L_A^\square\), including changes that introduce flag variables.
All products of complete local rings are completed at the given
closed points. When a local condition is imposed by a projective
flag scheme we also use the corresponding fibre product of schemes
before completion. We will distinguish the dimension of the flag
scheme from that of its closed image when flags can move over
a given representation.
\end{remark}

\section{Local geometry}\label{sec:local}

We compare the ordinary flag schemes at \(p\) and the tame
deformation rings at the remaining primes of \(T\). The comparison
requires control of irreducible components after completion and
extension of coefficients. For complete local rings we use
geometric integrality in the sense of
\cite[\S3, before Lemma 3.3]{BLGHT11}, testing after every
finite extension of coefficients. For related ordinary
and tame deformation rings see \cite[\S6.2.6]{ACC23},
\cite[Lemma 3.15 and Proposition 3.16]{Tho12} and
\cite[Proposition 3.1]{ANT20}. We make no restriction of the form
\(p>N\).

\subsection{Flags at \(p\)}\label{subsec:ordflags}

For a prime \(v\mid p\) let \(L=E_{\wt v}=F_v\),
\(D=[L:\Q_p]\). We take \(D>u_N+1\). By a flag we mean a
full flag of direct summands, in order from subobject to quotient.
An ordinary flag for a framed representation is a stable flag on
whose successive quotients the characters on \(\OO_L^\times\)
under local reciprocity are the specified ordered weights, trivial
on the torsion subgroup. The characters on Frobenius lifts are
unrestricted. The resulting incidence scheme is projective over
the unrestricted local deformation space with weights, since
stability and the actions on the quotients are closed conditions.
For a block of size \(j\) we use just its \(j\) weight factors.

\begin{lemma}\label{lem:ordlocal}
For a trivial residual representation of dimension \(j\le N\),
the completions of this incidence scheme at all residual flags are
flat normal domains over \(\OO\) of relative dimension
\(j^2+D B_j\). Their special fibres are geometrically normal
domains. The same assertions hold with fixed standard flag and
relative dimension \((D+1)B_j\). In either construction the locus
of distinct ordered inertia characters is dense, in both fibres.
\end{lemma}

\begin{proof}
\firststep{The local presentation}
The local representation factors through the maximal pro-\(p\)
quotient. Write \(q_0=|\mu_{p^\infty}(L)|\). We have \(q_0>2\)
also for \(p=2\). By \cite[Theorem~7, p.~131]{Lab67} the group has
generators \(x_1,\ldots,x_{D+2}\) with the single relation
\[
       x_1^{q_0}[x_1,x_2]\cdots[x_{D+1},x_{D+2}]=1 ,
       \qquad [x,y]=x^{-1}y^{-1}xy .
\]
In particular \(D\) is even and \(x_1\) generates the torsion
in the abelianization. For the standard flag the matrices are
upper triangular, with \(x_1\) upper unitriangular. All other
diagonals are free. This describes the weights as well, since
the torsion-free part of the pro-\(p\) abelianization is the
product of the free unit part and a copy of \(\Z_p\).

\proofstep{2}{The dimension of the special fibre}
First consider the algebraic matrix scheme before completion.
There are \(u_j\) equations in a smooth ambient scheme of relative
dimension \(u_j+(D+1)B_j\). Over any algebraically closed field
in either fibre, on the open where a specified \(x_i\), \(i\ge3\),
has distinct diagonal entries, solve the relation for its partner
in the commutator. With the other matrices fixed this is a
conjugation equation between upper triangular matrices with the
same ordered distinct diagonal. Such a matrix is diagonalized
by a unique upper unitriangular matrix, regularly in the entries
after inverting the differences of the diagonal entries. The
solutions form a split torus torsor of dimension \(j\), and the
diagonal of the partner is arbitrary. These opens are smooth and
irreducible and have a common point, as one sees using diagonal
tuples. The complement has codimension at least \(D\) in the
ambient scheme, since it imposes one condition on each of \(D\)
independent diagonals. Its dimension is at most
\((D+1)B_j-2\). Each component has dimension at least
\((D+1)B_j\), so the fibre is a generically smooth irreducible
complete intersection, regular in codimension one. This proves
normality and integrality. The projections to the
free diagonal parameters are dominant on these opens.

\proofstep{3}{Distinct characters and flatness}
For distinctness on inertia one can work directly at the
completion. Changing a \(\Z_p\)-basis in the torsion-free
pro-\(p\) abelianization induces an automorphism of the
diagonal formal torus, given by \(\Z_p\)-powers in both
directions. Use a basis adapted to the free unit subgroup.
An equality of two inertia characters imposes \(D\)
independent parameter equations before imposing the
relation. Since \(D>u_j\), even after imposing the relation
the equality cannot hold on a component, in either fibre.

The special fibre regular sequence lifts to a regular sequence
giving a flat quotient over \(\OO\). Normality at the points of
the special fibre follows by flatness and normality of that fibre,
or by Serre's criterion. Completion preserves normality by
excellence, also after finite extension of the residue field.
At a varying residual flag a flag chart gives \(u_j\) further
independent parameters by conjugation, since the residual
representation is trivial. This gives the dimensions stated.
\end{proof}

For the full matrix problem the product of these local flag
schemes will be used before completion at any particular flag.
The flag scheme over a single \(v\) has irreducible closed
fibre, the flag variety. Each component meets that fibre by
properness over a local ring, and its closed points are unibranch
by Lemma~\ref{lem:ordlocal}. Thus the scheme is irreducible, and
the same argument works over \(k\). We will also use the following
observation about forgetting flags.

In the following lemma we write \(r\colon G\to\GL(V)\)
for the action on \(V\) and regard each character of \(I\)
as a homomorphism of algebras \(\kappa[I]\to\kappa\).
\begin{lemma}\label{lem:flagimage}
Let \(\kappa\) be an algebraically closed field, \(V\) an
\(N\)-dimensional representation of a group \(G\), and \(I\)
a normal subgroup. Let \(\lambda_1,\ldots,\lambda_N\) be distinct
characters of \(I\) invariant under \(G\). Suppose
\begin{align}
 \det(X-r(h))&=\prod_i(X-\lambda_i(h)) \quad(h\in I),\label{eq:inchar}\\
 (r(h_1)-\lambda_1(h_1))\cdots
 (r(h_N)-\lambda_N(h_N))&=0 \quad(h_i\in I).\label{eq:inproduct}
\end{align}
Then there is a unique stable flag with these ordered characters on
\(I\). In particular, on the distinct-character open the projection
of the ordinary flag scheme has finite fibres.
\end{lemma}

\begin{proof}
Put \(J_i=\ker(\lambda_i\colon\kappa[I]\to\kappa)\) and
\(V_i=J_{i+1}\cdots J_NV\), with \(V_N=V\). Since \(I\) is normal
and the characters are invariant under \(G\), each \(V_i\) is
\(G\)-stable. The elements \(h-\lambda_i(h)\), for \(h\in I\),
span \(J_i\) over \(\kappa\). Hence \eqref{eq:inproduct} gives
\(V_0=0\), and \(J_iV_i=V_{i-1}\) shows that \(I\) acts on
\(V_i/V_{i-1}\) through \(\lambda_i\).

Let \(m_i=\dim_\kappa(V_i/V_{i-1})\). Comparing traces in
\eqref{eq:inchar} gives
\(\sum_i(m_i-1)\lambda_i=0\) as functions on \(I\).
Distinct characters are linearly independent, so \(m_i=1\)
in \(\kappa\). In particular every \(m_i\) is positive, even
in positive characteristic. Since \(\sum_i m_i=N\), each \(m_i\)
is one as an integer. This proves existence. For any other flag
\(W_\bullet\) with the prescribed characters, one has
\(J_iW_i\subset W_{i-1}\). Descending induction gives
\(V_i\subset W_i\), hence equality by dimension.
\end{proof}

The characters from \eqref{eq:lambda} on inertia are read via
its image in the abelianization of the decomposition group.
Thus they have the invariance required in the lemma. Both equations
hold on a stable flag, in the indicated order, over any base ring.
For the last assertion of the lemma it suffices to use uniqueness
on geometric points.

\subsection{Tame primes}\label{subsec:old}

Fix \(v\in R\), write \(q=q_v\), and choose an arithmetic
Frobenius \(\Phi\) and a generator \(\Sigma\) of the \(p\)-part
of tame inertia, using the same symbols for their matrices.
Local lifts of the trivial representation are given by the
completion at the identity pair of
\[
  \Phi\Sigma\Phi^{-1}=\Sigma^q,\qquad
        (\Phi,\Sigma)\in\GL_N\times\GL_N .
\]
In fact wild inertia and the prime-to-\(p\) part of tame inertia
are trivial in every Artin lift. We use two quotients \(L_{v,1}\)
and \(L_{v,\chi}\), specified respectively by
\begin{equation}\label{eq:oldtype}
  \det(X-\Sigma)=(X-1)^N,\qquad
  \det(X-\Sigma)=\prod_{i=1}^N(X-\alpha_i).
\end{equation}
Here the \(\alpha_i\) are distinct \(p\)-power roots of unity of
order dividing \(p^h\), included in \(\OO\). We will take them to
be the values of characters of the residue field units under
reciprocity at the specified generator. Recall that \(p^h>N\)
and \(q\equiv1\bmod p^{h+u_0}\). The two special fibres agree as
schemes. By a branch we mean an irreducible component with its
reduced structure. We use this term separately for a whole ring
and for its special fibre.

We write \(\theta\in\{1,\chi\}\) for the choice of tame type
in \eqref{eq:oldtype}. Here \(1\) means that all \(N\) characters
are trivial, and \(\chi\) denotes the collection of the \(N\)
chosen characters at each \(v\in R\). The notation suppresses
the dependence of the \(\alpha_i\) on \(v\).
Compare \cite[Lemma 3.15 and Proposition 3.16]{Tho12} for the
matrix schemes and their completions at the trivial residual
representation. We give the argument in our range of \(q\),
keeping track of the partition at specialization and of
extensions of the coefficient ring.

\begin{proposition}\label{prop:old}
The following hold after any finite extension of coefficients.
\begin{enumerate}
\item The branches of the common special fibre are geometrically
integral of dimension \(N^2\), indexed by the Jordan partitions
of \(\Sigma-1\). The unramified locus is the branch indexed by
\((1,\ldots,1)\).
\item Every branch of either whole ring is flat over \(\OO\)
of relative dimension \(N^2\). On the side \(1\), each generic
point of a special branch lies on just one branch of the whole
ring. Its generic Jordan partition is the one indexing that
special branch.
\item On the side \(\chi\) there is a single branch of the whole
ring.
\end{enumerate}
\end{proposition}

\begin{proof}
\firststep{The components of the special fibre}
Write \(J=\Sigma-1\). Before completion the special fibre has
\(J^N=0\) and \((1+J)^q=1+J\), by the bound on \(q-1\).
Its points are commuting pairs with \(J\) nilpotent and \(\Phi\)
invertible. For a partition \(\lambda\), the centralizer algebra
of the corresponding nilpotent matrix is
\[
           \End_{k[t]}\left(\bigoplus_i k[t]/t^{\lambda_i}\right)
\]
of dimension \(\sum_{i,j}\min(\lambda_i,\lambda_j)\).
Its unit group is smooth and geometrically irreducible.
The orbit calculation gives a geometrically irreducible stratum
of dimension \(N^2\) for every partition. The closures are distinct,
since each stratum is open in its closure and the strata are
disjoint of the same dimension. In the variables \(\Phi-1,J\),
the closures obtained by first allowing noninvertible \(\Phi\)
are homogeneous cones. Indeed one may scale both variables, and
invertibility of \(\Phi\) cuts out a dense open in every stratum.
All pass through the origin. Their reduced local rings there remain
geometrically integral upon completion, since their associated
graded rings are the coordinate rings of the cones. This proves (i).

\proofstep{2}{The generic points for type \(1\)}
On side \(1\) put \(f(X)=(1+X)^q-1\). For a standard Jordan
block \(J_r\) the columns \(f(J_r)^{r-i}e_r\), \(1\le i\le r\),
form an integral basis since their leading coefficients are
\(q^{r-i}\). In it \(f(J_r)\) is the standard block. Thus, for
a fixed partition, the scheme of conjugacies between the standard
\(J\) and \(f(J)\) is a torsor for its smooth centralizer, with
a section over \(\OO\). In particular the characteristic-zero
strata again have dimension \(N^2\).

We check the local assertion at the generic point of a special
stratum. On a dense open, \(\Phi\) has as many distinct eigenvalues
as there are Jordan blocks of \(J\). This is the maximum, since
each primary summand contains at least one block, and it is attained
by taking different scalars on the blocks. Here \(J\) is cyclic
on each primary summand. Pass to an \'etale neighbourhood factoring
the characteristic polynomial of \(\Phi\) into its pairwise coprime
primary factors lifted from the point. This gives a decomposition
into \(\Phi_i\)-summands. The tame relation implies
\[
           \Phi J^a=q^a J^a\Phi+\sum_{b>a}c_{ab}J^b\Phi .
\]
Starting at \(a=N-1\) and descending, the off-diagonal blocks
of \(J^a\) vanish. Indeed the operators
\(X\mapsto\Phi_i X-q^a X\Phi_j\) for \(i\ne j\) are invertible
at the point and in a neighbourhood, by coprimality and
\(q\equiv1\bmod p\). On the reduction each diagonal block of
\(J\) has characteristic polynomial a pure power of \(X\), as
can be tested at field points. On the cyclic open impose those
polynomial equations on the blocks. The resulting scheme has the
same underlying space locally and is smooth over \(\OO\).
To see this, choose the decomposition into summands, then the
cyclic nilpotent on each, then a conjugacy with its image under
\(f\). The decompositions form a smooth homogeneous space.
A cyclic vector gives local sections for the orbit maps for
the nilpotents, and the last choices are the smooth torsors above.
Coprimality for \(\Phi\) is open, and the decomposition is uniquely
recovered from its chosen factors. This proves smoothness of the
reduction here and identifies the partition in the generic fibre.

\proofstep{3}{Passage to the completion}
Consequently every special branch on side \(1\) lifts and there
is a unique branch above its generic point. These assertions persist
under completion. In detail, completion of a local ring essentially
of finite type over \(\OO\) is a regular morphism of rings by
excellence \cite[7.8.3]{EGAIV2}. We also use here and below
that complete Noetherian local rings are excellent and that
normalization of a reduced excellent ring is finite. The completed
reduction is reduced, and above the
indicated regular locus it is regular. The generic points of the
completed special branches contract to the corresponding generic
points by (i) and flatness. The same description exhibits flatness
there. Hence there are no vertical components. The dimension
assertion follows from the orbit calculation and the dimension
formula at the closed point, using equidimensionality of the
completion of each excellent local domain.

\proofstep{4}{Lifting the special fibre for type \(\chi\)}
On side \(\chi\), the second polynomial in \eqref{eq:oldtype}
divides \(X^{q-1}-1\) over \(\OO\), so the tame relation is just
commutation. In characteristic zero the scheme is smooth of
dimension \(N^2\), by the regular semisimple orbit and its torus
centralizer. On the dense special open considered above,
\(\Phi_i=P_i(J_i)\) on each block. Assign the different
\(\alpha_j\) to the blocks in groups of the prescribed sizes.
In cyclic bases take
\[
    \wt\Sigma_i=\diag(\alpha_j)_{j\text{ assigned to }i}(1+J_i),
       \qquad \wt\Phi_i=\wt P_i(\wt\Sigma_i-1),
\]
where the \(J_i\) are standard blocks and the coefficients of
\(P_i\) are lifted. This lifts every geometric closed point of
the open, after extending coefficients and lifting bases. It
excludes vertical components before completion and hence also
after completion, by flatness of completion. The dimensions are
as on side \(1\).

\proofstep{5}{Connectedness after inverting \(p\)}
It remains to check connectedness after completion and inversion
of \(p\) on side \(\chi\). This ring is regular by excellence,
and its maximal points are defined over finite extensions of
\(\Frac(\OO)\), with matrices integral and congruent to the identity,
by \cite[Lemma 3.3(1)]{BLGHT11}. At such a point choose a common
stable flag, intersect it with the lattice, and use an adapted
integral basis. Multiply each strictly upper entry in position
\((i,j)\) of both matrices by \(z^{j-i}\). This preserves the
equations by diagonal conjugation and specialization. At \(z=0\)
both matrices are diagonal, and we can move \(\Phi\) linearly to
\(1\). Returning to the original basis we are left with an
integral conjugate of a diagonal pair. Every such conjugacy,
including a permutation, is a product of elementary and diagonal
matrices over the valuation ring. Move diagonal factors next to
the diagonal pair and interpolate elementary factors by scaling
their entries by \(z\). These paths lead to one fixed diagonal
pair. All substitutions define maps from the completed ring to
a restricted power series ring \(\OO'\langle z\rangle\), since
the entries of the differences from the identity have Gauss norm
less than one. An idempotent after inversion of \(p\) therefore
takes the same value at every maximal point. This proves connectedness
and hence integrality of the regular generic fibre. The argument
applies after every finite coefficient extension.
\end{proof}

\subsection{Products and normalization}\label{subsec:products}

For side \(1\) the correspondence of whole branches with special
branches is bijective. Indeed a whole branch has special fibre
of dimension \(N^2\) and so contains the generic point of some
special branch. The generic partition of that whole branch then
determines the special branch uniquely by
Proposition~\ref{prop:old}(ii). This also proves geometric
integrality of each whole branch. After a finite coefficient
extension the minimal primes over the branch contract to its
generic point by flatness and are minimal on the extended
space by incomparability. They all have the same generic
partition. There can only be one such prime by the result
over the extended coefficients. The ring remains reduced by
flatness and separability after inverting \(p\). On side
\(\chi\) the same geometric integrality follows from the
argument with the paths.

Take the completed tensor product of the old local rings, using
one side at all primes. On the whole space its branches are the
products of the branches just described, and similarly for the
special fibre. These products are geometrically integral, with
dimensions obtained by adding relative dimensions. Each special
generic point lies on precisely one whole branch on each side.
These assertions follow from \cite[Lemma 3.3(2)--(7)]{BLGHT11}.
We write \(\boldsymbol\lambda=(\lambda_v)_{v\in R}\), where
\(\lambda_v\) is the partition of \(N\) given by the sizes of
the Jordan blocks of \(\Sigma-1\) at the generic point of the
special branch at \(v\). We denote by \(\boldsymbol 0\) the list
with \(\lambda_v=(1,\ldots,1)\) for every \(v\in R\).

For the purpose of proving local irreducibility we take the
normalization of the chosen product branch, on the whole space
or on the special fibre as appropriate. This is a finite local
extension with the same residue field. Indeed the normalization
is finite by excellence and local by completeness and integrality.
A nontrivial residue extension would lift by Hensel's lemma to
a constant unramified extension inside the fraction field,
contradicting geometric integrality. In particular there is just
one geometric point over the closed point. Normalizing after
forming the product avoids any need for normality of a product
of ramified factors.

\begin{lemma}\label{lem:normalbase}
Adjoining the local ordinary graphs of Lemma~\ref{lem:ordlocal}
to this normal base, with completion at specified residual flags,
gives a normal local domain. Its dimension is the dimension of the
base plus the sum of the relative dimensions of the ordinary
graphs. The same holds starting from any excellent complete
normal local domain in the coefficient category, including a
coefficient DVR in characteristic \(p\). One may also adjoin free
variables.
\end{lemma}

\begin{proof}
For one graph over such a ring \(C\) we have
\(C'=C[[x_1,\ldots,x_a]]/(f_1,\ldots,f_b)\), with the reductions
of the equations a regular sequence. Thus \(C'\) is flat over
\(C\) by the local flatness criterion, with the indicated dimension.
The map \(C\to C[[x_1,\ldots,x_a]]\) is regular by excellence.
The Koszul resolution of \(C'\) remains exact on each fibre by
flatness over \(C\). Thus the local rings of the fibres are
complete intersections in regular local rings. They are
Cohen--Macaulay, so the flat local depth formula and \(S_2\)
for \(C\) give \(S_2\) for \(C'\). The locus where the relative Jacobian has rank
less than \(b\) has codimension at least two on the closed fibre,
by the calculation with the commutators, including the flag
chart. It has codimension at least two in \(C'\) as well. Indeed
intersecting with a system of parameters of \(C\) drops dimension
by at most \(\dim C\), and \(C'\) is equidimensional and catenary.
Equidimensionality follows from the regular sequence in the
power series domain. Every point of height at most one thus lies
over a regular point of \(C\), by flatness, and has a unit Jacobian
minor. In the regular ambient local ring the differentials then
imply independence of the equations modulo the square of the
maximal ideal, proving regularity. This gives \(R_1\), and the
result follows by induction.
\end{proof}

For the full matrix problem write \(L\) for such a completed
local base, with flags at \(p\) and one normalized old branch.
Its dimension is
\begin{equation}\label{eq:dimL}
      \dim L=sN^2+dB_N+\delta,\qquad
      \delta=\begin{cases}
        1 & \text{on the whole space},\\
        0 & \text{on the special fibre}.
      \end{cases}
\end{equation}
It carries the structural map from \(L_{\Aa}^\square\).
We also use the version without completion at a flag, namely the
projective incidence scheme over the completed matrix base with
the indicated finite change at the old primes. Its normality
can be checked at the closed points of the closed fibre,
by properness and faithful flatness of completion. In subsequent
arguments the passage from a flag to its image in the matrix
problem will always retain the ordered weights.

\section{Duality and a finite test on the cyclotomic kernel}\label{sec:duality}

Fix a prescribed algebra \(A\). Let \(\DD\) be a complete discrete
valuation ring with uniformizer \(\pi\), finite residue field and
a local map from \(\OO\), in either characteristic. Write
\(B=\DD/\pi^l\) for an integer \(l\geq1\) and let \(\ell\) denote length over \(\DD\).
Fix a \(B\)-point of \(R_A^{\rm pol}\). We first compute
the relative tangent space and the group in which the obstruction
to lifting takes its values. We then give a finite test for the
dual classes. The same test will be needed for subalgebras of
the tangent module.

Let \(M\subset A_B\) be a unital subalgebra, a direct summand as
a \(B\)-module, of rank \(a\). Assume
\begin{equation}\label{eq:smallmodule}
  r(H)\subset M,\qquad
  r(g)M r(g)^{-1}=M\ (g\in\Pi),\qquad
  P\,{}^t M P^{-1}=M.
\end{equation}
Thus \(M\) has the restricted adjoint action of
\S\ref{subsec:pattern}. Set \(M'=M^\vee(1)\), where
\(M^\vee=\Hom_B(M,B)\) has bimodule structure
\((xYz)(b)=Y(zbx)\). We write \(\tr(Yx)=Y(x)\) and use cyclic
notation for products with exactly one dual factor. This convention
works even when the trace form on \(M\) is degenerate. The duality
identification in \S\ref{subsec:notation} follows since the kernel of
an additive character nontrivial on the socle of \(B\) contains
no nonzero ideal. Its \(B\)-multiples give the entire character
group, by cardinality.

For \(M=A_B\) we study both tangents and lifting obstructions.
For smaller \(M\) we use only linear conditions on cocycles. This
distinction allows the algebra to vary with the point.

\subsection{The local pairing}\label{subsec:auxpair}

At a marking write \(M_0=M_w,\ U=U_w,\ f=f_w\). Let
\(df_{M_0}(V)\) denote the coefficient of \(z\) in
\(f(M_0+zV)\) modulo \(z^2\), with the coefficients of \(f\)
fixed. It is defined on \(M\) and its dual by the same formula
using left and right multiplication. For first variations
\(X=\dot M_0M_0^{-1}\), \(Z=\dot U U^{-1}\), the condition is
\begin{equation}\label{eq:localder}
           ZU=df_{M_0}(XM_0)+P_0(M_0),\qquad \deg P_0<N .
\end{equation}
A dot denotes the coefficient of \(z\) in a first-order
variation over \(B[z]/(z^2)\). Thus
\(P_0(T)=\sum_{j=0}^{N-1}\dot b_{wj}(T-1)^j\).
Here \(X\in M\) and the \(N\) coefficients of \(P_0\)
are arbitrary. Both \(M_0\) and \(U\) are units of \(M\) by
\eqref{eq:smallmodule}, so the equation is defined within \(M\).
In all finite computations we take the arithmetic
level so deep that \(q_{w,n}\) acts as \(1\) on the coefficients
and exponentiation by \(q_{w,n}\) is the identity on the finite
\(p\)-groups of inertia under consideration. This is possible
for each fixed coefficient ring, including a specified extension
of it. In particular \eqref{eq:localder} gives genuine local
variations, since a matrix commutes with every polynomial in it.

In the orthogonality condition, \(P_0\) ranges over all
polynomials in \(B[T]\) of degree less than \(N\).
The local pairing is cup product followed by evaluation
\(M\otimes_B M^\vee(1)\to B(1)\) and local duality. At an
arithmetic level we abbreviate the completion at the prime
labelled \(w\) to \(F_w\).
\begin{lemma}\label{lem:pairing}
For a cocycle \(y\) with coefficients in \(M'\), put
\(Y=y(\phi_w)\), \(V=y(\tau_w)\). Orthogonality under local
duality to the variations \eqref{eq:localder} is equivalent to
\begin{equation}\label{eq:orth}
      VU=df_{M_0}(YM_0),\qquad
      \tr(P_0(M_0)YU^{-1})=0\quad(\deg P_0<N).
\end{equation}
In particular \(\tr(YM_0)=0\).
\end{lemma}

\begin{proof}
\firststep{The linearized relation}
The cup product vanishes if and only if
\begin{equation}\label{eq:tameclass}
    \tr\big(X M_0 V M_0^{-1}-Z U Y U^{-1}\big)=0 .
\end{equation}
Here vanishing is with coefficients in \(B(1)\). It gives
the annihilator for the Tate pairing as well. Indeed, if the
exponent of \(B\) is \(p^b\), a generating additive character
takes values in \(\Z/p^b\), and together with its \(B\)-multiples
gives all such characters. They detect classes in
\(H^2(F_w,B(1))\) by local duality, or by decomposing \(B\)
into cyclic groups and using the local invariant map. The
space of variations is a \(B\)-module.

\proofstep{2}{The cup product at finite level}
We recall the calculation at the actual level. Wild inertia and
the prime-to-\(p\) part of tame inertia have no positive cohomology
with these coefficients and act trivially. In the resulting tame
group the central extension for the cup product is tested on
\(\phi\tau=\tau^{q_{w,n}}\phi\). The two products of lifted
generators contribute the evaluations of the cup cocycle on
\([\phi\mid\tau]\) and \([\tau\mid\phi]\). In the extra power of
the lift of \(\tau\) the correction to the central coordinate
is zero for sufficiently deep \(n\). Indeed the cocycles and
module actions factor together through a finite semidirect
product of bounded order for fixed \(B\). The cup extension of
that finite image by \(B(1)\) still has bounded order, and the
lift of the inertia image has \(p\)-power order. Thus its
\(q_{w,n}\)-th power is itself in this finite extension.
The action on \(B(1)\) is trivial here. The relation value is
unchanged by the choice of lifts, since \(q_{w,n}-1\) kills \(B\).
If it vanishes the lifts give a splitting by the tame presentation.
This proves \eqref{eq:tameclass} using the inhomogeneous cup
formula.

\proofstep{3}{Variation of the coefficients}
Varying the coefficients in \eqref{eq:localder} gives the second
condition in \eqref{eq:orth}. For the remaining terms use
\[
  \tr\big(df_{M_0}(X')Y'\big)
        =\tr\big(X'df_{M_0}(Y')\big).
\]
This follows by interchanging the two powers of \(M_0\) in the
sum for the derivative of each monomial. Vary \(X'=XM_0\)
freely. We obtain \(VM_0^{-1}=df_{M_0}(YU^{-1})\), equivalent to
the first condition of \eqref{eq:orth} since \(U\) commutes with
\(M_0\). Finally take \(P_0(M_0)=M_0U\) using Cayley--Hamilton.
\end{proof}

\subsection{The tangent and obstruction groups}\label{subsec:obstruction}

Let \(\XX_B(M)\) be the module of cocycles with values in
\(M\) together with frame variations \(m_v\in M\) at \(v\in T\)
and coefficient variations at the auxiliary primes. Require that
the local cocycle at \(v\in T\) be \(g\mapsto m_v-gm_v\),
with the first \(m_v\) set to zero, and impose
\eqref{eq:localder} at each auxiliary prime. There is no
condition at infinity. For \(M=A_B\) this is the module
\(\XX_B\) of relative first variations over \(L_A^\square\),
using the left logarithmic derivative both on the group and on
the frames. In general it is a linear problem defined independently
of any choice of frames in \(M^\times\).

Let \(\YY_B(M)\), abbreviated to \(\YY_B\) when \(M=A_B\),
consist of global
\(H^1\)-classes with coefficients in \(M'\), unrestricted at
\(T\), orthogonal to \eqref{eq:localder} at the markings and zero
on each real group. We may define these groups either using
\(\Pi^+\) or using the corresponding \(G_{F,T\cup Q_n}\) for all
large \(n\). Indeed all representations with their cocycles are
finite assignments into fixed finite groups, including the
semidirect products, and factor through the relative quotients.
The same is true of the tests for coboundaries and the fixed
local conditions. Lemmas~\ref{lem:marked} and \ref{lem:pairing}
give the asserted identification at fixed precision.

\begin{proposition}\label{prop:PT}
Put \(g_A=Nt-du_A\). Then
\begin{equation}\label{eq:PT}
 \begin{aligned}
   \ell\XX_B(M)
    &= Nt l-\sum_{v\mid\infty}
           \big(h^0_v(M)-h^1_v(M)\big)
                +\ell\YY_B(M)-h^0(M'),\\
   \ell\XX_B&=g_A l+\ell\YY_B-h^0(M')\qquad (M=A_B).
 \end{aligned}
\end{equation}
Here \(h^i\) denotes the length of the indicated cohomology
group, with ordinary invariants in degree zero. Suppose now that
\(M=A_B\). Consider a surjection \(S'\twoheadrightarrow S\) of finite
local coefficient algebras with square-zero kernel \(J\).
Suppose that \(S\to B\) carries the given \(S\)-point to
our \(B\)-point and that \(J\simeq B\) as an \(S\)-module
via this map. For this problem, with prescribed local lifts
at \(T\),
the obstruction at a sufficiently deep arithmetic level belongs
to a group dual to \(\YY_B\). Its vanishing is equivalent to
solvability at that level.
\end{proposition}

\begin{proof}
\firststep{The real primes}
Work on the arithmetic group. At a real prime \(v\) the
cyclic cohomology formula gives
\begin{equation}\label{eq:real}
 \begin{aligned}
   h^0_v(M)-h^1_v(M)&=\ell M-\ell\ker(1+c_v\mid M)\\
       &=\ell\im\big[M\longrightarrow\Mat_N(B),\
                 X\longmapsto XP_v-{}^t(XP_v)\big].
 \end{aligned}
\end{equation}
Indeed \(1+c_v\) acts by the difference between the identity
and the adjoint involution for \(P_v\). For \(M=A_B\), right
multiplication by \(P_v\) gives \(A_BP_*\), whose symmetric
part is free of rank \((D_A+f_A)/2\). Hence the right hand side
is \(u_A l\), also when \(p=2\) and \(H^1(F_v,M)\) may be nonzero.

\proofstep{2}{The tangent space}
Let \(L_v\subset H^1(F_v,M)\) be the local conditions after
forgetting frames and the kernels of coefficient variations.
They are zero at \(T\), the images of \eqref{eq:localder}
at the markings, and the full groups at infinity. Let
\(H^1_L(M)\) denote the subgroup of global \(H^1\) consisting of
classes whose restriction at each \(v\) belongs to \(L_v\). By
Poitou--Tate and the local and global Euler characteristic
formulas \cite[Chapter I, \S\S2, 4 and 5]{Mil86},
\begin{equation}\label{eq:selmer}
 \ell H^1_L(M)-\ell\YY_B(M)
 = h^0(M)-h^0(M')+\sum_v(\ell L_v-h^0_v(M)),
\end{equation}
where the sum runs over \(T,Q_n\) and infinity and \(h^i\)
denotes length. All terms \(h^0_v\) here are ordinary invariants.
With our convention at real primes, exactness and local
duality first give the right hand side in the form
\[
 h^1(M)-h^2(M)-h^0(M')
       +\sum_v(\ell L_v-h^1_v(M)+h^2_v(M)).
\]
Use \(h^1_v=h^2_v\) at real primes, the finite local Euler
characteristics, and
\(h^0-h^1+h^2=\sum_{v\mid\infty}(h^0_v-\ell M)\) globally.
This gives \eqref{eq:selmer}.

Restoring the frames adds
\(\sum_{v\in T}h_v^0(M)-h^0(M)\) to the tangent length.
Indeed passing from global classes to cocycles adds
\(\ell M-h^0(M)\), a choice of a frame variation at \(v\)
adds \(h_v^0(M)\), and a simultaneous change of basis,
free on the first frame, removes \(\ell M\).
At a marking the space of pairs consisting of a cocycle and
coefficient variations has length \((a+N)l\) by
\eqref{eq:localder}. Coboundaries are allowed and have length
\(a l-h^0_v(M)\). Consequently \(\ell L_v\) plus the length
of the coefficient kernel is \(Nl+h^0_v(M)\). Substituting
this and \eqref{eq:real} gives \eqref{eq:PT}.

\proofstep{3}{The global obstruction class}
For the obstruction let \(M=A_B\). At a real prime we can lift
the entries of \(P_v\) in symmetric pairs in \(A P_*\), which is
stable under transpose. Invertibility persists and symmetry is
exactly the order-two relation. Thus a local lift always exists
there and all local variations are allowed.
Choose a continuous global cochain lift, respecting
cosets and multiplier, and lift the frames. At \(T\) use the
prescribed local lifts in these frames, at the markings lift
Frobenius and the polynomial coefficients freely and define
inertia by the polynomial, and at infinity use the symmetric
lifts above. Write \(\Sigma=T\cup Q_n\cup\{v\mid\infty\}\). Use
the compactly supported cochain complex, namely the shifted
cone of restriction with Tate cochains at real primes. Its
differential is \((a,b)\mapsto(da,\operatorname{res}a-db)\).
The multiplication error of the global lift \(s'\) is
\[
            a(g,h)=s'(g)s'(h)s'(gh)^{-1}-1\in M,
\]
using the linear identification of the fixed-multiplier kernel
with \(M\). Here subtraction of \(1\) is on the matrix part.
For each prime let \(s'_v\) be the local lift transported to
the global basis and put \(b_v(g)=s'(g)s'_v(g)^{-1}-1\).
Then \(da=0\) and \(db_v=\operatorname{res}_v a\). Changing
the global lift changes the pair by a boundary. The changes of
local lifts give the images of the allowed \(L_v\), and changing
frames gives local coboundaries.

\proofstep{4}{Duality and the lifting criterion}
Thus we obtain an obstruction in
\[
       \Hc^2(G_{F,\Sigma},M)\big/
                \partial\Big(\bigoplus_{v\in\Sigma} L_v\Big).
\]
Here \(\partial\) is the connecting map from local degree-one
cohomology to degree-two compactly supported cohomology for
the cone above, restricted to the indicated local conditions.
By compact support duality \cite[\S4.2, especially
Theorems 4.2.5--4.2.6]{Lim12}, the group before quotienting
is dual to \(H^1(G_{F,\Sigma},M')\). Under the cup product
pairing, a class \(\partial(b)\) pairs by the sum of local
invariants with the restrictions of a dual class, up to
a common sign. This identifies the dual of the quotient with
\(\YY_B\), naturally in the kernel. These statements include
dyadic coefficients at real primes. The groups in degrees one
and two there agree with ordinary cohomology, and the
degree-zero norms do not affect the coboundaries in degree one.

If the class is zero, a global one-cochain corrects the
multiplication error and local zero-cochains correct the frames.
At the markings a local coboundary is already a permitted
variation. Every allowed class lifts to a choice of coefficient
variations by definition. Conversely a solution gives precisely
these corrections. The construction is functorial for maps of
the square-zero kernels, and works with a finite direct sum of
copies of \(B\) by the same proof.
\end{proof}

\begin{corollary}\label{cor:relations}
Let \(h_A=\dim_k\YY_k\) and \(e_A=\dim_k H^0(\Pi^+,A_k^\vee(1))\)
at the residual point. Then \(e_A\le N^2\), and there is a
presentation
\begin{equation}\label{eq:presentation}
 R_A^{\rm pol}=L_A^\square[[x_1,\ldots,x_{a_A}]]/I_A,\qquad
   a_A=g_A+h_A-e_A,\qquad \#\text{generators of } I_A\le h_A .
\end{equation}
The same bounds apply after any completed local base change,
without a minimality assertion.
\end{corollary}

\begin{proof}
The first bound follows from \(D_A\le N^2\).
For a relatively minimal
power series presentation \(P\to R_A^{\rm pol}\) the number of
variables follows from \eqref{eq:PT} and \(I_A\subset
\mm_{L_A^\square}P+\mm_P^2\).
Consider
\[
      P/(\mm_P I_A+\mm_P^b)\longrightarrow P/(I_A+\mm_P^b).
\]
Apply Proposition~\ref{prop:PT} to the tautological assignment
on the right and the local lifts given by the base on the left.
Write \(J_b\) for the kernel. It is killed by \(\mm_P\).
The obstruction is an element of \(\YY_k^\vee\otimes_k J_b\)
by functoriality in the kernel. Equivalently it is a map
\(\YY_k\to J_b\). If \(\dim_k J_b>h_A\), choose a nonzero
linear functional \(J_b\to k\) vanishing on the image of this
map. Pushing out by this functional gives an extension by \(k\)
to which the tautological assignment lifts. We may make the calculation at a level large enough
for Lemma~\ref{lem:marked} to hold for every one of the finitely
many assignments and quotients involved. The lift gives a second
map from \(P\) into that extension, agreeing with the natural
map on the base and modulo the kernel, and annihilating \(I_A\).
But changing the variables by elements killed by \(\mm_P\)
does not change any value on \(I_A\) by relative minimality.
This contradicts the choice of the nonzero quotient of \(J_b\).
By Artin--Rees, \(I_A\cap\mm_P^b\subset\mm_P I_A\) for large
\(b\), so then \(J_b=I_A/\mm_P I_A\). Nakayama's lemma gives
the bound. A completed local base change carries the displayed
presentation to one with the same numbers of variables and
relations.
\end{proof}

\subsection{A single finite quotient}\label{subsec:double}

We now choose part of the list of markings in
\S\ref{subsec:markedgroups}. The auxiliary primes will test
dual classes even when their residual Frobenius has repeated
eigenvalues.

\begin{proposition}\label{prop:finite}
There is a finite quotient \(\Delta_1\) of \(\Pi_T^+\) depending
only on the fixed data and \(N\) with the following property.
Suppose the list \(h_w\) meets every fibre of
\(H_T\to\im(H_T\to\Delta_1)\). For every prescribed \(A\), every
\(B\)-point as above, every \(M\) as in \eqref{eq:smallmodule}
and every \(y\) representing a class of \(\YY_B(M)\),
\begin{equation}\label{eq:tracezero}
                   \tr(y(h)r(h))=0\qquad(h\in H).
\end{equation}
The conclusion allows arbitrary additional markings.
\end{proposition}

\begin{proof}
\firststep{A square-zero extension of the image algebra}
Consider the algebra with square-zero ideal
\[
     \mathcal E=M\ltimes M^\vee,\qquad
     (X,Y)(X',Y')=(XX',XY'+YX').
\]
On \(H\), where both \(\eps\) and \(\eta\) are trivial,
\[
             \wt r(h)=(r(h),y(h)r(h))
\]
is a representation into its units. By Lemma~\ref{lem:pairing},
\begin{equation}\label{eq:double}
 \wt r(\tau_w)=1+f_w(\wt r(\phi_w)),\qquad
              \tr(y(\phi_w)r(\phi_w))=0 .
\end{equation}
Let \(\UU\) be the \(B\)-linear span of \(\wt r(H)\) and
\(V=\UU/\pi\UU\). This is a unital algebra of dimension at
most \(2a\) over \(\DD/\pi\). Indeed \(\mathcal E\) is free
of rank \(2a\) over the principal ideal ring \(B\), so every
submodule is generated by at most \(2a\) elements. We take
the quotient of the span itself, since the natural map
\(V\to\mathcal E/\pi\mathcal E\) need not be injective.

\proofstep{2}{Descent of the conjugation action}
Conjugation of \(H\) by \(g\in\Pi\) acts on this span.
Indeed first conjugate both coordinates by \(r(g)\) and multiply
the second by \(\eps(g)\), then conjugate in \(\mathcal E\) by
\((1,y(g))\). This formula follows from the cocycle identity.
It is defined also when \(r(g)\) is in a permutation coset
since conjugation preserves \(M\) by \eqref{eq:smallmodule}. On
the second coordinate it uses the contragredient action.
For \(c\), the formula on units is to invert, apply
\[
              (X,Y)\longmapsto(X^*,-Y^*)
\]
and then conjugate by \((1,y(c))\). Here \(X^*=P{}^tX P^{-1}\) uses the actual symmetric matrix
of the point and \(Y^*(X)=Y(X^*)\). This is an
anti-involution of \(\mathcal E\). Indeed the dual action of
\(c\) on \(M'\) is \(Y\mapsto Y^*\), since the adjoint sign and
the Tate twist cancel. Inverting \(\wt r(h)\) gives second
coordinate \(-r(h)^{-1}y(h)\). Applying the displayed map and
conjugating now gives precisely the cocycle formula for \(chc\).
In particular the value on the other side of a marking is
\[
       \wt r(c\tau_wc)=
          \big(1+f_w(\wt r(c\phi_wc)^{-1})\big)^{-1}.
\]
The inverse here also belongs to \(\UU\), since it is the
value on a group element. By \eqref{eq:double} and \(b_{wj}\in\pi B\), both inertia
images are one in \(V\). All their conjugates by \(\Pi\) are
one there as well. Thus left multiplication by \(H\) and the
conjugation action of \(\Pi\) on \(V\) descend to \(H_T\) and
\(\Pi_T\), respectively. For the second assertion use that on
\(H\) the conjugation action is inner by \(\wt r\).

\proofstep{3}{A quotient independent of the precision}
Take an open normal pro-\(p\) subgroup \(G_0\) of \(\Pi_T\)
with torsion-free cyclotomic image. Put \(H_0=G_0\cap H_T\)
and choose a lift \(\sigma\in G_0\) of a topological generator
of \(\eps(G_0)\). Then \(G_0=H_0\rtimes\overline{\langle
\sigma\rangle}\), where the bar denotes topological closure. Denote the descended units by \(u(h)\)
and the conjugation action by \(C_g\). We have a representation
of \(G_0\) on \(V\)
\[
 h\sigma^z\longmapsto \big(v\mapsto u(h) C_{\sigma^z}(v)\big),
                  \qquad z\in\Z_p .
\]
The representation law follows from
\(C_g(u(h))=u(ghg^{-1})\). Restriction to \(H_0\) and evaluation
at \(1\in V\) recover \(u(h)\). The image of the pro-\(p\)
group \(G_0\) is a finite \(p\)-group. Thus \(V\) has a full
invariant flag over \(\DD/\pi\) with trivial successive quotients.
Each generator difference lowers this flag by one step. Since
\(\dim_{\DD/\pi}V\leq 2a\leq 2N^2\), the
\(2N^2\)-th closed power of the augmentation ideal \(\mathfrak a\)
of \(\F_p[[G_0]]\) annihilates \(V\). The quotient by this
power is finite, since \(G_0\) is finitely generated and words
of bounded length in generator differences span the quotient.
Take the kernel on \(G_0\) of its map to the units of this finite
ring and then the normal core in \(\Pi_T^+\). The resulting
quotient \(\Delta_1\) has the required independence, including
independence of the residue field of \(\DD\). In particular
the function \(u\) on \(H_T\) factors through its image in
\(\Delta_1\). No finite generation of \(H_T\) is needed.

By the choice of the markings, \(\wt r(\phi_w)\) span \(V\)
after reduction. They therefore span \(\UU\) over \(B\).
Apply the linear functional \((X,Y)\mapsto Y(1)\) and use
\eqref{eq:double} to get \eqref{eq:tracezero}.
\end{proof}

\section{Cyclotomic classes and actual lifting obstructions}\label{sec:cyclotomy}

Suppose henceforth that Proposition~\ref{prop:finite} applies.
In this section \(M=A_B\) for a prescribed algebra \(A\).
Even when \(r(H)\) spans \(A\) at the generic point,
cyclotomic classes can survive in the dual group. We show first
that their contribution to the tangent length cancels that of
the invariants, up to a bounded error. For regularity we need a
second assertion. Under a condition on local determinants, a
single power of the uniformizer kills the obstructions to lifting
at every precision.

\subsection{A bound for denominators}\label{subsec:deriv}

Let
\[
  C_A(B)=\{\lambda\in A_B^\vee:
       X\lambda=\lambda X\ \text{for every }X\in A_B\}.
\]
It is free on the traces of the diagonal blocks. Indeed the
diagonal idempotents eliminate all off-diagonal terms, and
commutators within each matrix factor leave only the trace.
Products of strictly off-block positions cannot return to the
same diagonal block. The action of \(\Pi^+\) on \(C_A(B)(1)\)
factors through \(\Gamma\times\langle c\rangle\). The group
\(\Gamma\) permutes the traces and multiplies by \(\eps\).
On \(c\) the adjoint sign cancels the Tate twist, so \(c\)
permutes the traces by the pairing.

In the next lemma \(a\) is a nonnegative integer.
The sum in \eqref{eq:denom} denotes the submodule of \(A_B\)
generated by the matrices \(r(h)\), \(h\in H\).
\begin{lemma}\label{lem:denom}
Suppose that
\begin{equation}\label{eq:denom}
                \sum_{h\in H} B r(h)\supset\pi^a A_B .
\end{equation}
Then \(\pi^{4a}\YY_B\) is contained in the image of
\begin{equation}\label{eq:inflation}
 H^1(\Gamma\times\langle c\rangle,C_A(B)(1))
                \longrightarrow H^1(\Pi^+,M').
\end{equation}
The kernel of this map and the quotient
\(H^0(\Pi^+,M')/H^0(\Pi^+,C_A(B)(1))\) are killed by \(\pi^a\).
\end{lemma}

\begin{proof}
Choose a cocycle \(y\) representing a class in \(\YY_B\).
On \(B[H]\) put \(U(h)=r(h)\), \(D(h)=y(h)r(h)\) and
extend linearly. Since the twist is trivial on \(H\), the
cocycle identity gives
\(D(zz')=U(z)D(z')+D(z)U(z')\).
For \(z\in\ker U\), applying \eqref{eq:tracezero} linearly
to \(zh\) gives \(\tr(D(z)r(h))=0\). Thus
\(\pi^a D(\ker U)=0\). Choose a linear map
\(s_0:A_B\to B[H]\) with \(Us_0=\pi^a\id\), using the matrix
units and \eqref{eq:denom}. Apply \(\pi^a D\) to
\(s_0(X)s_0(Y)-\pi^a s_0(XY)\). It follows that
\(\pi^{2a}Ds_0:A_B\to A_B^\vee\) is a derivation.

Every such derivation is inner. On the product of the diagonal
matrix blocks use the separability element given on each block
by \(\sum_i e_{i1}\otimes e_{1i}\). Thus one can subtract an
inner derivation agreeing on this product. For a strict position
with \(e_{ij}\in A_B\), \(e_{ji}\notin A_B\), the remaining value on
\(e_{ij}\) belongs to \(e_{ii}A_B^\vee e_{jj}\), the dual of
\(e_{jj}A_B e_{ii}=0\). This proves the assertion with no division
by a block size. Applying \(\pi^{2a}D\) to
\(s_0(U(h))-\pi^a h\) now shows that \(\pi^{3a}y|_H\) is a
coboundary.

Subtract this coboundary on the whole group. The resulting
cocycle vanishes on \(H\), so takes values in \((M')^H\).
Multiplication by \(\pi^a\) puts those values in \(C_A(B)(1)\)
by \eqref{eq:denom}. This gives \eqref{eq:inflation} and also
the assertion on invariants. If an inflated class is a
coboundary, the element giving the coboundary is \(H\)-invariant.
Multiplying it by \(\pi^a\) gives a coboundary already in the
source. This proves the kernel assertion.
\end{proof}

We call a point \emph{spanning for \(A\)} if the matrices of
\(H\) span \(A\) over its residue field. This is an open condition,
expressed by the nonvanishing of a basis determinant. At a
\(\DD\)-point with spanning generic point we can take \(a\)
in \eqref{eq:denom} to be the valuation of such a determinant,
uniformly for every \(l\). We use the following length observation.
Any subquotient of \(Z^1(\Pi^+,M')\) killed by a fixed power
of \(\pi\) has length bounded independently of \(l\). Indeed
evaluation on a fixed list of topological generators embeds
\(Z^1\) in a free \(B\)-module of bounded rank. The assertion
follows from the elementary divisor theorem. It applies equally
to the cohomology of the quotient \(\Gamma\times\langle c\rangle\)
and to the invariants of our modules.

\subsection{Cancellation of the cyclotomic terms}\label{subsec:four}

For the three prescribed algebras
\begin{equation}\label{eq:four}
                         \Aa,\qquad\Ac,\qquad\At ,
\end{equation}
the orbits of \(\Gamma\) on diagonal blocks
come in pairs interchanged by \(c\), with the following exceptions.
For \(\Aa\) there is just one block, fixed by both actions.
For the other algebras at \(p=2\) the block \(Z\) is fixed.
Call the trace of a fixed block \(\tr_0\).
More generally, \(\tr_i\) denotes the ordinary matrix trace
on a specified diagonal block \(i\), and \(\det_i\) the
determinant of the induced action on that block when the
block is stabilized.

For a pair of orbits let \(\Gamma'\) be the stabilizer of one
of the blocks in the first orbit, and \(L/E\) the corresponding
cyclotomic extension, so that \(L=(E\Cyc)^{\Gamma'}\). The stabilizer in
\(\Gamma\times\langle c\rangle\) is \(\Gamma'\).
By Shapiro the pair contributes to \eqref{eq:inflation} the group
\begin{equation}\label{eq:pairedsource}
                      H^1(\Gamma',B(1)).
\end{equation}
The block trace on the stabilizer is invariant before the
Tate twist. At a finite arithmetic level the block carries a
representation of \(G_L\). For a triangular algebra one uses the corresponding
subquotient. We give the explicit induced module below when
pairing with obstructions.

For a fixed block at odd \(p\) the source in
\eqref{eq:inflation} vanishes. Restriction to \(\Gamma\) is
injective by the prime-to-\(p\) index, and \(\Gamma=\Z_p^\times\)
has a central element whose difference from \(1\) acts invertibly.
At \(p=2\) the fixed coefficient is \(B(\eps\delta_{E/F})\).
We must exclude a class coming from the order-two factor.

\begin{lemma}\label{lem:real}
At \(p=2\), a class in the source of \eqref{eq:inflation}
mapping into \(\YY_B\) has fixed-block component inflated from
\(H^1(\Gamma,B(1))\).
\end{lemma}

\begin{proof}
On each pair of orbits one can subtract a coboundary to make
the value at \(c\) zero, since the kernel of \(1+c\) on a
swapped pair is the image of \(c-1\). The remaining value
at \(c\) is \(b\tr_0\). Its image in \(M'\) is a real
coboundary by the definition of \(\YY_B\). Let \(o\) be the
index of \(Z\) in the original basis, also when \(A=\Aa\),
and set
\[
                         D=e_{oo}P^{-1}.
\]
This lies in \(A_B\), since \(P^{-1}\in P_* A_B^\times\)
and \(o=o^*\). The matrix \(DP\) is symmetric, so the adjoint
action of \(c\) sends \(D\) to \(-D\). Every real coboundary
in the twisted dual vanishes on \(D\). But
\(\tr_0(D)=(P^{-1})_{oo}\) is a unit. Hence \(b=0\),
as claimed.
\end{proof}

In estimates at a fixed \(\DD\)-point, \(O(1)\) denotes a
quantity bounded independently of \(l\) in \(B=\DD/\pi^l\).
\begin{proposition}\label{prop:precisetangent}
For each \(A\) in \eqref{eq:four} and each \(\DD\)-point
whose generic point is spanning for \(A\), one has
\begin{equation}\label{eq:tangentexact}
                       \ell\XX_B=g_A l+O(1).
\end{equation}
\end{proposition}

\begin{proof}
For each remaining summand we have \eqref{eq:pairedsource},
using \(\Gamma'=\Gamma\) for the dyadic fixed summand. All
these classes inflate into \(\YY_B\). At the markings both
generators are in \(H\), and all real conjugations have the
same image in the quotient, where the restrictions are zero.
The invariants of the corresponding trace summand are
\(H^0(\Gamma',B(1))\). If \(\eps|_{\Gamma'}\) is nontrivial
over \(\Frac(\DD)\), choose \(\gamma'\in\Gamma'\) with
\(\gamma'-1\) nonzero there. This scalar kills both groups.
Indeed, for a cocycle \(z\) the equality \(g\gamma'=\gamma'g\)
gives \((\gamma'-1)z(g)=(g-1)z(\gamma')\). Thus both lengths
are bounded independently of \(l\). Otherwise \(\DD\) has
characteristic \(p\) and \(\Gamma'\) is a torsion-free
pro-\(p\) group isomorphic to \(\Z_p\). Its action on \(B(1)\)
is trivial. Evaluation at a topological generator identifies
\(H^1(\Gamma',B(1))\) with \(B\), so both lengths are \(l\). In particular the paired contributions to
\(H^0\) and \(H^1\) agree up to bounded length, as do the fixed
contributions. The kernel and cokernel estimates of
Lemma~\ref{lem:denom} cost bounded length by the preceding
observation. Here for the dyadic fixed summand we use
Lemma~\ref{lem:real} to restrict the source of \eqref{eq:inflation}
before applying the estimates. Apply \eqref{eq:PT}.
\end{proof}

\subsection{Determinants and roots of unity}\label{subsec:actual}

We give a uniform annihilator for the obstructions in
Proposition~\ref{prop:PT}. We need the following condition on
the \emph{prescribed local lifts} in the extension ring.

\begin{definition}\label{def:roots}
For each paired orbit with \(\mu_p\subset L\), require the
determinant of the chosen block on \(G_L\) to be trivial on
\(\Art_{L_{v'}}(\mu_{p^\infty}(L))\) at every \(v'\) above \(T\).
For the fixed block at \(p=2\) require the same for the determinant
on \(G_E\) of that block, with \(L=E\).
\end{definition}

This makes sense even for local lifts alone. At \(T\) the
permutations are trivial, so each prime splits in the block
extension over \(E\). Take the translated blocks at the primes
above the chosen side and the polarized dual blocks on the other
side. One must include both sides in Definition~\ref{def:roots}.

\begin{proposition}\label{prop:annihilator}
Let \(A\) be one of \eqref{eq:four}. Consider a lifting problem
of Proposition~\ref{prop:PT}, with kernel \(J\simeq B\), satisfying
\eqref{eq:denom} and Definition~\ref{def:roots}. For sufficiently
deep arithmetic levels the obstruction is killed by \(\pi^C\),
where we can take
\begin{equation}\label{eq:boundC}
 C=
 \begin{cases}
   4a & \charp\DD=p,\\
   4a+v_\pi(\gamma'-1) & \charp\DD=0 .
 \end{cases}
\end{equation}
In the second case \(\gamma'\) is any element of infinite order in
the intersection of the block stabilizers in \(\Gamma\). In the
first case only the kernel module has to be of characteristic
\(p\). The rings in the extension can have mixed characteristic.
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:denom} and \ref{lem:real}, after multiplying
a dual class by \(\pi^{4a}\) it suffices to pair with the
classes in \eqref{eq:pairedsource} and the analogous fixed-block
classes. In characteristic zero they are killed by
\(\gamma'-1\). In characteristic \(p\), the only surviving
summands have \(\eps\bmod p\) trivial on the relevant
\(\Gamma'\).

\proofstep{1}{The trace on a pair of orbits}
We do the calculation on the original group with induced
coefficients. This gives the trace map at the level of cochains
and avoids any assumption on the index of a block stabilizer.
At an arithmetic level put \(G=G_{F,\Sigma}\) and
\(D=G_{L,\Sigma_L}\), where \(\Sigma_L\) consists of the primes
over \(\Sigma\). The extension \(L/F\) is abelian, unramified
outside \(\Sigma\), so \(D\) is a normal subgroup of \(G\).
For any finite abelian group \(U\) write
\[
             I_U=\operatorname{Map}(D\backslash G,U),
       \qquad (g f)(t)=f(tg).
\]
Choose representatives \(t\) of the cosets, including \(1\),
and write \([tg]\) for the representative of \(Dtg\).
Identify \(M\) with matrices in the square-zero kernel, with
entries in \(J\). For the chosen block \(i\), the map
\begin{equation}\label{eq:inducedtrace}
       M\longrightarrow I_J,\qquad
       m\longmapsto \big(t\mapsto\tr_i(t\cdot m)\big)
\end{equation}
is \(G\)-equivariant. Its coordinates are the block traces
in the pair of orbits, each once, with a minus sign on the
conjugate orbit. Thus the Tate dual of \eqref{eq:inducedtrace}
identifies \(I_J^\vee(1)\) with the required trace summand,
with Shapiro's map given by evaluation at \(1\).

\proofstep{2}{The determinant of a lift}
Let \(S'\to S\) be the extension, \(U'=1+\mm_{S'}\), and
use \(J\hookrightarrow U'\), \(x\mapsto 1+x\). In the notation
of the obstruction calculation in Proposition~\ref{prop:PT},
define a one-cochain in \(I_{U'}\) by
\begin{equation}\label{eq:inddet}
        d(g)(t)=\det_i\big(s'(t)s'(g)s'([tg])^{-1}\big)_{\rm pr}.
\end{equation}
Here the subscript means division by the Teichm\"uller lift
of the residue. The product inside the determinant belongs
to the coset for an element of \(D\), so that its diagonal
block acts on the indicated subquotient. Define \(d_v\)
by the same formula replacing only \(s'(g)\) by \(s'_v(g)\)
for \(g\) in the local group, using its image in \(G\) for
the cosets. This is a local cocycle. Direct cancellation
gives
\[
 \begin{aligned}
    d(g)(t)d(h)([tg])d(gh)(t)^{-1}
                    &=1+\tr_i(t\cdot a(g,h)),\\
    d(g)(t)d_v(g)(t)^{-1}
                    &=1+\tr_i(t\cdot b_v(g)).
 \end{aligned}
\]
Indeed the first product before taking determinants is
\(s'(t)(1+a(g,h))s'(t)^{-1}\), and likewise for the second.
This works for arbitrary cochain lifts. It incorporates the
changes of decomposition groups over \(L\). Subtracting the
boundary of \(d\) in the compact support complex shows that
the image of the obstruction in coefficients \(I_{U'}\) is
represented by the local cocycles \(d_v\), up to sign.

\proofstep{3}{Lifting the dual class}
We must lift the dual class through this change of coefficients.
Write
\[
        p^{\nu_L}=|\mu_{p^\infty}(L)|,\qquad
                  \zeta_L=\zeta_{p^{\nu_L}} .
\]
Then \(\Gamma'=1+p^{\nu_L}\Z_p\), with \(\nu_L\ge2\) if
\(p=2\). For \(b\ge1\) write
\[
   \kappa_b(x)=(\eps(x)-1)/p^{\nu_L}\bmod p^b,\qquad x\in D.
\]
In compatible root coordinates this is the Kummer cocycle
of \(\zeta_L\) with values in \(\mu_{p^b}\).
Since \(\Gamma'=1+p^{\nu_L}\Z_p\) and \(B\) has characteristic
\(p\), the reduction \(\kappa_1\) generates
\eqref{eq:pairedsource} over \(B\), by evaluation at a
topological generator.

Extend any additive functional \(J\to\Q_p/\Z_p\) to
\(\lambda:U'\to\Q_p/\Z_p\) by divisibility, and choose \(b\)
with \(p^b U'=0\) in additive notation. The Tate dual of
\(I_{U'}\) is the space of tuples of such functionals with
the permutation action multiplied by \(\eps\). An explicit
cocycle in this dual is
\[
       y_b(g)(t)=\eps(t)^{-1}
                      \kappa_b(tg[tg]^{-1})\lambda .
\]
The cocycle identity follows by inserting \([tg]^{-1}[tg]\)
in the formula for \(gh\). Its restriction in coefficients
to \(I_J\) corresponds under Shapiro to \(\kappa_1\) times
the original functional, since \(pJ=0\). The two identifications can also be checked
by restriction to \(D\) and projection onto the component at \(1\).
The finite-level and limit cochains agree on the marked generators
as soon as the necessary finite cyclotomic quotient has stabilized.
This accounts for
all multiples under the Tate dual identification in
\S\ref{subsec:notation}.

\proofstep{4}{The local pairings}
At each finite prime in \(\Sigma\) the decomposition group
lies in \(D\) since the block permutations are trivial and
\(E/F\) splits there. Thus \([tg]=t\) locally. The coordinates
of \(d_v\) are the principal parts of the translated block
determinants, including the conjugate side. Each coordinate
of the dual cocycle uses the local Kummer class of a power
of \(\zeta_L\). By naturality and the local reciprocity pairing,
the obstruction pairs by the sum, up to sign, of the values
of the extended functional on these determinants at the
Artin images of the indicated roots. The Teichm\"uller parts
are trivial on those images. At \(T\) every term vanishes by
Definition~\ref{def:roots}. At an auxiliary prime the \(p\)-part
of the residue field units is cyclic of order \(p^{a_w}\)
with \(a_w\geq n\). For \(n\geq \nu_L+b\), a root of order
dividing \(p^{\nu_L}\) is a \(p^b\)-th power in this group.
The principal part of the determinant factors on inertia through
this group, since the residue characteristic is different from
\(p\) and \(U'\) is a finite \(p\)-group. Its value on the root
is therefore trivial, since \(p^b U'=0\). At a real prime the
cosets are freely permuted by complex conjugation, so that
\(H^1(F_v,I_{U'})=0\). This proves the required vanishing.

\proofstep{5}{The fixed block at two}
Put \(\delta=\delta_{E/F}\). In this case \(\eta=\delta\).
The determinant of the fixed block is a multiplicative cocycle
on \(G_F\) with action by inversion on the nonidentity coset
of \(G_E\). In fact, on \(G_E\) take the usual determinant and
on an element represented by \((P_g',1)j\) take the determinant
of \(P_g'\) on the fixed block. For \(\Aa\) this is the full
determinant. Otherwise it is the middle diagonal entry, using
the projection to the diagonal blocks in the triangular case.
The cocycle rule follows from inverse transpose in \(\GG_N\),
using that \(P_*\) fixes the middle index. The rule holds for
multiplication of arbitrary cochain values in the specified
cosets as well. Thus on the square-zero kernel the linearization
is \(\tr_0\) with values in \(J(\delta)\). Divide by the
Teichm\"uller lift of the residual cocycle.

Write \(\Gamma=1+2^\nu\Z_2\). For every \(b\ge1\) there is
a cocycle on the totally real group
\begin{equation}\label{eq:signed}
  k_b(g)=\frac{\eps(g)\delta(g)-1}{2^\nu}\bmod 2^b,\qquad
  k_b\in Z^1(G_F,(\Z/2^b)(\eps\delta)).
\end{equation}
The formula is integral by Lemma~\ref{lem:fields}(i).
It vanishes on all complex conjugations, and on \(G_E\) it
is the Kummer class of \(\zeta_{2^\nu}\) modulo \(2^b\).
Its reduction \(k_1\) generates the fixed summand left by
Lemma~\ref{lem:real}. Use \(U'(\delta)\) in the preceding cone
calculation. The cocycle \(k_b\) times the extended functional
is exactly a cocycle in its Tate dual. There are no real terms
by \eqref{eq:signed}, and at every finite prime in the calculation
\(E/F\) is split. Thus the same reciprocity computation gives
zero. In particular the argument establishes vanishing on \(G_F\)
without using injectivity of restriction across a quadratic
extension at \(2\).

All calculations with a finite lifting problem can be made
after increasing \(n\) for that problem. In particular every
finite cyclotomic quotient used for the dual classes agrees with
its marked limit. This proves \eqref{eq:boundC}.
\end{proof}

\begin{corollary}\label{cor:rootbases}
Definition~\ref{def:roots} holds for the following local bases
and for their further base changes.
\begin{enumerate}
\item For \(\Aa\) use ordinary flags at \(p\) and either of
\eqref{eq:oldtype} at \(R\).
\item For \(\Ac\) or \(\At\) use unramified matrices at \(R\)
and ordinary flags on the diagonal blocks at \(p\), allowing
extensions between blocks in \(\At\). We can fix any of these
local matrices to be a specified one with the same determinant
property.
\end{enumerate}
\end{corollary}

\begin{proof}
At \(p\) the determinants are products of characters trivial on
torsion units. The polarizing character on the chosen local groups
is trivial, since the primes split and \(\mu_p\) is present
locally at \(p\), and \(q_v\equiv1\bmod p\) at the old primes.
The paired blocks on the other side therefore satisfy the same
conditions. At the old primes on side \(1\) the full inertia
determinant is one. On side \(\chi\) its order divides \(p^h\),
and the image of a global \(p\)-power root is a \(p^h\)-th power
in the residue field units by Lemma~\ref{lem:fields}(iii).
The bound \(u_0\) there suffices even for fields of block
stabilizers, whose degrees over \(E\) are at most \(N\).
The remaining cases have trivial inertia determinants.
\end{proof}

\section{Regularity and lifting paths}\label{sec:regularity}

Let \(L\) be a complete Noetherian local algebra with a continuous
local map from \(L_A^\square\) and finite residue field. Put
\begin{equation}\label{eq:localpresentation}
       P=L[[x_1,\ldots,x_{a_A}]],\qquad
       R=P/I=R_A^{\rm pol}\htens_{L_A^\square}L
\end{equation}
using \eqref{eq:presentation}. We use separate letters \(P,R\)
here for the power series ring and its quotient. Define \(U_A\)
in \(\Spec R\) to be the spanning open for \(A\).
Explicitly, if \(x\) is a point with residue field
\(\kappa(x)\) and associated representation \(r_x\), then
\(x\in U_A\) if and only if
\[
             \sum_{h\in H}\kappa(x)r_x(h)=A_{\kappa(x)}.
\]
Equivalently, for some \(D_A\) elements of \(H\) the determinant
of the columns of their matrices in a matrix-unit basis of \(A\)
does not vanish at \(x\). We call any such determinant an
\(H\)-basis determinant. For a point over \(\DD\) this condition
is imposed over \(\Frac\DD\), and the determinant is evaluated
in \(\DD\).

\begin{theorem}\label{thm:regular}
For the algebras \eqref{eq:four} suppose the prescribed
local data over \(L\) satisfy Definition~\ref{def:roots}.
At every point of \(U_A\), the ideal \(I\) locally has
\(a_A-g_A\) generators with independent relative partial
derivatives. The morphism to \(\Spec L\) is regular there.
In particular \(U_A\) is normal if \(L\) is normal.
If \(L\) is a domain, each irreducible component meeting \(U_A\)
dominates \(\Spec L\) and has dimension \(\dim L+g_A\).
\end{theorem}

\begin{proof}
\firststep{Conormal functionals}
First consider \(r:R\to\DD\) with spanning generic point
as in \S\ref{sec:cyclotomy}. Form the matrix of relative
partial derivatives of a finite set of generators of \(I\)
and evaluate it at \(r\). Its kernel modulo \(\pi^l\) is
precisely \(\XX_B\), since an \(L\)-derivation into \(B\) is
a first variation with the given local data fixed. Elementary
divisors over \(\DD\) show that the dimension of the kernel
over \(\Frac(\DD)\) is the coefficient of \(l\) in the
length up to bounded error. Thus the Jacobian has rank exactly \(a_A-g_A\), by
\eqref{eq:tangentexact}.

We must also bound the actual number of generators.
Take an \(R\)-linear map
\(\lambda:I/I^2\to\DD\) and write \(\lambda_l\) for its
reduction modulo \(\pi^l\). Push out \(P/I^2\to R\) by
\(\lambda_l\). Concretely use \(P\ltimes B\), with \(P\)
acting on \(B\) via \(r\), and divide by
\(\{(i,-\lambda_l(i)):i\in I\}\). This is a complete local
\(L\)-algebra with square-zero kernel \(B\) over \(R\).
Take a quotient by a sufficiently high power of its maximal
ideal that the kernel still embeds. Such a power exists by
Krull intersection and finite length. Take the exponent at least
\(l\), so the map \(R\to B\) factors through the corresponding
quotient of \(R\). We now have a finite
lifting problem over a quotient of \(R\), with the prescribed
local lifts supplied by \(L\). The action on the kernel is
the one used to calculate \(\XX_B,\YY_B\).

Push out again by \(\pi^C:B\to B\) with \(C\) from
Proposition~\ref{prop:annihilator}. This \(C\) is independent
of \(l\). The new obstruction vanishes by functoriality.
More precisely, on the compact support complex the map is
multiplication by \(\pi^C\). It preserves the subgroups
coming from the local variations, even when \(\pi\) does
not lift to the source coefficient ring.
All finite assignments can be compared at levels deep enough
for both problems. A lift of the tautological representation,
frames and polynomial coefficients therefore gives an \(L\)-map
from \(R\) into the new extension by Lemma~\ref{lem:marked}.
Compose with \(P\to R\) and compare with the natural \(L\)-map
from \(P\). The difference is an \(L\)-derivation into \(B\)
restricting to \(\pi^C\lambda_l\) on \(I\), choosing the order
of subtraction accordingly. The prescribed local maps agree
because the kernel pushes out over \(L\).

\proofstep{2}{Relative derivations}
Continuous \(L\)-derivations \(P\to\DD\) at \(r\) are
parametrized by the values on the \(x_i\), via formal partial
derivatives. The conditions on these values modulo \(\pi^l\)
define nested nonempty closed subsets of the compact space
\(\DD^{a_A}\). Thus \(\pi^C\lambda\) extends to such a derivation.
Put \(D=\Frac(\DD)\). Since \(I/I^2\) is finite over \(R\),
clearing denominators gives a surjection
\[
       D^{a_A}\longrightarrow
       \Hom_D\big((I/I^2)\otimes_R D,D\big),\qquad
       u\longmapsto
       \bigg(f\mapsto\sum_i u_i\,r(\partial f/\partial x_i)\bigg).
\]
The composite with the inclusion into the dual of the free
module on our chosen generators of \(I\) is given by the
Jacobian matrix. Consequently
\[
       \dim_D\big((I/I^2)\otimes_R D\big)=a_A-g_A.
\]
Thus any set of equations giving a nonzero minor of order
\(a_A-g_A\) maps to a basis of this conormal space.

\proofstep{3}{Passage to the spanning open set}
These rank assertions and the upper bound on the number of
generators hold throughout \(U_A\). The rank loci are defined
by minors, and the generator bound is a Fitting condition on
\(I/I^2\). If a failure occurs, take a prime where it occurs,
retain the closed conditions and avoid the product of the
finitely many required nonvanishing minors, including a basis
determinant for \(H\). In the complete local domain given by
this prime one can take a one-dimensional prime quotient avoiding
the product. For a nonzero nonunit, extend it to a system of
parameters and take a minimal prime over the other parameters.
Indeed the height theorem gives a quotient of dimension at
least one, and the image of the omitted parameter generates
an ideal primary to the maximal ideal. The quotient therefore
has dimension one and the parameter survives. If the product
is a unit we may use any first parameter instead. The normalization
of this one-dimensional complete local domain is finite by
excellence and local by Henselianity. It is a complete DVR with
finite residue field. In dimension
zero use the constant map into a power series DVR over the
residue field. In every case the resulting generic point
contradicts the DVR calculation. Nakayama's lemma in \(P\)
localized at the prime now gives the asserted generators.

For clarity, \(L\to P\) is regular since \(P\) is the completion
of a localized polynomial ring over the excellent ring \(L\).
In any geometric fibre at a point where a relative derivative
minor is a unit, the corresponding equations are independent
modulo the square of the maximal ideal. This follows by applying
the relative formal derivatives extended to the fibre. Hence
they are part of a regular system of parameters. Successive
use of the fibrewise criterion for flatness of a quotient by a
nonzerodivisor gives flatness and geometrically regular fibres
after dividing by these equations, locally at the point.
This proves regularity. By flatness the minimal primes
there contract to minimal primes of \(L\). Over a domain the
height in \(P\) is exactly the number of these equations,
since they are a regular sequence locally. Catenarity gives
the dimension formula.
\end{proof}

\begin{remark}\label{rem:projective}
When the local data include flags on a projective incidence
scheme, the normality assertion on the spanning open passes
from the completions at closed flags to the actual scheme.
Every point specializes to a closed point over the closed point
of the complete affine base by properness. Lift the generization
to the completion using faithful flatness. A basis determinant
which was nonzero at the generization remains nonzero there,
and normality descends under the resulting faithfully flat
local map. We will use this argument for \(\Aa\) and \(\Ac\). For a nonproper incidence scheme we will use
the assertion at individual closed points only.
\end{remark}

\subsection{A lifting lemma with fixed initial value}\label{subsec:path}

Write
\[
      \DD\langle z\rangle=\varprojlim_n(\DD/\pi^n)[z].
\]
Equivalently, \(\DD\langle z\rangle\) consists of the series in
\(\DD[[z]]\) whose coefficients tend to zero. It is a domain,
and evaluation at \(0\) and \(1\) is defined. Our maps to it
from complete local rings send the maximal ideal into
\(\pi\DD\langle z\rangle\). We first lift on the unrestricted
local matrix base. Any additional local choices such as flags
are then supplied by the given local path.

\begin{lemma}\label{lem:path}
Let \(A\) be as in \eqref{eq:four}, and let \(r\) be a
\(\DD\)-point of \(R_A^{\rm pol}\) with an \(H\)-basis
determinant of valuation \(a\). Let \(C\) be as in
\eqref{eq:boundC}. Choose integers
\[
              l>2C,\qquad n_0\ge l+C,\qquad n_0-C>a .
\]
Suppose given local matrices at \(T\) and weights over
\(\DD\langle z\rangle\), equal at \(z=0\) to those of \(r\)
and constant modulo \(\pi^{n_0}\), satisfying
Definition~\ref{def:roots}. There is a global lift over
\(\DD\langle z\rangle\) with those local data, equal to \(r\)
at \(z=0\) and constant modulo \(\pi^{n_0-C}\).
The entire path after inversion of \(\pi\) is spanning for \(A\).
\end{lemma}

\begin{proof}
\firststep{The induction on the precision}
Start with the constant solution modulo \(\pi^{n_0}\).
Suppose a solution is given modulo \(\pi^n\), \(n\ge n_0\),
with the specified initial value to this precision and constant
modulo \(\pi^l\). We will obtain a solution modulo
\(\pi^{n+l-C}\) preserving it modulo \(\pi^{n-C}\).

\proofstep{2}{Lifting a truncated path}
First truncate the polynomials modulo \(z^b\), where \(b\)
will be chosen below. For \(j\ge l\) put
\[
     D_j=\DD/\pi^j,\qquad
     S_j=D_j+\pi^l z(D_j[z]/z^b)\ \subset\ D_j[z]/z^b .
\]
The congruence modulo \(\pi^l\) puts the whole given solution
in this subring. The same holds for the prescribed local
lifts. In the full truncated polynomial ring, multiplication
by \(z\) would mix the different coefficients in the lifting
kernel. Passing to \(S_j\) makes each coefficient a module
summand. Consider
the square-zero extension
\begin{equation}\label{eq:pathkernel}
       S_{n+l}\longrightarrow
         S_n\times_{D_n}D_{n+l}
\end{equation}
using evaluation at \(0\). The given solution and the constant
endpoint give the datum on the right. Since \(n\ge l\), the kernel is
\[
       \bigoplus_{i=1}^{b-1}(\pi^n\DD/\pi^{n+l}\DD)z^i .
\]
Multiplication by \(S_{n+l}\) on it factors through the
constant term modulo \(\pi^l\). It is thus a direct sum of
\(b-1\) copies of \(B=\DD/\pi^l\) as a module for the
extension ring. The representations and all the local
linearizations acting on these copies are the ones at \(r\)
modulo \(\pi^l\). There is a map of this extension to the same extension
with \(n\) replaced by \(n-C\), by reduction of all three
coefficient rings. Both are square-zero since
\(n-C\ge l\). On the kernels, in the displayed coordinates,
the map is multiplication by \(\pi^C\) on every summand.
The obstruction in the second problem therefore vanishes by
Proposition~\ref{prop:annihilator}. This use of direct sums
can be checked one coordinate at a time by pushing out the
first kernel to \(B\). The local lifts are the prescribed
reductions of the path, with the original point at \(z=0\).
Return from deep arithmetic levels by Lemma~\ref{lem:marked}.
We obtain the required improvement modulo \(z^b\).

\proofstep{3}{Removing the truncation}
We justify removal of the polynomial truncation at this step.
Use a fixed presentation over \(L_A^\square\) with finitely many
relations. Before choosing \(b\), lift the values of its variables
to polynomials modulo \(\pi^{n+l}\) with the prescribed constant
terms and with all coefficients in \(\pi D_{n+l}\). Evaluate
the relations on these tentative lifts using the given local path.
The results are polynomials, since the maximal ideal maps into a
nilpotent ideal at this precision. Choose \(b\) larger than all
these degrees and those of the tentative lifts. The improved
solution differs from the tentative one modulo \(\pi^{n+l-C}\)
by corrections in
\(\pi^{n-C}z(D_{n+l-C}[z]/z^b)\).
Represent the corrections by polynomials of degree less than
\(b\). Since \(n-C\geq l\), we have \(2(n-C)\geq n+l-C\).
All terms of degree at least two in the corrections therefore
vanish. Each linear term uses only the Jacobian modulo \(\pi^l\),
which is constant in \(z\) by the induction hypothesis. The new
relation values still have degree less than \(b\). As they vanish
modulo \(z^b\), they vanish identically. The corrections have
zero constant term, so the value at \(z=0\) is unchanged.

Replace \(n\) by \(n+l-C\) and iterate. The precision
retained at the next step is \(n+l-2C>n\). Thus the successive
lifts stabilize at every finite precision and their limit has
the prescribed initial value and local data. Its chosen determinant
divided by \(\pi^a\) is a nonzero constant modulo \(\pi\).
It is a unit of \(\DD\langle z\rangle\), proving the last claim.
\end{proof}

\subsection{Local paths to the identity}\label{subsec:kill}

We will use the lemma on \(W_0\) with \(A=\Aa\), and on \(W_1\)
with \(A=\Ac\). The choices of \(C_i,L_i,n_i\) in
\S\ref{subsec:fields} are valid by \eqref{eq:boundC}. At the
primes we wish to change, use an integral basis adapted to the
ordinary flag, within each block for \(\Ac\). First multiply the
\((i,j)\)-th upper triangular entry by \((1-z)^{j-i}\).
This respects multiplication and at \(z=1\) gives the diagonal
representation. Next change each of the diagonal characters
to the trivial one. On every generator of the torsion-free
abelian pro-\(p\) quotient replace its value \(u\) by
\(1+(1-z)(u-1)\), and keep torsion trivial. Continuous
\(\Z_p\)-powers are defined in the restricted power series ring
by reduction at every finite precision. Take the corresponding
ordered weights throughout. Both paths are constant modulo
\(\varpi_i^{n_i}\) on these local representations. Other local
matrices and data are kept fixed. In particular the roots
condition holds along the paths.

Apply Lemma~\ref{lem:path} twice. The first endpoint still has
the same basis determinant valuation and congruence modulo
\(\varpi_i^{L_i}\), so the same bounds apply the second time.
The auxiliary coefficients and the frames are allowed to move.
The local matrices at all the chosen primes are exactly the
identity at the last endpoint. If the local choices include
an old normalization, a lift to it can be chosen after a finite
extension of the DVR and retained unchanged. The spanning
property on these paths will be used to place their endpoints
on a common component.

\section{A dimension estimate for an arbitrary image algebra}\label{sec:dimension}

For the remainder of the geometric argument write \(A_0=\Aa\) or
\(\At\). We must bound the locus where \(H\) fails to span \(A_0\).
In a problem with residual multiplicities, an algebra generated by
the image on \(H\) need not be spanned by matrix units, even after
conjugation. We will keep its actual integral lattice along a curve.
There are two advantages. First, evaluating a dual cocycle on a basis
of the algebra gives an error bound independent of the number of
auxiliary primes. Second, reduction of the lattice gives one and the
same subalgebra in the estimates at all primes above \(p\).

\subsection{Incidence spaces and their completions}\label{subsec:incidence}

In the full matrix problem impose the local conditions of
\S\ref{sec:local}, with one branch of the old product, on either
the whole space or the special fibre. We may take the finite
normalization of that branch. At \(v\mid p\) retain the ordinary
flag. We work on the incidence scheme before projection to the
matrices, and complete at a closed flag over the residual point.

In the triangular problem use the special fibre and require that the
local matrices at \(R\) be unramified. Fix, for each \(v\mid p\), a
list of the diagonal blocks of \(\At\) in which a block of dimension
\(j\) occurs \(j\) times. A datum at this prime consists of a full
flag in each diagonal block and an element \(U_v\in1+\rowrad\).
At step \(i\) take the direct sum of the steps in the block flags
specified by the first \(i\) terms of the list. Apply \(U_v\) to
these subspaces. Require that the resulting full flag be ordinary
for the framed local representation, with the weights in this
order. We keep the data specifying the flag, even when different
data give the same flag. This defines a finite type incidence
scheme over the completed affine base. We will use its completion
at a closed point with \(U_v=1\). Later we use the actual scheme
to allow the residue of \(U_v\) to vary.

In both cases let \(\mathscr R\) be the completed global ring
with these data, and \(\LL\) the corresponding completed local
base. The presentation \eqref{eq:localpresentation} applies,
since the flag charts and old conditions are changes of the local
base. We let \(\delta=1\) on the whole space and \(\delta=0\)
on the special fibre. Use the actual full residual flag \(\mathscr F_v\)
in the chosen frame, and write \(\bb_v\) for its matrix stabilizer
algebra. The residual frames are all the identity. Over a finite
extension of \(k\), for a subspace \(B_0\subset A_0\) put
\[
  X^*=P_*{}^t X P_*^{-1},\qquad
  u(B_0)=\dim(1-*)B_0,\qquad
  L_v(B_0)=\dim(B_0\cap\bb_v).
\]
In particular \(u(A_0)=u_{A_0}\).

A prime quotient \(S\) means \(\mathscr R/\mathfrak p\)
for a prime ideal \(\mathfrak p\) of \(\mathscr R\). We use
\(r\) for the representation obtained by specializing the
universal matrices to \(S\) and to its coefficient extensions.
\begin{proposition}\label{prop:rough}
Suppose the list of auxiliary primes passes the test of
Proposition~\ref{prop:finite}. Let \(S\) be a prime quotient of
\(\mathscr R\) such that \(r(H)\) does not span \(A_0\) over
\(\Frac S\). There are a finite extension of the residue field and
a proper unital subalgebra \(B_0\subsetneq A_0\) over that field,
stable under \(*\), such that
\begin{equation}\label{eq:rough}
 \dim S\ \le\ \delta+Nt+\sum_{v\mid p} D_v L_v(B_0)
                       -d u(B_0)+10(s+1)N^4 .
\end{equation}
\end{proposition}

\begin{proof}
\firststep{The coefficient ring}
We first specify the coefficient ring on which to take derivatives.
Extend the coefficient field at the closed point once, if necessary,
and take the corresponding unramified extension of \(\OO\).
Use \(\OO\) as coefficient ring if \(\delta=1\), and its residue
field otherwise. Take the closed subring of \(S\) generated over this
ring by the following finite list of entries.
\begin{enumerate}
\item the matrices of a fixed list of topological generators of
\(\Pi^+\), the frames and the individual coefficients of the
marking polynomials;
\item at \(v\mid p\), a basis matrix of the chosen flag in the full
case, or the block diagonal matrix of flag bases, \(U_v\) and
a basis matrix of the resulting full flag in the triangular case;
\item at every old prime, the two local generator matrices.
\end{enumerate}
Here we use the standard affine charts on the flag varieties,
so that the flag bases have specified pivots. Subtracting lifts
of the residues presents this subring as the image of a power
series ring. This image is closed by compactness, and is a
complete Noetherian local domain with the same residue field.

All group matrices have entries in this ring by continuity.
The same holds for the local matrices, by conjugating back with
the frames. Inverses are defined in the subring since the
determinants are units modulo its maximal ideal. The diagonal
characters on the graded lines recover the weight coordinates.
Consequently the completed local chart before finite normalization
has image in the subring. The whole ring is finite over the
subring. Indeed, before normalization the global presentation
adjoins only the entries in the list above, and finite base
change commutes with completion. Thus dimension is unchanged.
The spanning condition is detected by minors in the smaller
ring and is likewise unchanged. We replace \(S\) by this
subring. In particular we will never extend derivations across
a possibly inseparable finite map.

\proofstep{2}{A lattice on a curve}
Choose \(h_1,\ldots,h_a\in H\) such that \(r(h_1),\ldots,r(h_a)\)
form a basis of the span of \(r(H)\) over \(\Frac S\).
Thus \(a<\dim A_0\). Write these matrices as columns in a
matrix-unit basis and fix a nonzero minor \(b\in S\) of order
\(a\). Cramer's rule, applied to the same rows for every \(h\),
gives
\[
                 b\,r(h)\in\sum_{i=1}^{a} S r(h_i)
                           \qquad(h\in H).
\]
As in the proof of Theorem~\ref{thm:regular}, take a local map
\(S\to\DD\) to a complete discrete valuation ring with finite
residue field in which the image of \(b\) is nonzero.
Put \(K'=\Frac\DD\) and let \(\pi\) be a
uniformizer. Use the same notation for the matrices on this curve.
Set
\begin{equation}\label{eq:saturation}
 \sA=\Big(\sum_{h\in H}K'r(h)\Big)\cap\Mat_N(\DD),\qquad
                         B_0=\sA/\pi\sA .
\end{equation}
The selected matrices form a basis over \(K'\), since the
minor \(b\) survives and the displayed identities specialize.
The lattice \(\sA\) is a unital subalgebra of rank \(a\), saturated
and hence a direct summand as a module. Thus \(B_0\) embeds in
the residual matrices and is a proper subalgebra of \(A_0\).
Normality of \(H\) and \eqref{eq:star} show that
\[
    r(g)\sA r(g)^{-1}=\sA\quad(g\in\Pi),\qquad
                      P\,{}^t\sA P^{-1}=\sA .
\]
In particular \(B_0\) is stable under \(*\).
Put \(q=v_\pi(b)\), using the image of \(b\) in \(\DD\).
Applying Cramer's rule to an arbitrary element of \(\sA\) gives
\begin{equation}\label{eq:qspan}
              \pi^q\sA\subset\sum_{i=1}^a\DD r(h_i).
\end{equation}

\proofstep{3}{A bound for the dual classes}
Put \(B=\DD/\pi^l\) and \(M=\sA/\pi^l\sA\). It satisfies
\eqref{eq:smallmodule}. All the assertions of
\S\ref{sec:duality} about the linear problem apply. The estimate
we need is
\begin{equation}\label{eq:crudey}
                    \ell\YY_B(M)\le a(a+2)l+O(1).
\end{equation}
Take the submodule of cocycles representing these classes. Evaluate
them at \(h_1,\ldots,h_a\), at a lift of a topological generator
of \(\Gamma\), and at \(c\). The target has length \(a(a+2)l\).
For a cocycle in the kernel of evaluation and for \(g,h\in H\),
Proposition~\ref{prop:finite} and the contragredient action give
\[
  0=y(gh)(r(gh))
      =y(g)(r(g)r(h))+y(h)(r(h)r(g)).
\]
Taking \(h=h_i\), we see that \(y(g)\) annihilates every
\(r(g)r(h_i)\). Since \(r(g)\in\sA^\times\),
\eqref{eq:qspan} implies that \(\pi^q y\) is zero on \(H\).
It is zero on the other two generators modulo \(H\) as well.
It is therefore the zero cocycle. Evaluation on a fixed list
of generators of \(\Pi^+\) bounds the length of this kernel
independently of \(l\), proving \eqref{eq:crudey}. The bounded
term may depend on the marked group and on the curve.

At a real prime, \(c_vc\in H\), so
\(P_vP^{-1}\in\sA^\times\) and \(\sA P_v=\sA P\).
Consequently the images of
\(X\mapsto XP_v-{}^t(XP_v)\) agree for all real primes, both
integrally and after any reduction. Modulo \(\pi\) the common image
has dimension \(u(B_0)\), by right multiplication by \(P_*^{-1}\).
Choose elements of \(\sA\) whose images give a basis of this
residual image. A minor of order \(u(B_0)\) in their image
vectors is a unit. They therefore generate a free direct summand
of \(\Mat_N(B)\) of rank \(u(B_0)\) for every \(l\).
By \eqref{eq:real} this proves
\[
             h^0_v(M)-h^1_v(M)\ \ge\ u(B_0)l .
\]
The proof also applies at two. By Proposition~\ref{prop:PT} we obtain
\begin{equation}\label{eq:crudetangent}
 \ell\XX_B(M)\le \big(Nt-du(B_0)+a(a+2)\big)l+O(1).
\end{equation}

\proofstep{4}{Derivations on the prime quotient}
Write \(S\) as a prime quotient of a power series ring in \(m'\)
variables over \(\OO\) if \(\delta=1\), and over \(k\) otherwise.
Here and below one may extend the residue field and use the
corresponding unramified coefficient extension. Let \(V\) be the
kernel over \(K'\) of the formal Jacobian of the relations evaluated
on the curve. Then
\[
                            \dim V\ge\dim S-\delta .
\]
In fact any nonzero minor at this point is nonzero at the defining
prime. Formal derivatives extend to the localization and carry
the square of its maximal ideal into that ideal. The corresponding
equations are independent in its cotangent space. Hence the rank
is at most the height of the prime in the regular power series
ring. This proves the inequality, with no smoothness assumption
on the curve.

Vectors in \(V\), after multiplication by denominators, correspond
to continuous derivations into \(\DD\) for the map defined by the
curve. Formal differentiation lowers the adic filtration by at
most one. We impose the following linear conditions over \(K'\).
We keep track of the number of conditions before taking the
intersection of the resulting vector space with \(\DD^{m'}\).

\begin{enumerate}
\item
Set the variations of all \(r(h_i)\), \(1\le i\le a\), the chosen
lift of the cyclotomic generator, and the symmetric matrix \(P\)
equal to zero. This costs at most \((a+2)N^2\) conditions.
Differentiate the identity expressing \(b\,r(h)\) as a linear
combination of the selected matrices. The term \(\dot b\,r(h)\)
belongs to their span and the image of \(b\) is nonzero. This gives \(\dot r(h)\in\sA\otimes_\DD K'\).
The left logarithmic derivative of the polarized representation
is an adjoint cocycle. By normalization of \(\sA\) and continuity,
its values on the entire group are in \(\sA\otimes_\DD K'\).
For integral derivations they belong to \(\sA\), by saturation.
\item
At each fixed prime freeze the frame. Above \(p\) also freeze
the chosen block flag bases (one block diagonal matrix), the
element \(U_v\) when present, and a basis of the transported
full flag in global coordinates. In the full matrix case a
single block suffices. At an old prime freeze the two local
generator matrices. Even allowing four matrices in addition
to the frame at every prime, the cost is at most \(5sN^2\).
\item
Fix the matrices of \(D_v+2\) local generators at each \(v\mid p\),
using the presentation of \S\ref{subsec:ordflags}. Each logarithmic
derivative is in \(\sA\otimes_\DD K'\) and preserves the flag
transported back by the fixed frame. The dimension of this
intersection is at most \(L_v(B_0)\). Indeed preservation amounts
to linear equations from the lattice into the homomorphisms from
the steps of the integral flag to the corresponding quotients.
After reduction, the kernel can only increase in dimension and
the frame becomes one. Hence the cost is at most
\(\sum_{v\mid p}(D_v+2)L_v(B_0)\). The variations of all weight
variables are now zero, since the ordered characters are determined
by the action on the graded lines.
\end{enumerate}

\proofstep{5}{The dimension bound}
Let \(r'\) be the dimension remaining. Intersection with
\(\DD^{m'}\) gives a saturated lattice. Its reduction modulo
\(\pi^l\) injects into \(\XX_B(M)\) by the global cocycle and
the variations of the polynomial coefficients, with all frame
variations zero. The actual local cocycles at fixed primes vanish,
so no assertion that the frames themselves belong to
\(\sA^\times\) is needed. For injectivity, vanishing of these
data gives vanishing of every matrix, coefficient, frame, flag
and weight variation modulo \(\pi^l\). These include all the coordinates of our
power series presentation. In particular a marking coefficient
is kept even if evaluation at the Frobenius matrix has a kernel.
The convention on the first frame avoids a further quotient by
conjugation. This proves
injectivity, since the lattice is saturated.
More explicitly, projection onto the lattice along a free
complement recovers its coordinates, also modulo \(\pi^l\).

In particular
\(r'l\leq\ell\XX_B(M)\). All choices of the curve, the lattice
and the linear conditions preceded the choice of \(l\). We may
therefore divide \eqref{eq:crudetangent} by \(l\) and let
\(l\) tend to infinity. Adding back the conditions of Step~4
gives
\[
 \begin{aligned}
 \dim S-\delta
   &\le (a+2)N^2+5sN^2+\sum_{v\mid p}(D_v+2)L_v(B_0)\\
   &\hspace{12mm}{}+Nt-du(B_0)+a(a+2).
 \end{aligned}
\]
Since \(a,L_v(B_0)\le N^2\), this proves \eqref{eq:rough}.
In particular the dependence on \(t\) in the bounded terms of
the length estimates has disappeared.
\end{proof}

\section{Choosing the flags}\label{sec:flags}

We choose ordinary flags at the residual point in two incidence
spaces. The flags in the full problem will be obtained from those
in the triangular problem by elements of \(1+\rowrad\). This
restriction is needed to compare components in
\S\ref{sec:components}. All linear algebra in this section works
over an arbitrary field.

\subsection{A criterion for strict inequality}\label{subsec:defect}

Write \(\partial_*(X)=X-X^*\) with the residual involution of
\S\ref{sec:dimension}. For a full flag \(\mathscr F\) with
stabilizer algebra \(\bb_{\mathscr F}\), and a matrix subspace
\(B_0\), put
\[
  L_{\mathscr F}(B_0)=\dim(B_0\cap\bb_{\mathscr F}),\qquad
  B_0^{\sa}=B_0\cap\ker\partial_* .
\]
Then
\begin{equation}\label{eq:loss}
 L_{\mathscr F}(B_0)-u(B_0)
 =\dim(B_0^{\sa}\cap\bb_{\mathscr F})
   -\dim\frac{\partial_*(B_0)}{\partial_*(B_0\cap\bb_{\mathscr F})}.
\end{equation}
Indeed the restriction of \(\partial_*\) to
\(B_0\cap\bb_{\mathscr F}\) has kernel
\(B_0^{\sa}\cap\bb_{\mathscr F}\). Subtracting the dimension
of \(\partial_*(B_0)\) gives \eqref{eq:loss}, also in
characteristic two. Suppose that
\begin{equation}\label{eq:sharp}
              \partial_*(A_0\cap\bb_{\mathscr F})=\partial_*(A_0).
\end{equation}
For every \(B_0\subset A_0\), we then have
\[
    L_{\mathscr F}(B_0)-u(B_0)\le
                   L_{\mathscr F}(A_0)-u(A_0).
\]
Equality forces \(A_0^{\sa}\cap\bb_{\mathscr F}\subset B_0\).
There is no need for \(B_0\) to be stable under the involution.
It suffices, therefore, to arrange that the self-adjoint parts of
the respective stabilizers generate the desired algebra.

Choose a basis \(x_1,\ldots,x_m\) of \(X\) adapted to the
blocks and define \(\alpha(i)\) by \(x_i\in X_{\alpha(i)}\).
Use the paired basis \(y_1,\ldots,y_m\) of \(Y\) and, at two,
the vector \(z\) on \(Z\). Delete \(z\) wherever
there is no middle line. An ordered basis denotes the flag of
successive initial spans. Use the orders
\begin{equation}\label{eq:flagorders}
 \begin{aligned}
  \mathscr F^+&=(x_1,y_1,\ldots,x_m,y_m,z),\\
  \mathscr F^-&=(y_1,x_1,\ldots,y_m,x_m,z),\\
  \mathscr F^s&=(x_1,\ldots,x_m,z,y_1,\ldots,y_m).
 \end{aligned}
\end{equation}
For each of \(\mathscr F^\pm\), condition \eqref{eq:sharp}
holds for both \(\Aa\) and \(\At\). For \(\mathscr F^s\) it
holds for \(\At\). To see this, write \(e_{ab}\) for the matrix
unit carrying the basis vector \(b\) to \(a\). We have
\(e_{ab}^*=e_{b^*a^*}\). In each orbit of size two in \(A_0\)
at least one unit is upper triangular in the indicated order.
For the first two orders, the relative order of positions from
different pairs reverses under the adjoint, as it does for
positions involving \(z\). Within a pair the two off-diagonal
units are fixed individually. For the last order the two halves
have the same internal order and every position in \(\rowrad\)
is upper triangular. This proves the assertions, since the fixed
units contribute zero to the image of \(\partial_*\).

For two distinct noncentral pairs, take one index \(a\) in the
first and \(b\) in the second, and put
\begin{equation}\label{eq:shear}
     D=e_{ab}-e_{b^*a^*},\qquad U_{ab}=1+D,\qquad
                        Q_b=e_{bb}+e_{b^*b^*}.
\end{equation}
Then \(D^2=0\) and \(U_{ab}^{-1}=1-D=U_{ab}^*\). Consequently
if \(U_{ab}\in A_0^\times\), conjugation preserves \(A_0\)
and commutes with \(\partial_*\). It takes \(\mathscr F^+\)
to another flag satisfying \eqref{eq:sharp}. We will use
\begin{equation}\label{eq:shearproj}
            U_{ab} Q_b U_{ab}^{-1}-Q_b=e_{ab}+e_{b^*a^*}.
\end{equation}

\subsection{Generating both algebras}\label{subsec:bothflags}

Make a list of pairs of flags. The first member specifies a
triangular datum with \(U_v=1\) as in \S\ref{subsec:incidence},
and the second specifies a full flag. They have the form
\((\mathscr F,U^\star\mathscr F)\), \(U^\star\in1+\rowrad\).
Take the following pairs.
\begin{enumerate}
\item Take \(\mathscr F^\pm\) in both problems. Also take
\(U_{x_i x_j}\mathscr F^+\) in both problems for all \(i\ne j\)
in the same block of \(X\). These are changes of basis inside
the diagonal blocks.
\item For every \(i\ne j\), take \(\mathscr F^+\) in the
triangular problem and \(U_{x_i y_j}\mathscr F^+\) in the full
problem. Here \(i,j\) need not belong to the same block.
\item At two take one further pair, with \(\mathscr F^+\) in
the triangular problem and \((1+e_{zy_m})\mathscr F^+\) in
the full problem.
\end{enumerate}
Pad the two lists indexed by ordered pairs to length \(m^2\)
each, inserting \((\mathscr F^+,\mathscr F^+)\) at each unused
index. Thus the total length, counting repetitions, is
\(g_0=2+2m^2+\dim Z\), where \(\dim Z=0\) at odd primes.
We will also use the separate pair \((\mathscr F^s,\mathscr F^s)\).

The only remaining case of \eqref{eq:sharp} for the list of \(g_0\)
pairs is the last full flag at two. Put \(x=x_m,\ y=y_m\) and
\(U=1+e_{zy}\). For \(M\) upper triangular in the order
\(\mathscr F^+\), the only possible lower entry of \(U^{-1}MU\)
is \((z,y)\), because \(y,z\) are consecutive at the end.
That entry is \(M_{zz}-M_{yy}-M_{yz}\). Replacing \(M\) by
\[
                       M+(M_{yy}-M_{zz}+M_{yz})e_{zz}
\]
kills that entry without changing \(\partial_*(M)\). This proves
\eqref{eq:sharp}. Moreover, the new self-adjoint stabilizer contains
\begin{equation}\label{eq:middle}
      U(e_{zz}-e_{xz})U^{-1}=e_{zz}-e_{xz}-e_{zy}+e_{xy}.
\end{equation}

\begin{lemma}\label{lem:generate}
In \(\At\) the self-adjoint stabilizers of the first members of
the \(g_0\) pairs, together with that of \(\mathscr F^s\), generate
\(\At\) as an algebra. In \(\Aa\) the self-adjoint stabilizers of
the second members of the \(g_0\) pairs already generate \(\Aa\).
\end{lemma}

\begin{proof}
In the triangular problem \(\mathscr F^+\) gives all \(Q_{x_i}\),
all \(e_{x_i y_i}\), and \(e_{zz}\) when present.
For \(i\ne j\) in one block, \eqref{eq:shearproj} gives
\(e_{x_i x_j}+e_{y_j y_i}\). Right multiplication by \(Q_{x_j}\)
isolates the first term, hence we have both. Every outer block
has size at least two. Multiplying opposite units now gives
all individual diagonal units. In the stabilizer of \(\mathscr F^s\)
we have the self-adjoint elements
\[
                e_{x_i y_j}+e_{x_j y_i}\quad (i\ne j),
                   \qquad e_{x_i z}+e_{z y_i}
\]
when the indicated indices exist. Left multiplication by the
individual diagonal units separates the summands. This gives
all of \(\rowrad\) and proves the first assertion.

In the full problem the two orders \(\mathscr F^\pm\) give
\(e_{x_i y_i}\) and \(e_{y_i x_i}\). Hence all individual outer
diagonal units are available. Equation~\eqref{eq:shearproj} for
\(a=x_i,\ b=y_j\) now gives \(e_{x_i y_j}+e_{x_j y_i}\),
and we can again isolate each term. Multiplication yields all
matrix units on \(X\oplus Y\). If there is a middle line, apply
the individual projections to \eqref{eq:middle} to obtain
\(e_{xz}\) and \(e_{zy}\). All remaining units follow by
multiplication.
\end{proof}

\subsection{Distribution of local degrees}

Fix a power of two
\[
                  J\ \ge\ \max\{4,1+(N^2+1)g_0\}.
\]
Take \(J\) sets of primes with identical lists of local degrees
as in Lemma~\ref{lem:fields}. The sum of the degrees in each set
is \(d/J\). Use one set for \((\mathscr F^s,\mathscr F^s)\)
and at least \(N^2+1\) sets for each of the \(g_0\) pairs.
Allocate any remaining sets to pairs on this latter list. In the
triangular incidence scheme take the block flags and orders just
described, with \(U_v=1\). Write \(U_v^\star\) for the specified
element carrying this flag to the full one.

\begin{proposition}\label{prop:gap}
For either problem, with its specified flags and any proper
multiplicatively closed subspace \(B_0\subsetneq A_0\) over
any extension of \(k\), one has
\begin{equation}\label{eq:gap}
 \sum_{v\mid p}D_v L_v(B_0)-d u(B_0)
 \ \le\
 \sum_{v\mid p}D_v L_v(A_0)-d u(A_0)-d/J .
\end{equation}
\end{proposition}

\begin{proof}
For \(\At\), \eqref{eq:sharp} holds on every set. Equality
everywhere would imply \(B_0=\At\) by \eqref{eq:loss} and
Lemma~\ref{lem:generate}. Thus the integer difference is strict
on at least one set. For \(\Aa\) the same argument gives a
strict difference for at least one of the \(g_0\) pairs, repeated
at least \(N^2+1\) times. On the set with \(\mathscr F^s\), the
advantage of \(B_0\) can be at most \(N^2\) before weighting,
since \(L_v(B_0)\le L_v(A_0)\) and \(u(A_0)\le N^2\).
This leaves at least \(d/J\) in the sum.
\end{proof}

\subsection{Local irreducibility at the selected flags}\label{subsec:localirr}

We now impose the bounds
\begin{equation}\label{eq:degrees}
         D_v>u_N+1,\qquad
       d/J>10(s+1)N^4+N^2+3 .
\end{equation}
The number \(J\) was determined by the block sizes. Thus
Lemma~\ref{lem:fields} allows these choices before any auxiliary
primes are selected.

\begin{lemma}\label{lem:trilocal}
The completed local base \(\LL\) of \S\ref{subsec:incidence},
with the normalization in the full problem, is a normal domain
and satisfies
\[
                  \dim\LL\ \ge\
                       \delta+\sum_{v\mid p}D_v L_v(A_0).
\]
In both problems the local bases satisfy Definition~\ref{def:roots}.
\end{lemma}

\begin{proof}
\firststep{The completed local rings}
For \(\Aa\) this is \eqref{eq:dimL}, Lemma~\ref{lem:normalbase}
and Corollary~\ref{cor:rootbases}. For \(\At\), changes of the
internal flags on their charts and \(U_v\) act by conjugation by
units of \(\At\). The residual local representation is trivial.
These variables thus give free parameters in addition to the
fixed-flag equations for
\(\At\cap\bb_v\). In the interleaved basis this is an upper
triangular matrix algebra containing all diagonal units and
specified by a transitive set of positions. Write \(L_v=L_v(\At)\).

\proofstep{2}{The triangular coordinates}
One may keep the coordinates of the full upper triangular
chart. There are then \((D_v+2)B_N-N\) parameters before imposing
the relation. For each of the \(D_v+2\) generators set the
\(B_N-L_v\) forbidden entries equal to zero. These are independent
coordinates, since the diagonal of \(x_1\) has already been fixed.
The resulting algebra is closed under multiplication and inversion
of units by transitivity. In particular the forbidden entries of
the relation vanish identically in this quotient. Its diagonal
is the identity. This leaves \(L_v-N\) equations, with expected
relative dimension
\[
    (D_v+2)B_N-N-(D_v+2)(B_N-L_v)-(L_v-N)=(D_v+1)L_v .
\]
The argument of Lemma~\ref{lem:ordlocal} applies to this smaller
set of positions. For an upper triangular matrix with distinct diagonal,
the equations for its diagonalizing upper unitriangular matrix
are solved in order of distance from the diagonal. All products
in a missing position are zero by transitivity. Thus the unique
diagonalizer lies in the allowed positions and solving for a
commutator partner works within the algebra. The same smooth
opens have complement of codimension at least \(D_v\) in the
ambient space. This proves the assertion on the fixed-flag
chart, including the Jacobian bound for Lemma~\ref{lem:normalbase}.
Its dimension is \((D_v+1)L_v\). At the old primes the Frobenius
matrix is free in \(\At^\times\). Adding the charts successively
as in that lemma proves the dimension and normality assertions.

After undoing \(U_v\), the condition on a full interleaved flag
imposes ordinarity on the associated diagonal blocks, with their
own subsequences of the ordered characters. This follows by
projecting the triangular matrices to the diagonal blocks.
Thus Corollary~\ref{cor:rootbases} applies.
\end{proof}

Put
\begin{equation}\label{eq:rt}
       r_\circ=\dim\LL+Nt-du_{A_0},\qquad
                         r_* =sN^2+N(d+t).
\end{equation}
For the full problem \(r_\circ=r_*+\delta\). We give the
following result for the indicated completions only. Other
residual flags can have different component behaviour.

\begin{proposition}\label{prop:bad}
With the selected flags and with the test of
Proposition~\ref{prop:finite}, the complement of the spanning
open in \(\Spec\mathscr R\) has dimension at most
\(r_\circ-N^2-3\).
\end{proposition}

\begin{proof}
For a prime quotient \(S\) in the complement, take the
subalgebra \(B_0\) furnished by Proposition~\ref{prop:rough}.
The same \(B_0\) occurs at every prime over \(p\), so we may
apply \eqref{eq:gap} over its residue field. By
Lemma~\ref{lem:trilocal} we obtain
\[
 \begin{aligned}
 \dim S
   &\leq \delta+Nt+\sum_{v\mid p}D_vL_v(A_0)-du(A_0)
                       -d/J+10(s+1)N^4\\
   &\leq r_\circ-d/J+10(s+1)N^4 .
 \end{aligned}
\]
Now use \eqref{eq:degrees}.
\end{proof}

\begin{proposition}\label{prop:unique}
Under the hypotheses of Proposition~\ref{prop:bad}, the completed
ring has a unique minimal prime. The component has dimension
\(r_\circ\), is spanning at its generic point and dominates
the completed local base.
\end{proposition}

\begin{proof}
Set \(h=h_{A_0}\), \(e=e_{A_0}\). By \eqref{eq:presentation}
the ring is a quotient of a complete normal local domain of
dimension \(r_\circ+h-e\) by at most \(h\) equations. Each
component has dimension at least \(r_\circ-e\), with \(e\le N^2\).
Thus every component meets the spanning open, where the space is
normal by Theorem~\ref{thm:regular}. That theorem gives dominance
and dimension \(r_\circ\) for every component.

Suppose there is more than one component. Partition the
components into two nonempty families, with unions cut out by
\(I_1,I_2\) in the complete ambient domain \(A\). Their
intersection misses the normal open. Put \(D=\dim A\) and
\(c=\dim A/(I_1+I_2)\). By Proposition~\ref{prop:bad},
\[
                 D-h-c\ge N^2+3-e\ge3.
\]
Lift a system of parameters of \(A/(I_1+I_2)\) and write
\(J\) for the ideal generated by the lifts. Thus for
\(L_i=I_i+J\) the sum \(L_1+L_2\) is primary to the maximal
ideal \(\mathfrak m\), while \(\dim A/L_i\ge D-h-c>0\)
by the height theorem on any component of the corresponding
family. Set-theoretically \(V(L_1\cap L_2)\) is cut out by
the original equations and the \(c\) parameters.

Write \(H^j_J(A)\) for local cohomology with support in \(V(J)\). Hartshorne--Lichtenbaum vanishing \cite[Theorem~3.1]{Har68}
gives \(H^D_{L_i}(A)=0\). The Mayer--Vietoris sequence now
gives a surjection
\[
         H^{D-1}_{L_1\cap L_2}(A)
                  \longrightarrow H^D_{\mathfrak m}(A).
\]
Local cohomology depends only on the radical of the support
ideal. The \v{C}ech complex on the \(h+c\) equations above
therefore computes the source, which vanishes since
\(h+c<D-1\). The target is nonzero by
\cite[(1.4)--(1.7)]{BR86}, a contradiction.
\end{proof}

\section{Auxiliary primes with distinct generic eigenvalues}\label{sec:discriminants}

Put
\begin{equation}\label{eq:disc}
              \mathfrak D=\prod_{w=1}^t
                  \disc\det(X-M_w).
\end{equation}
Here \(\disc f=\prod_{i<j}(\alpha_i-\alpha_j)^2\) for a
monic polynomial \(f\) with roots \(\alpha_i\) counted with
multiplicity. We view this symmetric expression as a polynomial
in the coefficients of \(f\).
Nonvanishing of \(\mathfrak D\) at \(W_0\) gives no information
on its reduction modulo the uniformizer. We choose the markings
in two stages. At the first stage the finite test gives local
irreducibility by \S\ref{sec:flags}. We choose the second set
using the resulting generic points on the special fibre. These
new markings in turn allow us to vary the Frobenius matrices
at the first set.

\begin{proposition}\label{prop:discs}
We can choose the markings to satisfy Proposition~\ref{prop:finite}
with \(t\) arbitrarily large and with the following properties.
\begin{enumerate}
\item We have \(\mathfrak D(W_0)\ne0\), with \(b_{wj}=0\) for all \(w,j\).
\item For the full matrix problem in characteristic \(p\), at
the selected full flags and for each normalized branch of the
old product, \(\mathfrak D\) is nonzero at the unique generic
point of the completed problem.
\end{enumerate}
\end{proposition}

\subsection{Successive choices of markings}\label{subsec:successive}

Here is a useful variant of Lemma~\ref{lem:marked}. Choose a
first set of markings \(\mathcal I\) and form its limit \(\Pi_{\mathcal I}^+\),
with subgroup \(H_{\mathcal I}\) above the cyclotomic kernel. For a finite
list \(z_w\in H_{\mathcal I}\), \(w\in \mathcal J\), a disjoint second set of
markings can be added so that killing the second inertia groups
in the final limit gives \(\Pi_{\mathcal I}^+\) with
\(\phi_w\mapsto z_w\) for \(w\in \mathcal J\).
We denote by \(\mathcal I_n\) and \(\mathcal J_n\) the two
sets of arithmetic primes at level \(n\) corresponding to the
labels in \(\mathcal I\) and \(\mathcal J\), respectively.

Indeed, lift each \(z_w\) to a word in the free profinite group
\(\mathcal F_{\mathcal I}\) of the first construction. For each integer
\(b\), take the common quotient of \(\mathcal F_{\mathcal I}\) by the
intersection of the kernels of its maps to groups of order
at most \(b\). In this finite quotient the images of the
relation groups of the first levels agree with the image of
the limiting relations for sufficiently large levels. The
further quotient by that common image is therefore shared by
\(\Pi_{\mathcal I}^+\) and all these first levels. Increase \(b\) along a
subsequence, including at each stage the desired finite
cyclotomic quotient and \(\Delta\). Apply Chebotarev over \(F\) to
this finite quotient of \(G_{F,T\cup\mathcal I_n}\), realizing the
prescribed images of the words as Frobenii on the chosen
sides. We may require increasing cyclotomic depth also at
the first primes. Form the limit for
the combined list. The quotient assertion follows by testing
finite assignments as in Lemma~\ref{lem:marked}(ii).
Indeed, once the new inertia images are trivial, an assignment
to a group of order at most \(b\) at a sufficiently deep level
comes from the first level, and the value of each new
Frobenius is forced to be the value of the chosen word.
Conversely each assignment on the first limit extends in
this way. In particular the projection to \(\Pi_T^+\) uses the images of
\(z_w\) in \(H_T\). This procedure allows us to make a choice
using the generic points of the first limit.

\subsection{Density in the first limit}

First choose \(\mathcal I\) to meet the finite test for \(\Pi_T^+\).
In every required open coset of \(H_T\), choose an element whose
matrix at \(W_0\) has distinct eigenvalues. This is possible by
Lemma~\ref{lem:singleblock}, applied to the preimage of the
coset. We may increase the size so that \(N|\mathcal I|\ge d u_A\)
for every prescribed algebra. Form the first limit. For any
one of the old branches in (ii), let \(K'\) be an algebraic
closure of the fraction field at the unique generic point of
Proposition~\ref{prop:unique}, and let \(r_{\mathcal I}\)
be its representation.

\begin{lemma}\label{lem:densespecial}
Every open coset in \(H_{\mathcal I}\) contains an element
whose matrix under \(r_{\mathcal I}\) has distinct eigenvalues.
\end{lemma}

\begin{proof}
Fix a prime \(v\mid p\) and work in the basis of the framed flag.
Let \(X,Y\) be the upper triangular matrices of \(x_3,x_5\)
in the presentation in Lemma~\ref{lem:ordlocal}. These occur
in different commutators, since \(D_v\ge4\).
For every \(m>0\) the diagonal entries of \(X^m\) are pairwise
distinct, and \(U_m=X^mYX^{-m}Y^{-1}\) is regular unipotent.

Indeed, for \(i<j\) we can test both assertions on the formal line
over the residue field \(k\) given by
\[
                  X=1+t e_{ii},\qquad Y=1+t e_{ij}.
\]
Take the other generators to one, the weights prescribed by the
diagonals and the other local factors at their closed points.
This defines a map from the completed local base to \(k[[t]]\)
since the partners of both generators map to one.
On this line the difference of the two diagonal entries of
\(X^m\) is \((1+t)^m-1\). Its leading coefficient is one,
even when \(p\mid m\).
When \(j=i+1\), the \((i,j)\)-entry of \(X^mY-YX^m\) is
\(t((1+t)^m-1)\). These nonvanishings hold at the global
generic point by dominance in Proposition~\ref{prop:unique}.
Since \(U_m(YX^m)=X^mY\) and \(U_m\) is upper unitriangular,
every entry of \(U_m\) immediately above the diagonal is nonzero.
Their product is the top right entry of \((U_m-1)^{N-1}\).

Now take \(\mathcal G=\Pi_{\mathcal I}\), the subgroup over \(E\),
and \(\alpha=\eps\) in Lemma~\ref{lem:coset}.
Spanning on \(H_{\mathcal I}\) gives irreducibility. Choose
\(m>0\) so that \(X^m\) lies in the identity component of the
Zariski closure of \(r_{\mathcal I}(\mathcal G)\). Normality puts
\(U_m\) in that same component. Its unique stable flag is the
chosen one and \(M=X^m\) preserves it. This proves the lemma.
\end{proof}

\subsection{The second set and the first discriminants}

\begin{proof}[Proof of Proposition~\ref{prop:discs}]
\firststep{The second set of auxiliary primes}
By Lemma~\ref{lem:densespecial} the elements giving nonzero
discriminant at this generic point are dense in the profinite
topology. They form an open set, since nonvanishing
in the complete local prime quotient can be tested at some
finite precision. Intersect these dense open sets over the
finitely many old branches. Intersect also with the condition
of distinct eigenvalues at \(W_0\). The latter is dense open by
Lemma~\ref{lem:singleblock} and the open surjection
\(H_{\mathcal I}\to H_T\).

Apply the construction of the finite test in
Proposition~\ref{prop:finite} with base \(\Pi_{\mathcal I}^+\).
The proof works for this base because it is finitely generated
and has an open normal pro-\(p\) subgroup with torsion-free
cyclotomic image. Choose \(\mathcal J\) so that the elements
\(z_w\) meet all fibres required by this test and lie in the
preceding intersection. Take \(N|\mathcal J|\ge d u_{\Aa}\).
Form the final marked limit as in \S\ref{subsec:successive}.
The test over \(\Pi_T^+\) still holds by the choice of
\(\mathcal I\). This gives (i) and the full conclusions of
Proposition~\ref{prop:unique} for the final problem.

Setting the polynomial coefficients at \(\mathcal J\) equal to
zero recovers the first problem, since it kills these inertia
generators and sends their Frobenii to \(z_w\). This statement
also holds after the fixed local base changes and completions.
Every second discriminant is therefore nonzero in a prime
quotient of the final ring, hence at its unique generic point.

It remains to deal with \(w\in\mathcal I\). Write
\(P=L[[x_1,\ldots,x_a]]\) with \(a=a_{\Aa}\), \(R=P/I\) as in
\eqref{eq:localpresentation}, and let \(\mathfrak p\) be the
unique minimal prime over \(I\). Fix a matrix \(M\) over \(P\)
lifting \(M_w\). Choose \(N^2\) words in \(H\) whose matrices
form a basis at \(\mathfrak p\), and lift their basis determinant
to \(\alpha\in P\setminus\mathfrak p\).

\proofstep{2}{Prescribing a variation of Frobenius}
Take a local map \(P/\mathfrak p\to\DD\) as in
\S\ref{sec:regularity}. For every \(l>0\) let \(B=\DD/\pi^l\)
and let \(\theta_l\colon P\to B\) be the resulting map. Write \(M_{\theta_l}=\theta_l(M)\).
We claim that for every \(V\in\Mat_N(B)\) there are a relative
derivation \(D:P\to B\) at \(\theta_l\), killing \(I\), and a matrix
\(Y\in\Mat_N(B)\) such that
\begin{equation}\label{eq:slot}
         D(M)+YM_{\theta_l}-M_{\theta_l}Y=\theta_l(\alpha)^4V .
\end{equation}

Work at a sufficiently deep arithmetic level for this precision.
At \(w\) use the zero local condition on cohomology. Keep the
other conditions of \S\ref{subsec:obstruction}. The dual classes
now have no restriction at \(w\). Nevertheless the proof of
Proposition~\ref{prop:finite} applies to them with the markings
in \(\mathcal J\) alone. Indeed, in the reduction of the span in
that proof we kill only the inertia groups at \(\mathcal J\),
so the action descends to the first group
\(\Pi_{\mathcal I}^+\). The second list was chosen for exactly
this test. We obtain \eqref{eq:tracezero} on the final \(H\).
The adjugate of the basis matrix shows that the span of the
selected matrices contains \(\theta_l(\alpha)\Mat_N(B)\).
In the proof of Lemma~\ref{lem:denom} we may replace
\(\pi^a\) throughout by \(\theta_l(\alpha)\), since only this
containment is used. Multiplication by \(\theta_l(\alpha)^4\)
therefore carries every such class into \eqref{eq:inflation}. In particular its restriction at \(w\)
is zero, since both marked generators lie in \(H\).
These calculations can be made on the limit group at the given
precision. The identification with the finite-level calculation
in \S\ref{subsec:obstruction} also respects the zero local
condition, which only tests a coboundary on two generators.

Prescribe the local variation \(\dot M_w=V,\ \dot f_w=0\),
with the inertia variation given by \eqref{eq:localder}.
It exists at the arithmetic level, since the two lifted matrices
commute and \(q_{w,n}-1\) kills the order of the lifted inertia
for all sufficiently large \(n\). By Poitou--Tate exactness, the
obstruction to realizing this class globally with the conditions
away from \(w\) is its local pairing with the dual classes just
considered. It vanishes after multiplication by \(\theta_l(\alpha)^4\).
After normalizing the first frame at \(T\), the global variation
differs from the prescribed multiple at \(w\) by an infinitesimal
change of basis. This preserves the polynomial condition.
Transport back to the limit and use \eqref{eq:localpresentation}
to obtain \eqref{eq:slot}.

\proofstep{3}{Passage to the reduced component}
Put \(K=\Frac(P/\mathfrak p)\). We show that over \(K\), and
over any extension field of \(K\), we can solve
\begin{equation}\label{eq:generic-slot}
                  D(M)+YM-MY=V,\qquad D(\mathfrak p)=0
\end{equation}
for arbitrary \(V\). Here we use the generic map in the matrix
terms and \(D\) is relative to \(L\). Take generators \(e_i\) of
\(\mathfrak p\). Theorem~\ref{thm:regular} gives
\(I_{\mathfrak p}=\mathfrak pP_{\mathfrak p}\), hence there is an
\(s\notin\mathfrak p\) with \(s e_i\in I\) for all \(i\).
Write \(\partial_j\) for formal differentiation with respect to
\(x_j\), applied entrywise to matrices. For a column
\(u=(u_j)\in P^a\) and \(Y\in\Mat_N(P)\), form the matrix over
\(P\) of the linear map
\[
 (u,Y)\longmapsto
 \left(\left(\sum_j u_j\partial_j e_i\right)_i,\
       \sum_j u_j\partial_j M+YM-MY\right).
\]
At the generic point it suffices to hit each vector
\((0,e_{ab})\). Otherwise a row annihilating the matrix over \(K\)
detects this vector. Clear denominators and lift the row to \(P\),
with value \(c\notin\mathfrak p\) on that vector. Choose the
curve \(P/\mathfrak p\to\DD\) to keep \(cs\alpha\) nonzero, as
in \S\ref{sec:regularity}. At every precision, multiply the
solution of \eqref{eq:slot} for \(e_{ab}\) by \(\theta_l(s)\).
The first coordinates are zero, since
\(0=D(se_i)=\theta_l(s)D(e_i)\). The lifted row annihilates the
specialized matrix because its product with the original matrix
has entries in \(\mathfrak p\). Evaluation on this solution gives
\(\theta_l(cs\alpha^4)=0\) for all \(l\), contrary to the choice of
the curve and the separatedness of \(\DD\). This proves
\eqref{eq:generic-slot} by linearity. Formal partial derivatives
define the required derivations into the extension field.

\proofstep{4}{Algebraic independence and the discriminant}
Let \(g\) be a matrix of independent variables and set
\(K_1=K(g)\), \(Z=gMg^{-1}\). For any \(W\in\Mat_N(K_1)\)
solve \eqref{eq:generic-slot} with \(V=g^{-1}Wg\).
The derivation descends to \(P/\mathfrak p\), extends by the
quotient rule to \(K\), and extends further to \(K_1\) by
\(D(g)=gY\). Differentiating \(Zg=gM\) gives \(D(Z)=W\).

The entries of \(Z\) are algebraically independent over the
prime field. Otherwise let \(f\) be a nonzero polynomial of
least total degree vanishing on these entries. For \(W=e_{ij}\)
the identity \(D(f(Z))=0\) gives
\((\partial f/\partial Z_{ij})(Z)=0\). Minimality implies that
every partial derivative of \(f\) is the zero polynomial. In characteristic zero
this makes the polynomial constant. In characteristic \(p\)
each exponent in its support is divisible by \(p\), so the
polynomial is the \(p\)-th power of one over the same prime
field. Its root gives a relation of smaller degree. Finally the
discriminant polynomial is nonzero, as one sees on the diagonal
matrix with independent diagonal entries. It is invariant under
conjugation, so the discriminant of \(M_w\) is nonzero over \(K\).
This proves (ii).
\end{proof}

We fix the resulting list, of size \(t=|\mathcal I|+|\mathcal J|\),
and its marked limit. Further passage to a subsequence will preserve
all these properties.

\section{Components through the two points}\label{sec:components}

We now locate the two points \(W_0\) and \(W_1\) in a common
space of matrix data. We first compare the components for the
two tame types along the special fibre. We then use the triangular
incidence scheme to pass from the block flags at \(W_1\) to the
full flags of \S\ref{sec:flags}. This last step requires varying
the residual flag itself.

\subsection{The images without flags}\label{subsec:closedimages}

We use a common affine space of global matrix data
\[
                         \mathcal M=\Spec R_{\Aa}^{\rm big}
\]
with its frames, weights and polynomial coefficients. Inside
it impose \eqref{eq:poly} and the old equations on side
\(\theta=1\) or \(\chi\), and take the projective incidence
scheme of ordinary flags above \(p\). Denote the closed image,
with reduced structure, by \(\mathcal Z_\theta\). The corresponding
closed image over \(k\) is denoted by \(\mathcal Z_k\).
It is the support of the special fibre on both sides, since the
equations there coincide and proper surjections stay surjective
under base change. For brevity define the open condition
\begin{equation}\label{eq:omega}
 \Omega=\left\{
 \begin{array}{l}
   H\text{ spans }\Aa,\quad \mathfrak D\ne0,\\
   \text{the ordered inertia characters at each }v\mid p
                  \text{ are pairwise distinct}
 \end{array}\right\}
 \quad\text{on }\mathcal M.
\end{equation}
Recall that \(H\) is defined on the marked group before
\eqref{eq:poly} is imposed.

For a fixed old branch on the whole space or the special fibre,
take its normalization as in \S\ref{subsec:products} and form
the corresponding incidence scheme. The specified residual
flags give a point above the closed point, unique once the
flags are specified. The actual local ring there has just one
minimal prime by faithful flatness of completion and
Proposition~\ref{prop:unique}. Denote the closed images of the
components through these points by
\[
     \mathcal C_{1,\boldsymbol\lambda},\qquad
     \mathcal C_\chi,\qquad
     \mathcal C_{k,\boldsymbol\lambda},
\]
where \(\boldsymbol\lambda\) ranges over lists of Jordan
partitions at the old primes. We call these the distinguished
components. Passing from a fixed old branch to its normalization
does not affect this definition. Indeed the map on incidence
schemes is finite surjective with a single point above the
specified closed point. Any component through the latter
before normalization lifts to a component through its preimage,
by closedness and surjectivity. In particular there is a unique
component there also before normalization.

\begin{proposition}\label{prop:comparison}
\begin{enumerate}
\item The distinguished components have dimensions \(r_*+1\)
on the whole space and \(r_*\) on the special fibre. Their
generic points are in \(\Omega\). They are irreducible components
of the respective closed images. More generally, every component
of \(\mathcal Z_\theta\) or \(\mathcal Z_k\) meeting \(\Omega\)
has the corresponding dimension.
\item For each \(\boldsymbol\lambda\),
\begin{equation}\label{eq:contain}
     \mathcal C_{k,\boldsymbol\lambda}\subset
         \mathcal C_{1,\boldsymbol\lambda}\cap\mathcal C_\chi .
\end{equation}
On each side the indicated component is the only component
of the whole closed image through the generic point of
\(\mathcal C_{k,\boldsymbol\lambda}\).
\end{enumerate}
\end{proposition}

\begin{proof}
\firststep{Dimensions on the spanning open set}
We first give the dimension argument using just the spanning
condition and distinctness of inertia characters. By
Lemma~\ref{lem:flagimage} the projection from the incidence
scheme has finite geometric fibres over that open, also with
a finite normalization at the old primes. At the specified
closed point the component of the incidence scheme has local
dimension \(r_\circ\) by Proposition~\ref{prop:unique}. The
generic point of the completion is spanning and maps to the
generic point of the completed local base, where the ordered
inertia characters are distinct by Lemma~\ref{lem:ordlocal}.
Both conditions are detected by nonvanishing, so they hold
at its contraction, the generic point of the component.
For a component of any of these proper incidence schemes
meeting the open, take any closed point of the component over
the closed point of the affine base. In the local completion
there, minimal primes above the component contract to the
generic point of the component by flatness. They meet the
spanning open, so Theorem~\ref{thm:regular} gives the
same dimension \(r_\circ\), using Lemma~\ref{lem:normalbase}
at the possibly different flags. This is the local dimension
of that component before completion. Here one may extend the
residue field at the closed flag by a finite unramified
extension.

\proofstep{2}{Dimensions of the closed images}
The dimension formula now gives dimension \(r_\circ\) for
the closed image of each such component. Explicitly the morphism
from the component to its image is of finite type, the image
is the spectrum of a complete local domain, and the generic
field extension has transcendence degree zero. The point used
for local dimension has residue field finite over the closed
residue field. Thus the formula over a universally catenary
base gives exactly the dimension of the image. Since the
normalized old branches cover the original space, every image
component meeting this open is obtained in this way. A closed
irreducible set obtained above cannot be properly contained
in another component, by equality of dimensions.

\proofstep{3}{Specialization of the components}
To prove \eqref{eq:contain}, use first the incidence schemes
before normalization, for the fixed old branches. The old
inclusions of Proposition~\ref{prop:old} give the maps from
the special incidence scheme to the two whole ones. The
irreducible image of the component through the specified
flags passes through the corresponding closed point. At
each such point there is only one component. Projection gives
\eqref{eq:contain}. Since \(\mathfrak D\) is nonzero at each
special generic point by Proposition~\ref{prop:discs},
it is also nonzero at the generic points of the indicated
whole components. This proves (i).

\proofstep{4}{Uniqueness of the component}
Finally let a component on either side contain the specified
special generic point. Lift this whole component to the
incidence scheme, first choosing an old branch. The projection from the lifted component to the matrix
space is proper and surjects onto the given component. We may
therefore choose a point of the lifted component above the
specified special generic point. The old matrices of the special
point are generic on their product branch. Indeed the local
completion in Proposition~\ref{prop:unique} dominates the
completed local base, which is faithfully flat over the
normalized old product by Lemma~\ref{lem:normalbase} and its
proof. Thus the old branch on the whole space is forced by
Proposition~\ref{prop:old} and \S\ref{subsec:products}. Before
normalization there is a unique geometric flag over the
special generic point by Lemma~\ref{lem:flagimage}. This
flagged point is the generic point of the distinguished special
incidence component, so its closure contains the specified
residual flag point. The lifted whole component thus passes
through this closed point. On the fixed old branch there is
only one such component, as proved before the statement of the
proposition. Projecting to the matrix space proves \textup{(ii)}.
\end{proof}

\subsection{The characteristic-zero point}\label{subsec:path0}

A \(\DD_i\)-point is a morphism
\(\Spec\DD_i\to\mathcal M\). By its generic point we mean the
image of \(\Spec(\Frac\DD_i)\), and by its reduction the image
of the closed point.
We now locate \(W_0\) and \(W_1\) in these components. Both
give points of \(\mathcal M\) by killing the auxiliary inertia
and setting \(b_{wj}=0\). Take the identity frames. At a
prime above \(p\) the ordered characters for \(W_0\) are
\[
                      \eps^{1-j}\xi|_{I_v},\qquad 1\le j\le N .
\]
Indeed the Steinberg ordinary flag before the twist has
unramified graded characters times \(\eps^{1-j}\) in this
order, as recalled in \S\ref{sec:ordinary}. Intersect this
flag with the lattice. These inertia characters are distinct,
and trivial on torsion units by the local cyclotomic image
condition. At \(W_1\) all the ordered inertia characters are
trivial. Thus both points are on side \(1\), with \(W_0\)
in \(\Omega\) by Lemma~\ref{lem:singleblock} and
Proposition~\ref{prop:discs}.

\begin{proposition}\label{prop:path0}
Every component of \(\mathcal Z_1\) containing the generic
point of \(W_0\) is a distinguished component.
\end{proposition}

\begin{proof}
Lift the component to the incidence scheme with a normalized
old branch. By properness there is a point above \(W_0\) on
that component. We can lift the DVR point, allowing a finite
coefficient extension, since the generic flag is unique, the
old normalization is finite and the incidence scheme is proper.
At this lifted generic point the scheme is normal by
Theorem~\ref{thm:regular} and Remark~\ref{rem:projective}.
Keep the old data fixed and use \S\ref{subsec:kill} at all
primes over \(p\). After inversion of the uniformizer each path has irreducible
source and lies in the normal spanning open. The irreducible
components of this open are disjoint and open and closed in it.
The two paths share an endpoint, so both lie on the component
containing the chosen lift.

When the local matrices above \(p\) are the identity one can
vary all their flags keeping everything else fixed. The product
of flag varieties over the fraction field is geometrically
connected, and remains in the normal open, so it stays on
that component. Choose integral flags specializing to the
specified residual flags of \S\ref{sec:flags}. Their
generic point specializes to the chosen closed point of the
incidence scheme. By Proposition~\ref{prop:unique} the component
is the one used to define \(\mathcal C_{1,\boldsymbol\lambda}\)
for this old branch. Projection proves the assertion.
\end{proof}

\subsection{The positive-characteristic point}\label{subsec:path1}

\begin{proposition}\label{prop:path1}
The generic point of \(W_1\) belongs to
\(\mathcal C_{k,\boldsymbol 0}\).
\end{proposition}

\begin{proof}
\firststep{The block diagonal problem}
Begin in the problem of type \(\Ac\) over \(\DD_1\)
with the old framed matrices fixed at those of \(W_1\), which
are unramified. At every prime above \(p\) use independent
ordinary flags inside each diagonal block. Assign the weights in
the order of the corresponding list in \S\ref{subsec:bothflags}.
Such integral flags exist by Lemma~\ref{lem:fields}(ii).
Since \(W_1\) is unramified at \(p\), all the graded inertia
characters are trivial. The spanning condition for \(\Ac\) holds
at its generic point.

This incidence scheme is projective over a complete local matrix
base. At every closed flag the completed local base is a product of
ordinary charts for the diagonal blocks over \(\DD_1\), normal
by Lemma~\ref{lem:normalbase}. Its prescribed data satisfy
Corollary~\ref{cor:rootbases}. The global incidence scheme is
therefore normal on the spanning open for \(\Ac\) by
Theorem~\ref{thm:regular} and Remark~\ref{rem:projective}.
Apply \S\ref{subsec:kill} to all primes above \(p\), block by
block simultaneously. The generic images of both paths lie in
this open. At the endpoint where all the local matrices above
\(p\) have become one, the entire product of the internal flag
varieties is available. As in Proposition~\ref{prop:path0}, one
component thus contains the initial generic point and specializes
to the specified internal flags of \S\ref{subsec:bothflags}.

\proofstep{2}{Passage to the triangular problem}
Map the block diagonal problem into the triangular incidence
scheme of \S\ref{subsec:incidence}, using the ordered direct
sums of the universal subbundles and taking \(U_v=1\). This is
a morphism over the map on matrix data which forgets the extra
coefficient structure and the requirement on the old Frobenii.
The image closure of the component just constructed is irreducible
and passes through the specified closed point of the triangular
problem. By Proposition~\ref{prop:unique} and faithful flatness of
completion, there is just one triangular component through that
point.

\proofstep{3}{Variation of the residual flags}
Keep now the residual matrices, frames, weights, polynomial
coefficients and internal flags fixed. The entire affine space
\[
                            \prod_{v\mid p}(1+\rowrad)
\]
occurs in the triangular scheme since the residual local matrices
are one. It is irreducible and passes through the same closed
point. Hence it lies on that same component. In particular this
component contains the point at which \(U_v=U_v^\star\) for
every \(v\). This is the step for which we use the actual incidence
scheme. Completion at \(U_v=1\) would fix the residue of \(U_v\).

\proofstep{4}{Passage to the full problem}
Finally map this triangular component to the full special incidence
scheme using the resulting full flags. At the old primes the
unramified branch is already normal. The image closure is
irreducible, contains a lift of the initial generic point of
\(W_1\), and passes through the specified full residual flags.
It therefore lies in the distinguished special component for
\(\boldsymbol 0\), by Proposition~\ref{prop:unique}. Projection
proves the assertion.
\end{proof}

The conclusions needed from the Galois side are
Propositions~\ref{prop:comparison}, \ref{prop:path0} and
\ref{prop:path1}. Their use below does not require either
spanning for \(\Aa\) or distinct ordered characters at \(W_1\).

\section{Ordinary forms on a definite unitary group}\label{sec:ordinary}

The automorphic construction has three parts. We first attach
semisimple Galois representations to the finite-level eigensystems,
keeping track of the normalization for constituents of different
ranks. We then prove control in the ordinary tower, allowing point
stabilizers of order divisible by \(p\) at the coarser levels.
Finally we identify the order of the inertia characters with the
order of the weights in \S\ref{sec:local}. All the finite-level
forms used here have algebraic weight zero.

\subsection{The group and the initial form}\label{subsec:descent}

Let \(G/F\) be the unitary group of the positive definite
Hermitian form \(h(x,y)={}^t x^c y\) on \(E^N\). Thus for
an \(F\)-algebra \(D\),
\[
  G(D)=\{g\in\GL_N(E\otimes_F D):{}^t g^c g=1\},
\]
where \(c\) acts on the first tensor factor. The lattice
\(\OO_E^N\) defines a reductive model over \(\OO_F\). Indeed
\(\OO_E/\OO_F\) is quadratic \'etale, so the model is
\'etale locally \(\GL_N\). Its integral points give hyperspecial
levels. At an inert prime, the trace on integers and norm on
units are surjective, including in residue characteristic two.
For the latter, lift the norm on residue fields successively by
\[
 \Nm(1+\vpi^m x)\equiv 1+\vpi^m\operatorname{Tr}(x)
                     \pmod{\vpi^{m+1}}\qquad (m\ge1)
\]
using surjectivity of the residue trace. Here \(\vpi\) is a
uniformizer in the base. Choose \(z\) of norm \(-1\) and \(u\)
of trace one. In each pair of coordinates \(e=(1,z)\) and
\((1,0)-ue\) form a hyperbolic basis. This proves quasi-splitness
at all finite primes, the split case being immediate.

We fix Haar measures giving the level
group volume one in each double coset operator. At a split
prime use the chosen side
to identify \(G(F_v)\) with \(\GL_N(F_v)\). For a compact open subgroup
\(U=\prod_v U_v\subset G(\A_F^\infty)\) put
\[
     S(U,\OO)=
       \{f:G(F)\backslash G(\A_F^\infty)/U\longrightarrow\OO\}.
\]
This is the space of functions on a finite set. Replacing
\(\OO\) by a coefficient ring \(B\) gives \(S(U,B)\). We use the right
action on the argument, so \([UtU]\) sends \(f(g)\) to
\(\sum_i f(gt_i)\) for \(UtU=\coprod_i t_i U\). When a vector
transforms by a character of a diagonal group we give the
character for this action.

\paragraph{Finiteness and decomposition.}
Put \(H_{\mathrm f}=G(\A_F^\infty)\) and \(\Gamma_G=G(F)\). By
\cite[Theorem~5.1]{Bor63}, the double quotient of \(G(\A_F)\)
by the product of the archimedean and integral finite factors
on the left and by \(G(F)\) on the right is finite. Projecting
to \(H_{\mathrm f}\) and inverting gives finiteness of
\(\Gamma_G\backslash H_{\mathrm f}/U_0\) for one compact open subgroup
\(U_0\). For any compact open \(U\subset H_{\mathrm f}\), pass first to
\(U_0\cap U\), of finite index in \(U_0\), and then to \(U\).
Thus \(\Gamma_G\backslash H_{\mathrm f}\) is compact. The diagonal copy of
\(G(F)\) is discrete in \(G(\A_F)\), and the archimedean
factor is compact. Hence \(\Gamma_G\) is discrete in \(H_{\mathrm f}\).
The union of the \(S(U,\C)\) is the smooth space of automorphic
forms with trivial infinite type.

Here is a direct construction of the invariant inner product.
A sufficiently small compact open subgroup acts freely on
\(\Gamma_G\backslash H_{\mathrm f}\). Indeed, for one compact open \(U\)
choose representatives of its finitely many orbits. Their
stabilizers are finite. The \(U\)-conjugates of the nonidentity
elements of these stabilizers form a compact subset missing
the identity. Take a compact open subgroup of \(U\) disjoint
from it. For two functions fixed by such a subgroup \(D\),
average their Hermitian product over
\(\Gamma_G\backslash H_{\mathrm f}/D\), with equal mass at every point.
Passing to \(D'\subset D\) leaves the average unchanged,
since all fibres have size \([D:D']\). Common refinements
and conjugation of levels give a well-defined positive
definite invariant form.

For any subrepresentation \(W\), orthogonal projection of
a \(U\)-fixed vector onto the finite-dimensional space \(W^U\)
leaves a difference orthogonal to all of \(W\), by averaging
over \(U\). Thus each subrepresentation has an invariant
complement. The space is therefore an algebraic direct sum
of irreducibles, counted with multiplicity. Indeed, given a
proper subrepresentation and a vector outside it, take a
maximal subrepresentation containing the former and avoiding
the latter, by Zorn's lemma. Its complement is
simple, since splitting it into two nonzero summands would put
the vector in both enlarged spaces and hence in their
intersection. A maximal direct sum of simple subrepresentations
must then exhaust the space.

For clarity, on separating off a finite prime, write the finite
adelic group as \(H_1\times H_2\), with \(H_1\) the local factor.
In an irreducible summand \(V\), the invariants by any compact
open of \(H_2\) are again admissible and unitary as a smooth
\(H_1\)-module. The same argument gives an irreducible
\(H_1\)-submodule \(\sigma\) for a nonzero such space.
Its endomorphisms are scalar by taking an eigenvector on
a nonzero finite-dimensional space of invariants. The
\(H_2\)-translates of \(\sigma\) span \(V\), so evaluation gives
\[
        \sigma\otimes_\C\Hom_{H_1}(\sigma,V)\simeq V
\]
by Schur's lemma. The second factor is irreducible and smooth
for \(H_2\), since \(\sigma\) is cyclic. Iteration gives the
factorization at any finite set of primes. We take level
invariants in this single decomposition and transport it by
the fixed identification \(\C\simeq\ol{\Q}_p\). All these
splittings concern characteristic zero.

\paragraph{Base change and descent.}
We use Labesse's base change theorem in the form of
\cite[\S2.4, Theorem~2.2]{Gue11}. The extension \(E/F\) is
unramified at all finite primes, \(G\) is quasi-split there,
and compactness at infinity gives condition \((*)\) of that
theorem. Thus an automorphic representation of \(G\) has a
base change to an isobaric sum of conjugate self-dual discrete
representations of \(\GL_{n_i}(\A_E)\). It matches the local
components at every split prime and at each inert prime
where the representation is spherical. The infinitesimal
characters at infinity correspond. At split primes we use the
convention of \cite[\S2.4]{CT14}. For \(v\OO_E=ww^c\), write
\(\iota_w:G(F_v)\xrightarrow{\sim}\GL_N(E_w)\) for
projection to the \(w\)-factor. The component at \(w\)
of the base change of \(\sigma\) is
\(\sigma_v\circ\iota_w^{-1}\). Under \(E_w=F_v=E_{w^c}\)
the opposite projection is inverse transpose of the first
one. Equivalently, by conjugate self-duality the component at
\(w^c\) is the contragredient of that at \(w\).

We need a descent of \(\pi_0\) with the prescribed hyperspecial
level at \emph{every} inert prime. For this apply
\cite[Lemma~5.6]{Sho18} with \(L/L^+=E/F\) and \(S=T\) in
the notation of that paper. Indeed \(4\mid d\), all primes of
\(T\) split in \(E\), and \(\pi_0\) is regular algebraic,
conjugate self-dual, cuspidal and unramified outside the
primes above \(T\). For the auxiliary prime of \cite[\S5.1]{Sho18}
take an odd prime \(\ell\) below no prime of \(T\) and split
completely in the normal closure of \(E\). Such primes exist
by Chebotarev. Take hyperspecial level off \(T\), including
at \(\ell\). The condition on a good subgroup in loc.\ cit.\
can be met by taking the first principal congruence subgroup
at one prime over \(p\), since this subgroup is pro-\(p\).
Only the level off \(T\) occurs in the conclusion of the
lemma. In particular this argument applies also for \(p=2\).

Let \(\sigma\) be the resulting automorphic representation.
Its base change given by \cite[Theorem~2.2]{Gue11} agrees
with \(\pi_0\) outside \(T\), hence equals \(\pi_0\) by
strong multiplicity one. Thus \(\sigma\) has the prescribed
components also at the split primes in \(T\). Since \(\pi_0\)
has weight zero, \(\sigma_\infty\) has the infinitesimal
character of the trivial representation and hence is trivial
by compactness.

At \(v\in R\) the Weil representation is trivial on inertia
by the preparation of \(W_0\) and local-global compatibility.
In the segment description of the local correspondence
\cite[\S\S3.4--3.5]{Sho18}, every irreducible Weil constituent
is therefore an unramified character, since it factors through
the cyclic quotient by inertia. Thus the cuspidal support consists
of unramified characters, even when monodromy is nonzero.
By \cite[Theorems~2.5 and~2.9(a)]{BZ77} the local factor embeds
in a principal series induced from such characters.

Here is a direct check that it has an Iwahori-fixed vector.
Choose a function \(f\) in the image with \(f(1)\ne0\), after
a right translation. The upper Iwahori \(I\) is the inverse
image of the upper triangular subgroup under reduction of
the standard maximal compact subgroup modulo the maximal ideal. We have
\(I=(I\cap B)(I\cap N^-)\), where \(B\) is the upper triangular
Borel and \(N^-\) is lower unitriangular. For a uniformizer \(\varpi\)
put \(t=\operatorname{diag}(\varpi^{N-1},\ldots,\varpi,1)\).
For \(a\) large, \(t^{-a}(I\cap N^-)t^a\) fixes \(f\) on
the right. Hence \(f(kt^a)=f(t^a)\ne0\) for \(k\in I\),
by the unramified transformation law. Averaging the translate
by \(t^a\) over \(I\) gives the assertion.

At \(p\) the components are unramified twists of Steinberg.
We may take hyperspecial level elsewhere. The twist \(\xi\)
will enter the Galois coordinates only.

\subsection{Finite-level Galois representations}\label{subsec:classical}

Let \(Q\) be one of the auxiliary sets, or empty. At split
primes outside \(T\cup Q\) and all inert primes take hyperspecial
level. We allow the subgroups specified below at primes in
\(T\cup Q\). We use the commutative algebra generated by Hecke
operators at the split primes outside \(T\cup Q\), with both
choices of prime of \(E\). At a split prime \(w\) fix a
uniformizer \(\varpi_w\) of \(\OO_w=\OO_{E_w}\).
For \(w\) away from \(T\cup Q\) let \(T_{w,j}\)
be the spherical operator for \(j\) uniformizers on the diagonal
and \(N-j\) ones. For a matrix \(D\) with eigenvalues \(d_i\),
we call \(e_j(d_1,\ldots,d_N)\) its \(j\)-th elementary
coefficient, where \(\prod_i(1+d_i X)=\sum_j e_j X^j\).
The \(j\)-th elementary coefficient for
\emph{geometric} Frobenius \(\phi_w^{\rm geom}\), after our
twist, is
\begin{equation}\label{eq:good}
       \xi(\phi_w^{\rm geom})^j q_w^{j(j-1)/2}T_{w,j}
                    \qquad(1\le j\le N).
\end{equation}
We spell out the Satake normalization, cf.\
\cite[Proposition 6.6]{Tho12}. In a normalized unramified principal
series induced from the characters \(\psi_i\), write \(\psi_i(\varpi_w)\) for the inducing values. The cosets
in the sum for \(T_{w,j}\) correspond to lattices containing
\(\varpi_w\OO_w^N\) of residual codimension \(j\). In upper triangular
column echelon form, let \(J\) be the set of positions of the
\(j\) uniformizers. There are \(q_w^{b_J}\) choices of the
other entries, with \(b_J=\#\{i<k:i\in J,\ k\notin J\}\).
The square root of the modulus contributes
\(q_w^{-(b_J-b'_J)/2}\), where \(b'_J=j(N-j)-b_J\).
The product of these two factors is \(q_w^{j(N-j)/2}\),
independent of \(J\). Thus evaluation at the identity gives
\[
   (T_{w,j}f)(1)=q_w^{j(N-j)/2}
     e_j\bigl(\psi_1(\varpi_w),\ldots,\psi_N(\varpi_w)\bigr) f(1)
\]
on the hyperspecial fixed line. Evaluation there is injective
by Iwasawa decomposition. Averaging over the hyperspecial
subgroup is exact in characteristic zero, so the scalar passes
to every spherical subquotient. The Galois normalization
multiplies each parameter by \(q_w^{(N-1)/2}\). The ratio in
degree \(j\) is precisely the integral power in \eqref{eq:good}.
Here and in \S\ref{sec:operators} we use \(w\) also for the
prime at a given finite level with label \(w\).
We localize at the simultaneous residual values of \eqref{eq:good} for \(\Wbar\), using the idempotent
of the finite Hecke algebra over \(\OO\), with the zero summand
understood if the system is absent. The initial representation
shows that the localization is nonzero at the initial level.
Chebotarev for \(E\) can be applied using split primes outside
any further finite set. The primes of \(E\) of higher relative
residue degree over \(F\) have density zero.

\begin{proposition}\label{prop:classical}
Every characteristic-zero eigensystem in this localization has
a continuous semisimple representation \(r^\natural\) of \(G_E\)
with the following properties.
\begin{enumerate}
\item \(r=r^\natural\xi\) has the good coefficients
\eqref{eq:good} and residual semisimplification \(\Wbar|_{G_E}\).
It is unramified away from the primes over \(T\cup Q\), and
\begin{equation}\label{eq:tracedual}
          \tr r(cgc^{-1})=\eta(g)\tr r(g^{-1})\qquad (g\in G_E).
\end{equation}
\item At every split prime the semisimple Weil parameter of
\(r^\natural\) is the parameter of the chosen split representation
twisted by \(|\det|^{(1-N)/2}\) in the local Langlands
correspondence. At \(p\) it is de Rham with labelled weights
\(0,\ldots,N-1\) and has this compatibility for the semisimplified
Weil representation underlying its Weil--Deligne representation.
\end{enumerate}
\end{proposition}

\begin{proof}
\firststep{The cuspidal constituents}
In characteristic zero use the automorphic decomposition
of the space of functions. The spherical algebra acts by
scalars on each contributing representation. By strong base
change the representation has a cohomological isobaric sum
of conjugate self-dual discrete representations \(\Pi_i\)
of ranks \(n_i\) over \(E\). We use the construction in
\cite[Theorems 2.2--2.3 and p.~1042]{Gue11}. We recall the
normalization to address the possible different parities
of the \(n_i\) and to specify the input at \(2\). These are
statements about the complex automorphic representations and
their characteristic-zero realizations.

Write \(n_i=a_i b_i\) and
\[
 \Pi_i=\mathop{\boxplus}_{j=0}^{b_i-1}
                  \tau_i|\cdot|^{j-(b_i-1)/2}
\]
by the discrete spectrum classification \cite[pp.~605--606]{MW89},
with \(\tau_i\) cuspidal on \(\GL_{a_i}(\A_E)\).
Here \(\boxplus\) denotes isobaric sum and
\(|\cdot|^s\) on a general linear group means \(|\det|_E^s\).
The centred cuspidal parameter of a
discrete representation is unique. For \(\Pi_i^c\) it is
\(\tau_i^c\), and for \(\Pi_i^\vee\) it is \(\tau_i^\vee\),
since negating the shifts reverses their order. Thus
\(\tau_i^c\simeq\tau_i^\vee\). Put
\(d_i=(a_i-N-b_i+1)/2\). Use a character \(\psi_i\) with
\(\psi_i^c=\psi_i^{-1}\) as in \cite[p.~1042]{Gue11}. Take
it trivial for integral \(d_i\) and of infinite types
\((z/|z|)^{\pm1}\) otherwise. In the latter case we choose it
unramified at any prescribed finite set of finite primes.
These choices make \(\tau_i\psi_i\) regular algebraic and
\(\psi_i^{-1}|\cdot|^{d_i}\) algebraic. Indeed the exponents
at any infinite embedding before separating the cuspidal
terms are distinct and in \((N-1)/2+\Z\). Removing the first
shift \(-(b_i-1)/2\) and adding the infinity type of
\(\psi_i\) puts the exponents in \((a_i-1)/2+\Z\) and
preserves distinctness.

\proofstep{2}{The auxiliary Hecke characters}
We give the character construction, including the freedom
to avoid a finite set of primes. Write \(\omega_{E/F}\) for
the quadratic character of \(F\) and let \(c\) act by complex
conjugation on \(E\). Choose a rational prime \(\ell\)
outside the given residue characteristics, larger than the
number of roots of unity in \(E\). Let \(U\) be the group of
finite integral idelic units of \(E\) congruent to one modulo
\(\ell\OO_E\) at all primes over \(\ell\). For the required
product \(\lambda\) of the angular characters
\((z/|z|)^{\pm1}\), prescribe on
\(E^\times\A_F^\times E_\infty^\times U\) the character
\[
                x\,y\,z\,u\longmapsto\omega_{E/F}(y)\lambda(z).
\]
Indeed, if \(xyzu=1\), then \(x/x^c\) is a global unit of
absolute value one at every embedding. It is a root of
unity and is congruent to one at the primes over \(\ell\).
Thus \(x\in F^\times\). Absorb it into \(y\). The finite
part of \(y\) now consists of units, on which \(\omega_{E/F}\)
is trivial, and at infinity \(\lambda\) restricts to the
product of the signs. This proves well-definedness.
The character is continuous on this open subgroup since its
restriction to \(E_\infty^\times U\) is continuous. Extend
it to a unitary character of \(\A_E^\times\) by divisibility
of the circle group. It is trivial on \(E^\times\), and
its value at \(t t^c\) is
\(\omega_{E/F}(N_{E/F}t)=1\) by reciprocity.

\proofstep{3}{The Galois representation}
Define
\begin{equation}\label{eq:ranktwist}
 B_i=r_p(\tau_i\psi_i)\otimes r_p(\psi_i^{-1}|\cdot|^{d_i}),
 \qquad
 r^\natural=\bigoplus_i\bigoplus_{j=0}^{b_i-1} B_i\eps^j .
\end{equation}
Here \(B_i\) denotes a representation only in this calculation.
The shift \(d_i\) includes both parity corrections in the
construction of \cite{Gue11}, since
\[
 a_i-n_i+\frac{(a_i-1)(b_i-1)}2+\frac{n_i-N}2=d_i .
\]
We keep every term of each string, including \(b_i>1\).
For the cuspidal terms use \cite[Theorem 2.1.1]{BLGGT14},
and in rank one use class field theory. We have
\[
                  (1-a_i)/2+d_i=(1-N)/2-(b_i-1)/2 .
\]
Thus each shift gives the normalization for rank \(N\).
In particular at the good primes these representations have
precisely the desired polynomials after twisting by \(\xi\).
They determine the semisimple representation by Chebotarev,
independently of the auxiliary correcting characters. We may
therefore choose the characters avoiding any given finite set
when checking local assertions.

The infinitesimal character of the full sum gives the labelled
weights by \cite[Theorem 2.1.1(3)]{BLGGT14} and the same shifts
at infinity. They are \(0,\ldots,N-1\) at each embedding with
our convention \(\HT(\eps)=-1\), as in the computation of
\cite[Theorem 2.3]{Gue11} after translating weight conventions.
For \(a_i\ge2\) put \(\Pi=\tau_i\psi_i\). This is a regular
algebraic, conjugate self-dual cuspidal representation over the
CM field \(E\). Away from \(p\) apply
\cite[Theorem~2.1.1(2)]{BLGGT14}. At \(w\mid p\) use the first
assertion of \cite[Theorem~A]{BLGGTlocal}, which identifies
the semisimplification of the Weil representation with that of
\(\operatorname{rec}(\Pi_w\otimes|\det|^{(1-a_i)/2})\).
This assertion requires neither Shin-regularity nor an Iwahori
fixed vector. Both results allow \(p=2\).

\proofstep{4}{The rank-one normalization}
We check the rank-one normalization for both factors in
\eqref{eq:ranktwist}. Write \(\iota:\C\simeq\ol{\Q}_p\) for
our identification. Let \(\chi\) be an algebraic Hecke character
with infinity type \(\prod_\tau \tau^{-h_\tau}\).
For \(w\mid p\) put \(M=E_w\). By
\cite[Appendix A.2, p.~600]{BLGGT14}, for \(x\in M^\times\)
we have
\[
 r_p(\chi)(\Art_M x)=
 \iota(\chi_w(x))\prod_{\sigma:M\hookrightarrow\ol{\Q}_p}
 \sigma(x)^{-h_{\iota^{-1}\sigma|_E}} .
\]
Fix a uniformizer \(\pi\) of \(M\) and let \(v(\pi)=1\).
The inverse Lubin--Tate character for \(\pi\), composed with
\(\sigma\), takes \(\Art_M x\) to
\(\sigma(\pi)^{v(x)}/\sigma(x)\) by
\cite[\S2, (14)--(15)]{LT65} with geometric reciprocity.
Its only nonzero weight is \(1\) at \(\sigma\), and its
crystalline Frobenius raised to the residue degree acts by
\(\sigma(\pi)\). Indeed, the filtered module of
\cite[Lemmas A.2 and A.4, Definition A.5 and Proposition A.14]{AM25}
uses the contravariant functor. Its first filtration step is
the line on which the two actions of \(M\) agree, and the
indicated Frobenius power acts by \(\pi\).
Divide \(r_p(\chi)|_{G_M}\) by the product of these lines to
the powers \(h_{\iota^{-1}\sigma|_E}\). The quotient has finite
inertia and its Weil character is its restriction to the Weil
group. Multiplying back the crystalline Frobenius factors gives
\(\iota\chi_w\) under reciprocity. This proves the asserted
compatibility also when \(a_i=1\).

\proofstep{5}{Local compatibility at split primes}
We record the local meaning of the isobaric sum. At a finite
prime \(w\) of \(E\), put
\(\rho_{ij}=\tau_{i,w}|\det|^{j-(b_i-1)/2}\).
Each \(\rho_{ij}\) is generic by the Whittaker expansion of
cuspidal forms on the general linear group \cite{Sha74}.
Indeed, a nonzero global Whittaker functional gives a local
one by fixing the other factors, and the determinant twist is
trivial on the upper unitriangular group. By
\cite[Corollary~9.11]{Zel80}, each \(\rho_{ij}\) is a full
normalized induction of essentially square-integrable factors.
Reordering those factors preserves its class in the Grothendieck
group \cite[Theorem~1.9]{Zel80}. Hence the Langlands quotient
in standard order is \(\rho_{ij}\) itself. Its parameter is the
direct sum of the parameters of the factors
\cite[\S6.3]{BC09}. Now collect the factors for all \(i,j\).
Applying the same quotient formula and induction in stages
shows that the local isobaric sum occurs as a subquotient of
normalized induction from the \(\rho_{ij}\) in any order.
This calculation retains monodromy and multiplicities.

At a split prime the semisimplified Weil parameter is additive
on the supercuspidal support and commutes with character twists
\cite[Theorem~1.2(b)--(d), \S14]{SchLL13}. Thus a discrete
string contributes the sum of its cuspidal terms with their
indicated twists. Where \(\psi_i\) is unramified, twisting by
it multiplies geometric Frobenius by \(\psi_{i,w}(\varpi_w)\)
and leaves inertia unchanged. For a sum of characters the
same ordering must be used for Frobenius and inertia, since
the comparison is an isomorphism of Weil representations. At the inert primes the base
change is spherical. Indeed in the inducing representation for
the local sum, hyperspecial invariants are exact in characteristic
zero and, by Iwasawa decomposition, a nonzero such invariant
requires a hyperspecial invariant in each cuspidal term. This
gives unramifiedness there.

\proofstep{6}{Conjugate duality and integral traces}
We check conjugate duality before passing to traces. For
\(\tau_i\psi_i\) take the polarizing character
\(\omega_{E/F}^{a_i}\) of \(F\). Its pullback by the norm is
trivial and its value at \(-1\) at each real prime is
\((-1)^{a_i}\), as required in \cite[pp.~535--536]{BLGGT14}.
Theorem~2.1.1(1) of \cite{BLGGT14} gives a totally odd
polarization of the entire semisimple realization, with
multiplier restricting to \(\eps^{1-a_i}\) on \(G_E\).
In particular the pairing at \(c\) is symmetric, without
an irreducibility assumption on the realization. This is the
form of the sign result of \cite[Theorem~1.2]{BC11} that we
use. In rank one the assertion follows directly from
reciprocity. The character in \eqref{eq:ranktwist} changes the
multiplier by \(\eps^{2d_i}\). Thus there is a symmetric
invertible matrix \(P_i\) with
\[
 B_i(cgc^{-1}) =
 P_i\bigl(\eps(g)^{1-N-(b_i-1)}\,{}^tB_i(g^{-1})\bigr)P_i^{-1}.
\]
On the \(i\)-th string put \(P_i\) in each block on the
antidiagonal and zero elsewhere. This matrix is symmetric.
It exchanges the terms \(j\) and \(b_i-1-j\), and the identity
\[
 j+1-N-(b_i-1)=1-N-(b_i-1-j)
\]
shows that its multiplier on the entire string is \(\eps^{1-N}\).
Take the direct sum of these matrices and twist by \(\xi\).
Taking the trace gives \eqref{eq:tracedual}. This argument
requires no compatible choice of polarized lattices for the
different eigensystems.

Take a stable lattice over a finite coefficient extension.
The residual semisimplification follows by Chebotarev and
Brauer--Nesbitt applied to all coefficients in \eqref{eq:good},
since \(\Wbar|_{G_E}\) is semisimple by \S\ref{sec:reduction}
and the avoidance in Lemma~\ref{lem:fields}.
\end{proof}

On the kernel of \(\Delta\) in \S\ref{subsec:markedgroups} the
residual action on any such lattice is trivial on the successive
quotients of a composition series. Its image is a \(p\)-group,
and the integral image on that kernel is pro-\(p\). Thus every
one of the representations \(r\) on the CM side factors through
\(\Pi_{T\cup Q}\). The kernel removed in defining the relative
quotient is characteristic in the kernel of \(\Delta\), so this
assertion only needs the representation of the subgroup over \(E\).

Fix a finite level and \(g\in G_E\). For each \(j\), the
\(j\)-th elementary coefficients of \(r(g)\) on the finitely
many characteristic-zero eigensystems define a tuple of scalars.
This tuple belongs to the localized integral spherical algebra.
Indeed, choose stable lattices over a common finite extension of
coefficients. For any prescribed precision, apply Chebotarev to
the finite quotient cut out by the reductions of all these
lattices at that precision. One split prime outside any fixed
finite set then realizes the whole tuple modulo the prescribed
power of the uniformizer, by \eqref{eq:good}. The image of the
integral algebra is closed, since it is finite over \(\OO\).
Applying the argument to two levels at once proves compatibility
under change of level. It also shows that omitting finitely many
additional good primes leaves the localization unchanged.

\subsection{The ordinary tower}\label{subsec:ordinarytower}

At \(v\mid p\) fix a uniformizer \(\varpi_v\), let \(\mu_v\)
be the torsion in \(\OO_{F_v}^\times\), and, for \(b\ge c\ge1\),
use the subgroup \(U_v(b,c)\) of \(\GL_N(\OO_{F_v})\) upper
triangular modulo \(\varpi_v^b\) with diagonal entries in
\(\mu_v(1+\varpi_v^c\OO_{F_v})\). At \(c=1\) the diagonal is
unrestricted. The diagonal unit quotient at depth \(c\) is
\[
 \Delta_c=\prod_{v\mid p}
   \bigl(\OO_{F_v}^{\times}/\mu_v(1+\varpi_v^c\OO_{F_v})\bigr)^N .
\]
One can let \(c\) tend to infinity simultaneously at all the
primes. At \(v\in R\) take the upper Iwahori with diagonal
quotient the product of \(N\) cyclic quotients of order \(p^h\)
of the residue field units. Let their product over \(R\)
be \(\Delta_R\). At \(w\in Q\) use analogous quotients of
order \(p^{a_w}\) in each coordinate, requiring
\begin{equation}\label{eq:torsiondepth}
                        p^{a_w+u_0}\mid q_w-1 .
\end{equation}
Write \(\Delta_Q\) for their product. To retain a diagonal
quotient we take its kernel as level. We shall also use
hyperspecial level at \(Q\). At the old primes the two
specializations of \(\OO[\Delta_R]\) are the trivial character
and the product \(\chi\) of the ordered characters in
\eqref{eq:oldtype}, with our convention for the right action.

For \(1\le j\le N\) and \(t_j=\diag(\varpi_v1_j,1_{N-j})\) at \(v\mid p\), put
\[
                      U_{v,j}=[U t_j U].
\]
These operators are unscaled. Call a diagonal element positive
if its valuations are weakly decreasing, strictly positive
if strictly decreasing. Let \(N^+\) denote the upper
unitriangular group over the local integers. For a positive
\(t'\), right coset representatives are \(u t'\) with \(u\)
running through representatives of
\(N^+/t'N^+(t')^{-1}\). Indeed use the decomposition of the
level into upper unipotent, diagonal and lower unipotent factors.
The index is multiplicative on positive elements, and the
representatives give multiplication of their Hecke operators.
In particular the operators commute with one another and with
the diagonal units. Define the ordinary part as the simultaneous
invertible summand for all \(U_{v,j}\). Its projector is the
limit of factorial powers of their product, as seen first over
each finite coefficient ring.

For fixed \(c\), the ordinary part is independent of \(b\ge c\).
In fact the operator of a strictly positive element maps the
space at depth \(b+1\) into the space at depth \(b\). With
\(K=U_v(b,c)\) and \(K'=U_v(b+1,c)\), the intersection
\(K\cap t'K'(t')^{-1}\) contains the lower factor of \(K\)
and its diagonal factor. Its upper factor is
\(t'N^+(t')^{-1}\). Thus \(Kt'K'\) has the same representatives
as \(K't'K'\). The sum defining the operator at the deeper
level is left \(K\)-invariant. Its restriction to the shallower
level is the operator there. Invertibility on the ordinary
summand gives the assertion.

\begin{lemma}\label{lem:stabilizer}
For fixed \(c\) and sufficiently large lower triangular depth
\(b\), the product \(\Delta_c\times\Delta_R\times\Delta_Q\)
acts freely on the double coset set for the level retaining
these quotients. At the same depths, summation from Iwahori
level at all primes of \(Q\) to hyperspecial level there is
surjective on integral functions, with any of the indicated
levels away from \(Q\). Pullback is a split injection on
\(\OO\)-modules.
\end{lemma}

\begin{proof}
\firststep{The stabilizer at the coarser level}
For a coarser level \(K\) a point represented by \(g\)
has finite stabilizer \(\mathcal S=G(F)\cap gKg^{-1}\).
At a prime above \(p\) we can use \(g_v\) to put this group
in matrices upper triangular modulo \(\varpi_v^b\). Each
commutator is upper unitriangular modulo this power. If
\(\beta\) is one of its eigenvalues then
\[
                 v_p(\beta-1)\ge b/(N e_v),
\]
with \(e_v\) the absolute ramification index. This follows by
evaluating the characteristic polynomial at \(\beta\) and
using its congruence to \((X-1)^N\). A root of unity other
than one has \(v_p(\beta-1)\le 1/(p-1)\). Hence for large \(b\)
every commutator is semisimple of finite order with all
eigenvalues one. The stabilizer is abelian.

\proofstep{2}{A uniform bound on the stabilizer}
Reduction modulo \(p^2\) at one prime above \(p\) is injective
on \(\mathcal S\). Indeed the kernel in the integral matrix
group is torsion free, by the convergent logarithm and
exponential on \(p^2\Mat_N(\OO_{F_v})\), also when \(p=2\).
Thus \(\#\mathcal S\le u_0\) by Lemma~\ref{lem:fields}(iii).
Every \(p\)-element is killed by \(p^{u_0}\). Its diagonal
entries \(x\) at \(v\mid p\) satisfy
\(x^{p^{u_0}}\equiv1\bmod \varpi_v^b\).
By compactness, for large \(b\) all such \(x\) belong to
\(\mu_v(1+\varpi_v^c\OO_{F_v})\). Indeed the intersection of the
decreasing closed sets given by these congruences consists
of roots of unity. At the old and
auxiliary Iwahori primes the residual diagonal entries are
roots of order dividing \(p^{u_0}\). The cyclic residue field
unit groups and \eqref{eq:torsiondepth}, together with
Lemma~\ref{lem:fields}(iii), show that all their images in
the chosen diagonal quotients are trivial. The prime-to-\(p\)
parts have trivial image as well. Thus the coarser point
stabilizers have trivial image in the entire diagonal quotient.
This proves freeness, uniformly in the double cosets.

\proofstep{3}{The hyperspecial level}
For the second assertion use the stabilizer at hyperspecial
level at \(Q\). Its Sylow \(p\)-subgroup is abelian. At
each \(w\in Q\) its reduction is simultaneously diagonalizable
over the residue field, since the residue characteristic is
different from \(p\) and all the requisite roots of unity
are present. It fixes a point of the product of residual flag
varieties. The orbit of that point under the stabilizer has
size prime to \(p\). Summation to the coarser level is summation
over the product of flag sets on functions constant on
stabilizer orbits. The characteristic function of this orbit
divided by its size gives the value one at the specified
coarser point. This proves surjectivity. Pullback is split
by selecting one point above each coarser point.
\end{proof}

\begin{proposition}\label{prop:control}
The localized ordinary module at each finite diagonal level is
finite free over
\(\OO[\Delta_c\times\Delta_R\times\Delta_Q]\). Its coinvariants
for any of the changes of diagonal level give the corresponding
ordinary module, by summation. The inverse limit in \(c\) is
finite free over \(\Lambda[\Delta_R\times\Delta_Q]\) with
these finite-level specializations. The same assertions hold
with hyperspecial level at \(Q\), omitting \(\Delta_Q\).
Summation and pullback in Lemma~\ref{lem:stabilizer} remain
surjective and injective, respectively, on the localized ordinary
parts, and the pullback image is a direct summand over the
retained diagonal group ring away from \(Q\).
\end{proposition}

\begin{proof}
Choose a common sufficiently large \(b\) when comparing two
levels. By freeness of the action, the module of all functions
is a direct sum of regular modules. Summation induces the
coinvariant identification and the norm identifies coinvariants
with invariants. The operators away from the changing levels
commute with the maps. At \(p\) the coset formula for a positive
element gives the same compatibility by summing over the
diagonal deck group, which normalizes \(N^+\) and the subgroup
\(t'N^+(t')^{-1}\). The ordinary and localization idempotents
therefore preserve the identifications. The diagonal quotients are finite abelian \(p\)-groups,
so their group rings over \(\OO\) are local. The summand cut
out by the two idempotents is finite projective and hence free.
Independence of \(b\) gives the assertion at each level. To pass
to the limit, lift a basis along the successive coinvariant maps.
The ranks agree by the coinvariant identification, so the lifts
are bases by Nakayama's lemma. Taking inverse limits of these
compatible isomorphisms gives the asserted freeness.

For the last assertion take the maps for the Iwahori and
hyperspecial levels at \(Q\) before applying the idempotents.
The maps commute with these idempotents, so summation remains
surjective. Pullback is injective even after reduction modulo
the maximal ideal of the other diagonal group ring. In fact
coinvariants for those other diagonal quotients are calculated
by summation on free orbits, which commutes with pullback at
\(Q\). After taking these coinvariants pullback is still
pullback of functions, including over the residue field.
In bases of the two free modules the matrix of pullback
therefore has a maximal minor of full column rank which is a
unit. Projection onto these rows gives a left inverse after
inverting that square submatrix.
\end{proof}

We may also compute this limit using the quotients by
\(p^r\)-th powers in each \(\OO_{F_v}^{\times}/\mu_v\).
Indeed these subgroups and the images of \(1+\varpi_v^c\OO_{F_v}\)
are cofinal neighbourhood bases of the identity in a finite
free \(\Z_p\)-module. For fixed \(r\) choose \(c\) so that the
latter subgroup is contained in the former at every \(v\mid p\)
and take coinvariants as above. In the unit bases of
\S\ref{sec:local} each resulting diagonal quotient is a product
of copies of \(\Z/p^r\Z\), one for each basis vector.

\subsection{The order of the characters}\label{subsec:order}

We determine the ordinary condition on the Galois side.
Fix a characteristic-zero local factor at \(v\mid p\) contributing
to the ordinary part. Let \(\vartheta_i\) be its ordered
eigencharacters for the right diagonal unit action on an ordinary
simultaneous eigenvector, and take the same vector to be an
eigenvector for the \(U_{v,j}\). A common eigenvector exists
over an algebraic closure on each nonzero generalized eigenspace.
The spherical algebra and the finite diagonal unit group act
semisimply in characteristic zero. For a fixed simultaneous
character of these two algebras it suffices to choose one such
eigenvector for the \(U_{v,j}\), since the former character
determines both the Galois representation and the ordered unit
characters.
Write \(q=q_v\). For the upper Borel \(B\) with unipotent
radical \(N_B\), we use the normalized Jacquet module
\(V_{N_B}\otimes\delta_B^{-1/2}\). Here \(V_{N_B}\) is the
quotient by the span of \(nv-v\) for \(n\in N_B\), \(v\in V\),
and the modulus on the diagonal torus is
\(\delta_B(\diag(a_1,\ldots,a_N))=\prod_{i<j}|a_i/a_j|_v\).

The vector has nonzero image in this Jacquet module. Indeed the
kernel of unipotent coinvariants is killed, vector by vector,
by averaging over sufficiently large compact open subgroups
of the upper unipotent group. This follows by expressing a
kernel vector as a finite sum of differences. For strictly
positive \(t'\), the groups \((t')^{-a}N^+(t')^a\) exhaust
the unipotent group. Their sums on a level vector, followed
by the action of \((t')^a\), are the operators of \((t')^a\)
up to nonzero factors. These operators are invertible on the
ordinary summand.

Let \(\psi_1,\ldots,\psi_N\) be the ordered torus characters
on the Jacquet image, and put
\(\alpha_i=q^{(N-1)/2}\psi_i(\varpi_v)\), with the square root
transported by our complex identification. Passing to the
Jacquet module in the coset formula gives
\begin{equation}\label{eq:ordU}
 \begin{split}
    \vartheta_i &=\psi_i|_{\OO_{F_v}^\times},\\
    U_{v,j}&= q^{j(N-j)/2}\prod_{i=1}^j\psi_i(\varpi_v)
             =q^{-j(j-1)/2}\prod_{i=1}^j\alpha_i .
 \end{split}
\end{equation}
Here \(U_{v,j}\) in the equation denotes the eigenvalue.
The number of cosets is \(q^{j(N-j)}\), and passage to the
normalized Jacquet module contributes \(q^{-j(N-j)/2}\).
The positive diagonal elements and diagonal units generate
the torus as a group. Thus the displayed eigenvalues indeed
give an ordered torus character.

We recall why any irreducible smooth representation \(V\) with
nonzero upper Jacquet module \(J\) embeds in a principal series.
By Iwasawa decomposition, the images of the translates of one
nonzero vector by the maximal compact subgroup generate \(J\)
over the Laurent algebra of the diagonal uniformizer powers.
This orbit is finite by smoothness. Take a maximal ideal
\(\mathfrak a\) in the support of \(J\). By Nakayama's lemma
and the Nullstellensatz, \(J/\mathfrak a J\) is nonzero and
finite dimensional over the coefficient field. The entire torus
acts on this quotient. A common eigenvector in its dual gives a
smooth character quotient \(\lambda\) of the normalized Jacquet
module. Writing \(l\) for the resulting functional on \(V\),
we obtain the embedding into normalized induction from
\(\lambda\) by \(v\mapsto[g\mapsto l(gv)]\), using irreducibility.

Apply this to our local factor. The embedding remains injective
on Jacquet modules by exactness \cite[Proposition~2.3(a)]{BZ77}.
In the filtration of the target given by the geometric lemma
\cite[2.12]{BZ77}, take the first term containing our nonzero
Jacquet vector. Its image in the corresponding quotient is
nonzero, so a single permutation gives all the characters
\(\psi_i\), including their values on units. Thus, by the
description of cuspidal support \cite{Zel80}, the Frobenius
values \(\alpha_i\) in Proposition~\ref{prop:classical} occur
with the matching inertia characters \(\vartheta_i\).

\begin{lemma}\label{lem:order}
On the ordinary summand, \(r=r^\natural\xi\) has a local
stable flag with ordered characters on inertia
\begin{equation}\label{eq:ordered}
        \lambda_{v,i}=(\vartheta_i\circ\Art_{F_v}^{-1})\,
                               \eps^{1-i}\xi|_{I_v}.
\end{equation}
The initial representation of \S\ref{subsec:descent} contributes
to the ordinary summand with all \(\vartheta_i=1\).
\end{lemma}

\begin{proof}
\firststep{The Frobenius eigenvalues}
The unit conditions in \eqref{eq:ordU} give
\(v_p(\alpha_i)=(i-1)v_p(q)\). These slopes are distinct.
Put \(K=F_v\), \(d=[K:\Q_p]\) and \(q=p^f\).
Choose a finite Galois extension \(L/K\) giving semistability
and killing the Weil inertia action. Enlarge the coefficient
field \(C\) to a finite Galois extension of \(\Q_p\) containing
all conjugates of \(L\) and over which the Weil eigenbasis and
the labelled filtrations are defined. Put \(c=[C:\Q_p]\).

Let \(\Phi\) be geometric Frobenius on the Weil module. Its
eigenvalues \(\alpha_i\) have distinct valuations. The sum \(U_j\)
of the first \(j\) eigenlines is stable under inertia. Indeed
a positive power of \(\Phi\) centralizes the finite inertia image
and still has distinct eigenvalues. Thus inertia preserves each
eigenline, and its character there is read off from the Weil
semisimplification. If \(\Phi v=\alpha_i v\), the relation
\(N_{\rm mon}\Phi=q\Phi N_{\rm mon}\) gives
\(\Phi N_{\rm mon}v=(\alpha_i/q)N_{\rm mon}v\).
Thus the image is either zero or an eigenvector of eigenvalue
\(\alpha_i/q\). The latter has strictly smaller
slope. Hence \(N_{\rm mon}\) preserves each \(U_j\).
Let \(L_0\) be the maximal unramified subfield of \(L\) and
\(V\) the space of \(r^\natural|_{G_K}\). The period module is
\[
 D=D_{\rm st,L}(r^\natural)=(B_{\rm st}\otimes_{\Q_p}V)^{G_L}.
\]
We use Fontaine's semistable and crystalline period rings
\(B_{\rm st}\) and \(B_{\rm cris}\), and write \(\varphi\) for
the Frobenius on \(D\) induced by that of \(B_{\rm st}\).
For \(g\in G_K\), write \(\bar g\) for the descent action of
\(g|_L\) on \(D\).
Fix an inclusion \(L\subset C\) and let \(\operatorname{pr}_0\colon D\to C^N\) be
the projection onto the corresponding \(L_0\)-factor in our
Weil eigenbasis. Let \(w\) be the chosen
geometric Frobenius and \(k\) the order of its restriction to
\(C\). On \(L_0\), \(w\) acts by the inverse of the \(f\)-th
power of arithmetic Frobenius. Hence \(T_0=\varphi^{fk}\) is
\(L_0\)-linear. The formula for the Weil action preceding
\cite[Proposition~4.1]{BS07} gives
\[
 \operatorname{pr}_0(\bar w\varphi^f z)=\Phi\operatorname{pr}_0(z),
 \qquad \operatorname{pr}_0(T_0z)=\Phi^k\operatorname{pr}_0(z),
\]
since descent commutes with \(\varphi\) and \(\bar w^k=1\).
The operator \(\varphi\) identifies successive \(L_0\)-factors.

\proofstep{2}{A filtration of the period module}
Let \(P_j\in\Q_p[X]\) be the product of the distinct minimal
polynomials of \(\alpha_1^k,\ldots,\alpha_j^k\) over \(\Q_p\)
and put \(D_j=\ker P_j(T_0)\). Every conjugate of \(\alpha_i^k\)
has valuation \(kf(i-1)\). Hence on the chosen factor this
kernel is precisely \(U_j\). It is stable under \(\varphi\),
the coefficient action and descent, since these commute with
\(T_0\) and the polynomial is rational over \(\Q_p\). It is
stable under monodromy as well, by the relation above on each
factor. Give \(D_j\) the induced filtration.

We give the scalar decomposition used to compute both degrees.
For each \(\sigma:K\hookrightarrow C\) choose
\(g_\sigma\in\Gal(C/\Q_p)\) extending \(\sigma\).
On \(L_0\) it acts by a nonnegative power \(m_\sigma\) of
arithmetic Frobenius. On \(D_L=L\otimes_{L_0}D\) put
\[
 \operatorname{pr}_\sigma(x\otimes z)
    =g_\sigma(x)\operatorname{pr}_0(\varphi^{m_\sigma}z).
\]
Semilinearity makes this well defined. For \(h\in\Gal(C/K)\)
let \(\bar h\) act by descent on \(D_L\). The maps
\[
 y\longmapsto (g_\sigma h)^{-1}\bigl(\operatorname{pr}_\sigma(\bar h y)\bigr)
\]
are \(L\)-linear for the fixed inclusion, and the coefficient
field acts on their targets through the distinct embeddings
\((g_\sigma h)^{-1}\). Together they identify
\(C\otimes_L D_L\) with the product of the \(c\) copies of \(C^N\).
Indeed, each projection is onto and the coefficient action
separates the factors. Interpolating in a primitive element of
\(C/\Q_p\) isolates each projection, and dimensions agree.
The same interpolation applies to every filtration step.
Since descent preserves the filtration, all factors over a
given \(\sigma\) have the same jumps on \(D_j\).

Under this decomposition \(T_0|_{D_j}\) has the \(c\) conjugates
of \(\Phi^k|_{U_j}\) as its blocks. Thus
\[
 \frac{v_p(\det_{L_0}(\varphi^{fk}|_{D_j}))}{cfk}
   =\sum_{i=1}^j\frac{v_p(\alpha_i)}{f}
   =\frac{j(j-1)}2.
\]
For \(\sigma:K\hookrightarrow C\) write \(h_\sigma\) for
the sum of the jumps on the corresponding filtered subspace.
Extension of scalars commutes with intersection. Each label
occurs \(|\Gal(C/K)|=c/d\) times, so the underlying Hodge
number divided by \(c\) is \(d^{-1}\sum_\sigma h_\sigma\).
Each \(h_\sigma\) is a sum of \(j\) distinct integers from
\(0,\ldots,N-1\) and is at least \(j(j-1)/2\). Weak
admissibility gives the opposite inequality for the average.
Consequently every \(h_\sigma\) is \(j(j-1)/2\), and the
jumps on \(D_j\) at each embedding are exactly
\(0,\ldots,j-1\).

\proofstep{3}{The ordinary flag}
Every underlying Frobenius- and monodromy-stable subspace of
\(D_j\) inherits the inequality from the ambient object,
irrespective of the coefficient and descent actions. Thus
\(D_j\) is weakly admissible and hence admissible by
\cite[Theorem~A]{CF00}. Exactness and descent give the
flag over \(K\).

Write \(\delta_i\) for the \(i\)-th quotient character before
twisting by \(\xi\). Exactness gives weight \(i-1\) at every
embedding and Weil inertia character \(\vartheta_i\) under
reciprocity. Put \(\delta=\delta_i\eps^{i-1}\). Its Weil inertia
character \(\chi\) is unchanged, since \(\eps\) is crystalline.
We spell out the restriction of scalars in the application
of Sen's theorem. Regard \(C\) as a subfield of \(\C_p\).
Since every labelled weight of \(\delta\) is zero, for each
\(\tau:C\hookrightarrow\C_p\) there is an \(x_\tau\in\C_p^\times\)
such that
\[
              \tau(\delta(g))g(x_\tau)=x_\tau
                    \qquad(g\in I_C).
\]
As \(C/\Q_p\) is Galois, \(I_C\) fixes every \(\tau(C)\).
The forms \(f_\tau(v)=\tau(v)/x_\tau\) therefore satisfy
\(f_\tau(\delta(g)v)=g(f_\tau(v))\). By independence of
embeddings they form a basis of \(\Hom_{\Q_p}(C,\C_p)\)
over \(\C_p\). Hence the dual of the underlying rational
representation is \(\C_p\)-admissible on \(I_C\).
By Sen's theorem \cite[corollary to Theorem~11]{Sen80},
in the form of \cite[\S\S3.2 and 5.1.5]{Fon94}, its image
is finite. Thus \(\delta(I_C)\) is finite, and so is
\(\delta(I_K)\) since \(I_C\) has finite index in \(I_K\).

\proofstep{4}{The action of inertia}
To identify the two inertia actions, choose a nonzero period
\(b\in C\otimes_{\Q_p}B_{\rm st}\) in the chosen \(L_0\)-factor
of the period line of \(\delta\). For \(g\in I_K\) we have
\(\delta(g)g(b)=\chi(g)b\), with \(g\) acting on the second
tensor factor. Write \(B_{\rm st}=B_{\rm cris}[u]\), where
\(u\) is the logarithm associated with a compatible system
of \(p\)-power roots of \(p\). Since \(g(u)-u\in B_{\rm cris}\)
by \cite[\S\S3.1.3--3.1.6]{Fon94II}, the leading coefficient
\(b_r\ne0\) of \(b\) satisfies the same equation.
The common kernel of \(\chi\) and \(\delta\) in \(I_K\)
is open and fixes \(b_r\). Every open subgroup of \(I_K\)
has the same invariants in \(B_{\rm cris}\) as \(I_K\).
Indeed, over the completed maximal unramified extension of
\(K\) and each of its finite extensions the residue field
is \(\overline{\mathbf F}_p\), so these invariants are
\(W(\overline{\mathbf F}_p)[1/p]\) by
\cite[Proposition~5.1.2(i) and \S5.1.5]{Fon94}.
Applying this to the coordinates of \(b_r\) in a
\(\Q_p\)-basis of \(C\) gives \(\delta|_{I_K}=\chi\). Restoring the twist by \(\xi\) gives
\eqref{eq:ordered}.

For the initial point the flag descends also in the coefficient
field. Choose an element of inertia in the common kernel of the
finite characters with cyclotomic value of infinite order. Such
an element exists because the cyclotomic image of inertia is open.
Its eigenvalues before the twist are the distinct powers
\(1,\eps^{-1},\ldots,\eps^{1-N}\) evaluated at this element.
Each step of the flag is the sum of the corresponding initial
eigenspaces, hence is defined over the original coefficient
field. A scalar twist preserves these subspaces. A stable lattice
inherits the flag by saturated intersections.

\proofstep{5}{An ordinary vector in the Steinberg representation}
It remains to exhibit the initial ordinary vector. We do
this directly with the unscaled operators. Write
\(H=\GL_N(F_v)\), let \(I\) be the upper Iwahori, and let
\(B^-\) be the lower triangular Borel. In the quotient model
\[
   \St_H=C^\infty(B^-\backslash H)\Big/
         \sum_{P\supsetneq B^-}C^\infty(P\backslash H)
\]
of the Steinberg representation \cite[Introduction]{Orl05},
take the class of \(f=\triv_{B^-N^+}\). Here the sum runs
over parabolics, including \(H\), and \(C^\infty\) denotes
locally constant functions with values in the coefficient field. The function is right
\(I\)-invariant since \(B^-N^+=B^-I\), by triangular
factorization. Its class is nonzero. Indeed the functional
\[
               h\longmapsto\sum_{\sigma\in S_N}
                  \operatorname{sgn}(\sigma)h(\dot\sigma)
\]
uses the permutation matrix
\(\dot\sigma e_i=e_{\sigma(i)}\) of \(\sigma\) in the symmetric
group \(S_N\), with sign \(\operatorname{sgn}(\sigma)\). It
vanishes on every summand in the denominator by pairing
permutations by left multiplication by a simple reflection
in the Levi of \(P\). Its value on \(f\) is one. If
\(\dot\sigma n\) is lower triangular for \(n\in N^+\), its
entry in position \((\sigma(i),i)\) is one for each \(i\).
Hence \(\sigma(i)\ge i\) for every \(i\), forcing
\(\sigma=1\).

For any positive diagonal \(t\) we have
\[
        \sum_{u\in N^+/tN^+t^{-1}} f(gut)=f(g).
\]
In fact \(gut\in B^-N^+\) implies \(g\in B^-N^+\) since
\(tN^+t^{-1}\subset N^+\). If \(g=b n\) with \(b\in B^-\)
and \(n\in N^+\), the condition is precisely
\(nu\in tN^+t^{-1}\), by \(B^-\cap N^+=1\). This selects
one coset.

In the unramified twist by \(\eta_v\circ\det\), the resulting
eigenvalue is \(\eta_v(\det t)\). It is a unit. Indeed
the central element \((\det t)1_N\) acts on the initial
form by the \(N\)-th power of this value and permutes the
finite double coset set. Taking these vectors at all
\(v\mid p\), together with a nonzero fixed vector away from
\(p\) in the descent of \S\ref{subsec:descent}, proves the
last assertion.
\end{proof}

The local cyclotomic character takes values in \(1+p\Z_p\)
for odd \(p\) and \(1+4\Z_2\) at \(2\) by the local field
choices. It is trivial on torsion units. Thus \eqref{eq:ordered}
identifies the weight algebra of the tower with
\eqref{eq:lambda} by multiplying each universal unit character
by a fixed principal-unit character. This is an isomorphism of
complete local rings preserving the augmentation in characteristic
\(p\). From now on the Galois weight coordinates always mean
\eqref{eq:ordered}. In particular the untwisted weight-zero
space at trivial diagonal units contains the form giving
\(W_0\) in these coordinates.

\begin{corollary}\label{cor:initial-column}
At the initial level the localized ordinary module contains
a nonzero \(\OO\)-valued form on which every operator
\eqref{eq:good} acts by the corresponding coefficient of
\(W_0\).
\end{corollary}

\begin{proof}
Let \(D\) be the product of the \(U_{v,j}\). By
Lemma~\ref{lem:order} there is a nonzero
\(\overline{\Q}_p\)-valued form \(f\) with the prescribed good
eigenvalues and \(Df=af\), where \(a\) is a unit. Let \(L\)
be the \(\OO[a^{-1}]\)-span of the finitely many values of
\(f\). Since \(a^{-1}\) is integral, \(L\) is finite free over
\(\OO\). Choose an \(\OO\)-linear functional
\(\ell:L\to\OO\) such that \(y=\ell\circ f\ne0\).
The operators in \eqref{eq:good} have coefficients in
\(\OO\), as do their eigenvalues by the stable lattice in
\(W_0\). Thus \(y\) has the asserted eigenvalues and belongs
to the localized summand.

For every \(n\ge1\) we have
\(D^n(\ell\circ(a^{-n}f))=y\).
Write \(e\) for the ordinary projector. Modulo any fixed
power of the maximal ideal, \(D^{n!}=e\) for all sufficiently
large \(n\), as endomorphisms of the entire space of forms.
Taking the exponent \(n!\) in the identity for \(D^n\) shows
that the reduction of \(y\) lies in the image of the idempotent
\(e\) at each precision. Thus \(ey=y\) by separatedness.
\end{proof}

\section{Polynomial inertia on integral automorphic modules}\label{sec:operators}

We replace the auxiliary diagonal characters by the polynomials
in \eqref{eq:poly}. Setting their coefficients equal to zero
must recover the module at hyperspecial level. Two points
require care. The operator identities must persist when
Frobenius eigenvalues coincide, and the order of the Weyl
group may be divisible by \(p\). We address the first point
by varying the inducing characters and the second by controlling
the image of the Weyl group sum at finite precision.

\subsection{Translations at an auxiliary prime}\label{subsec:translation}

At \(w\in Q\) write \(q=q_w\), let \(I\) denote the Iwahori,
\(K=\GL_N(\OO_w)\) the hyperspecial subgroup, and \(I'\) the kernel of
the retained diagonal quotient. Write \(\delta_i\) for the
\(i\)-th diagonal operator for the unit corresponding under
reciprocity to \(\tau_w\) in this quotient. We choose
\(\tau_w\) so that this is a generator. Assume for the
moment that the quotient has exponent \(p^a\) and
\(p^{a+u_0}\mid q-1\), so in particular \(-1\) has trivial
image. On the integral \(I'\)-level define commuting operators
\(\mathcal X_i\) by
\begin{equation}\label{eq:translation}
       \prod_{i=1}^j\mathcal X_i
               =q^{j(j-1)/2}[I't_jI'],\qquad
       X_i=\xi(\phi_w)\mathcal X_i^{-1}.
\end{equation}
Here \(t_j=\diag(\varpi_w1_j,1_{N-j})\), \(1\le j\le N\).
When several primes occur, we write \(\delta_{wi},\mathcal X_{wi},X_{wi}\)
for the three operators at \(w\).
The inverse converts the geometric Frobenius convention
of \eqref{eq:good} to the arithmetic Frobenius used at the
marking.

We record the double coset calculation giving the inverses
and the relations modulo high powers of \(p\). For a monomial
matrix \(g\), the right coset counts for \(I'gI'\) and \(IgI\)
are the same, with representatives for the smaller level
also giving representatives for the larger. Indeed
\(I\cap gIg^{-1}\) contains the diagonal units and
\(I'\cap gIg^{-1}=I'\cap gI'g^{-1}\), since monomial
conjugation permutes diagonal entries. We give the index
argument in our conventions, cf.\ \cite{IM65}. Write
\(g=\diag(u_i\varpi_w^{r_i})\,w'\) with \(u_i\) units and \(w'\)
a permutation matrix. Set \(d_{ij}=\mathbf 1_{i>j}\). The
degree is \(q^{\ell(g)}\), with
\[
 \ell(g)=\sum_{i\ne j}
     \max\{0,r_i-r_j+d_{(w')^{-1}i,(w')^{-1}j}-d_{ij}\}.
\]
Indeed the expression inside the maximum after \(0\) is
the change in the lower bound for the valuation of entry
\(ij\) on passing from \(I\) to \(gIg^{-1}\). To count
the index of the intersection in \(I\), reduce modulo a
sufficiently high power of \(\varpi_w\). The diagonal units
are unrestricted and the off-diagonal entries are independent.
If lengths add, the operators
multiply to the operator of the product. The product contains
that double coset with coefficient at least one, and the
equality of degrees excludes any other term. Diagonal units
are conjugated according to the permutation of \(g\).

For the permutation matrix of the transposition \(s_i=(i,i+1)\)
write \(T_i=[I's_i I']\). The two-by-two calculation gives
\begin{equation}\label{eq:quadratic}
       T_i^2=q+\frac{q-1}{p^a}
            \sum_{u\in\Delta_{w,1}}
             [\diag_i(u^{-1},u)]\,T_i ,
\end{equation}
where \(\Delta_{w,1}\) is the single-coordinate cyclic quotient
and \(\diag_i\) inserts the two entries at \(i,i+1\).
To check this use representatives \(n(x)s_i\), with \(n(x)=1+xe_{i,i+1}\) in the
upper root subgroup, \(x\) running over residue representatives.
In \(n(x)s_i n(y)s_i\) the terms \(y=0\) give \(q\).
For \(y\ne0\) use
\[
       \begin{pmatrix}1&0\\y&1\end{pmatrix}
           = n(y^{-1})\diag(-y^{-1},y)s_i n(y^{-1})
\]
in these two positions. Summing over \(x\) and grouping the
nonzero \(y\)'s by their images gives \eqref{eq:quadratic}.
Thus \(T_i\) is invertible since \(q\) is a unit and the
coefficient of \(T_i\) commutes with it. Put \(T_g=[I'gI']\).
Right multiplication of \(g\) by \(s_i\) changes its length by
one in absolute value. Only the pair \(w'(i),w'(i+1)\) and
its reverse are affected. Their contributions together are
the absolute value of an integer which changes by one. Thus
\(T_{gs_i}=T_g T_i\) for an increase and \(T_{gs_i}=T_g T_i^{-1}\)
for a decrease. The rotation sending \(e_1\) to \(\varpi_w e_N\)
and \(e_i\) to \(e_{i-1}\) for \(i>1\) normalizes \(I'\), as
do diagonal units. These elements and the finite simple
reflections generate the monomial matrices, since composing
the rotation with a permutation gives a single-coordinate
translation. This proves invertibility of every \(T_g\).
The positive translations commute by length additivity and
commute with diagonal units, proving that
\eqref{eq:translation} is defined integrally.

\begin{lemma}\label{lem:mixed}
On the localized integral module of \S\ref{sec:ordinary} we
have, for all \(a',b'\in\Z\),
\begin{equation}\label{eq:mixed}
   \det\big(Z-r(\phi_w^{a'}\tau_w^{b'})\big)
              =\prod_{i=1}^N\big(Z-X_i^{a'}\delta_i^{b'}\big).
\end{equation}
On the left one uses the spherical operators defined by continuity
following Proposition~\ref{prop:classical}. At the old primes
specialization to the prescribed diagonal characters gives
\eqref{eq:oldtype} for the corresponding inertia operator
polynomials.
\end{lemma}

\begin{proof}
\firststep{The Jacquet module}
First work in characteristic zero. The projection to the
upper Jacquet module is injective on \(I'\)-invariants in any
smooth representation. Indeed a vector in its kernel is
annihilated by a sufficiently high positive translation as
in \S\ref{subsec:order}, and here the translation is invertible
on the entire space of invariants. Let \(\pi\) be an
irreducible representation contributing at this level.
The argument of \S\ref{subsec:order} now embeds \(\pi\)
in a principal series.

\proofstep{2}{Variation in the principal series}
For the principal series fix the unit parts and vary the
values on a uniformizer independently. Its \(I'\)-invariants
have a fixed basis in the compact model, since restriction
to \(K\) uses only the unit parts. All the indicated double
coset matrices are Laurent polynomials in the uniformizer
values, also for inverse translations by \eqref{eq:quadratic}
and the length relations. By \cite[Geometrical Lemma~2.12]{BZ77}
the normalized Jacquet module has a filtration with the
permutations of the inducing characters as successive quotients.
When the uniformizer values are pairwise distinct, these
characters are distinct. A linear combination of torus elements
separates them, so its eigenlines split the filtration.
On each character the \(\mathcal X_i\) have
values \(q^{(N-1)/2}\psi_i(\varpi_w)\) by the same calculation
as \eqref{eq:ordU}. The unit values occur in the same order.
Thus the right side of \eqref{eq:mixed}, invariant under
simultaneous permutations, acts as the scalar polynomial
determined by these inducing data. Subtract this scalar
polynomial times the identity matrix in the fixed compact
model. Every coefficient of each matrix entry is a Laurent
polynomial vanishing on the dense open set of pairwise distinct
uniformizer values. It vanishes identically. This proves the
identity even where the individual translations fail to be
semisimple. Exactness of
\(I'\)-invariants in characteristic zero passes the identity
to each subquotient. This also handles arbitrary multiplicities.
Indeed, after fixing the level away from \(w\), the images
of equivariant maps from the local constituent span its
isotypic summand. Averaging over \(I'\) shows that the
images of the local invariants span the invariants of that
summand. Each such map intertwines the double coset sums.

\proofstep{3}{Passage to subquotients}
The semisimple Weil parameter on a subquotient has the
prescribed cuspidal support. The monodromy operator does not
change the polynomials in \eqref{eq:mixed}, as is seen by
the monodromy filtration. By Proposition~\ref{prop:classical}
and the choice of the abelianization of \(\phi_w\), the scalar
polynomial just calculated is the one on the left. The twist
\(\xi\) is unramified here. This proves the identity on every
automorphic summand in characteristic zero and hence on the
torsion-free integral module.

\proofstep{4}{The old primes}
At \(v\in R\) we use the diagonal quotient of exponent \(p^h\)
of \S\ref{subsec:ordinarytower}. Since \(p^{h+u_0}\mid q_v-1\)
by Lemma~\ref{lem:fields}(iii), Steps~1--3 apply with \(a=h\).
Let \(\delta_{v,i}\) be the \(i\)-th diagonal operator for the
unit corresponding to \(\Sigma\) under reciprocity. The translations
preserve each simultaneous eigenspace of the diagonal operators
since they commute with the diagonal units. Taking
\((a',b')=(0,1)\) in \eqref{eq:mixed} gives
\(\det(Z-r(\Sigma))=\prod_{i=1}^N(Z-\delta_{v,i})\)
on each such eigenspace in characteristic zero. Since the integral module is
torsion-free, this identity holds on it before specialization.
Specializing \(\delta_{v,i}\) to \(1\) for type \(1\) and to
\(\alpha_i\) for type \(\chi\) gives \eqref{eq:oldtype}.
\end{proof}

\subsection{A finite precision image lemma}\label{subsec:precision}

\begin{lemma}\label{lem:image}
Let \(s,l,n\ge1\). Let \(A_s\) be a finite local algebra
free over \(\OO/p^s\),
\(B_{s,l}=A_s[\mathbf b]/(\mathbf b)^l\) for a finite set
of variables, and \(V\) finite free over \(B_{s,l}\). Let \(D\)
be an endomorphism satisfying \(D^2=cD\) for a nonzero integer
\(c\). Suppose that the image of \(D\) modulo \((\mathbf b)\)
is a free direct summand. If
\[
                      s\ge n+(l-1)v_p(c),
\]
the image of \(D\) acting on \(V/p^n V\) is a free direct
summand over \(B_{s,l}/p^n\), and formation of this image
commutes with every further base change.
\end{lemma}

\begin{proof}
Lift a basis of the image at \(\mathbf b=0\) to vectors
\(Dy_i\) and complete to a basis of \(V\) by lifting a
complementary basis. This works since \((\mathbf b)\) is
nilpotent and the coefficient rings are local. Let \(P\)
be the span of the \(Dy_i\). It is \(D\)-stable. On the
free quotient \(V/P\) the induced operator \(D'\) has image
in \((\mathbf b)(V/P)\), so
\[
                        0=(D')^l=c^{l-1}D'.
\]
Put \(e=(l-1)v_p(c)\). Since \(e\leq s-n\), the
annihilator of \(c^{l-1}\) in the free \(\OO/p^s\)-module
\(V/P\) is \(p^{s-e}(V/P)\subset p^n(V/P)\).
Modulo \(p^n\) the image of \(D\) is therefore contained in
the reduction of \(P\). The opposite inclusion follows from
the choice of the vectors \(Dy_i\). Both the resulting
surjection onto \(P/p^nP\) and the inclusion of this summand
split. Tensoring these two splittings proves the base change
assertion.
\end{proof}

\subsection{Substitution of the polynomial}\label{subsec:graph}

Let \(\mathfrak S=\prod_{w\in Q}S_N\), with one permutation group
for each marked prime, and put \(c_{\mathfrak S}=|\mathfrak S|=(N!)^t\).
For an output precision \(n\ge1\) choose \(j\) and a sufficiently
deep arithmetic level of the markings such that
\begin{equation}\label{eq:depth}
 \begin{split}
        j&\ge n+(n-1)v_p(c_{\mathfrak S}),\qquad
              Nn<p^{2j},\\
        &\hspace{6mm}p^{3j+u_0}\mid q_w-1\qquad (w\in Q).
 \end{split}
\end{equation}
Take \(a_w=2j\) in \eqref{eq:torsiondepth}. At a fixed finite
ordinary weight level \(c\) put
\[
 A_j=(\OO/p^j)[\Delta_c\times\Delta_R],\quad
 B_j'=A_j[\mathbf b]/(\mathbf b)^n,\qquad
             \mathbf b=(b_{wr})_{w\in Q,\,0\le r<N}.
\]
The choice \(2j\) provides enough precision to substitute into
the relation \(\delta_i^{p^{2j}}=1\). The additional \(j\)
in \(3j+u_0\) makes the second term of \eqref{eq:quadratic}
vanish at precision \(p^j\). We will spend the difference
between \(j\) and \(n\) in Lemma~\ref{lem:image}.

The localized ordinary module \(V\) reduced modulo \(p^j\) is finite free over
\(A_j[\Delta_Q]\) by Proposition~\ref{prop:control}.

\begin{proposition}\label{prop:graph}
There is a finite free module \(H_n\) over \(B_j'/p^n\)
on which the spherical algebra, including all the Galois
characteristic polynomial coefficients, acts. Its specialization
at \(\mathbf b=0\) is the ordinary localized module at hyperspecial
level at \(Q\), modulo \(p^n\), compatibly with the operators
away from \(Q\) and the Galois polynomials. In particular its
rank is independent of \(n,c,Q\). In the action on \(H_n\)
the right side of \eqref{eq:mixed} can be evaluated by replacing
\(\delta_i\) with \(1+f_w(X_i)\) and expressing the resulting
symmetric Laurent polynomial in the elementary coefficients
of \(r(\phi_w)\), allowing the inverse of its determinant.
\end{proposition}

\begin{proof}
\firststep{The Weyl group action}
At precision \(p^j\), \eqref{eq:quadratic} gives \(T_i^2=1\)
at the markings, since \(p^j\) divides \((q_w-1)/p^{2j}\).
Both cases of the formula for \(T_{gs_i}\) now give
\(T_{gs_i}=T_gT_i\). Right multiplication by the rotation
and its inverse already has this property. Hence the
monomial matrices with nonzero entries powers of \(\varpi_w\)
act as a group. This is the extended affine Weyl group.
Diagonal translations form a free abelian group of rank \(N\)
before taking its action. Both the \(q\)-powers in \eqref{eq:translation}
and \(\xi(\phi_w)\) are one modulo \(p^j\), by \eqref{eq:depth}
and \eqref{eq:xi}. Consequently the \(\mathcal X_i\) are
the coordinate translations and \(X_i\) their inverses.
The finite Weyl group permutes \(X_i,\delta_i\) in the same
order. We obtain an action of the skew group algebra
\[
        \mathcal P\rtimes\mathfrak S,\qquad
        \mathcal P=A_j[\Delta_Q][X_{wi}^{\pm1}:w\in Q,\ 1\le i\le N].
\]
The \(X_{wi}\) in the algebra are formal Laurent variables
mapping to the operators of that name. For
\(\sigma=(\sigma_w)_w\in\mathfrak S\), the relation
\(\sigma x=\sigma(x)\sigma\) uses the permutation
\(i\mapsto\sigma_w(i)\) on both \(X_{wi}\) and \(\delta_{wi}\).

\proofstep{2}{Substitution of the polynomial}
Use the equivariant homomorphism
\begin{equation}\label{eq:graph}
 \mathcal P\longrightarrow
       \mathcal P'=B_j'[X_{wi}^{\pm1}],\qquad
       \delta_{wi}\longmapsto 1+f_w(X_{wi})
\end{equation}
fixing the \(X_{wi}\). This is well-defined. For \(0<r<n\)
we have \(v_p\binom{p^{2j}}r\ge2j-v_p(r)\ge j\), and the
higher terms in the power of \(1+f_w\) vanish by truncation.
Put \(V'=\mathcal P'\otimes_{\mathcal P}V\).
This is finite free over \(B_j'\). Indeed filter \(\mathcal P'\)
by total \(\mathbf b\)-degree. Its graded pieces as
\(\mathcal P\)-modules are sums of
\(\mathcal P\otimes_{A_j[\Delta_Q]} A_j\), with augmentation
on the diagonal group. To see that the filtration remains exact after tensoring,
put \(C=A_j[\Delta_Q]\). A free resolution of \(A_j\) over
\(C\) stays exact after extension to \(\mathcal P\), since
\(\mathcal P\) is flat over \(C\). Hence for \(i>0\)
\[
 \Tor_i^{\mathcal P}(\mathcal P\otimes_C A_j,V)
       \simeq \Tor_i^C(A_j,V)=0
\]
by freeness of \(V\) over \(C\). The graded piece of degree
\(r\) after tensoring is thus a direct sum of copies of
\(V_{\Delta_Q}=V/\sum_{\delta\in\Delta_Q}(\delta-1)V\),
one for each monomial of degree \(r<n\). Lifts of an
\(A_j\)-basis in degree zero give a map from a free
\(B_j'\)-module to \(V'\) inducing an isomorphism on each
graded piece. The filtration is finite, so this map is an
isomorphism. The action of \(\mathfrak S\) on \(V'\) is \(B_j'\)-linear.

\proofstep{3}{The image of the Weyl group sum}
Take \(D=\sum_{\sigma\in\mathfrak S}\sigma\) on \(V'\).
At \(\mathbf b=0\) the coinvariant identification by summation
gives the ordinary module at Iwahori level at \(Q\). It
intertwines the monomial double cosets with the Iwahori
operators, by the common representatives and permutation
of the diagonal group verified above. Equivalently the
diagonal norm identifies the coinvariants with invariants
and the latter with pullbacks from that level. By finite
Bruhat decomposition, \(D\) there is summation to hyperspecial
level followed by pullback. Proposition~\ref{prop:control}
gives surjectivity of the former and a split injection for
the latter. Its image is therefore a free direct summand
over \(A_j\).

Now \(D^2=c_{\mathfrak S}D\). Apply Lemma~\ref{lem:image}
with \(s=j,\ l=n\), taking
\[
                    H_n=\im\big(D: V'/p^n\to V'/p^n\big).
\]
Taking the image at this stage gives both freeness and the
claimed specialization. In particular we never divide an
operator by \(c_{\mathfrak S}\). The rank is the rank of the
fixed hyperspecial ordinary tower over its diagonal group
ring, by Proposition~\ref{prop:control} and the compatibility
of localization.

\proofstep{4}{The spherical operators}
All the spherical operators commute with the construction,
including the Galois operators obtained by continuity. At
\(\mathbf b=0\) they act on the pullbacks by their original
action, which factors through the quotient unramified at \(Q\).
Finally \eqref{eq:mixed} is an operator identity before reduction.
It passes to \(V'\), where the substitution \eqref{eq:graph}
has been made. Each \(1+f_w(X_i)\) is invertible by the
truncation. The resulting expression is symmetric in the
\(X_i\) for each \(w\), hence commutes with \(D\) and acts on
\(H_n\). The elementary symmetric functions are given by
\eqref{eq:mixed} with \(a'=1,b'=0\), with invertible last
one. This proves the last assertion.
\end{proof}

At this point the old diagonal group is still present.
Specializing \(\Delta_R\) to \(1\) or \(\chi\) gives free
modules of the same rank, canonically identified modulo
\(\vpi\) with the same actions of the common operators.
The rank is positive by the form in
\S\ref{subsec:descent} and Lemma~\ref{lem:order}.

\section{Trace support and its codimension}\label{sec:traces}

The automorphic modules give trace functions on the marked
generators and their products. We impose the corresponding
trace identities on a space of free matrices. Since a simple
constituent of the residual representation may occur with
multiplicity, we make no choice of residual matrix units in
the operator algebra. Instead we recover matrices over a
square-zero thickening at the prime where the height is to be
computed. We need only that the matrices span the full matrix
algebra at this prime.

\subsection{The ambient rings}\label{subsec:invariants}

Use the free profinite group \(\free\) of Lemma~\ref{lem:marked}
on the final finite list \(\Xi\), including \(c\). Denote by
\(\free_E\) the kernel of the given sign map to \(\Gal(E/F)\).
Call its elements positive words. The multiplier \(\eta\) and
the sign are fixed on \(\free\) at every level. Put
\[
              S_\infty=\Lambda[[\mathbf b]],\qquad
             D_\infty=\dim S_\infty=1+N(d+t).
\]
Here \(\Lambda\) is the weight algebra in \eqref{eq:lambda} and
\(\mathbf b\) consists of the \(Nt\) coefficients in \eqref{eq:poly}.
Let \(\Rfree\) be the power series ring over \(S_\infty\) with
\(N^2\) variables for the matrix of each letter in \(\Xi\) and
\(N^2\) for each fixed frame except the first. These are coordinates
at the specified residual matrices and identity frames. By freeness
there is a continuous homomorphism to \(\GG_N(\Rfree)\) with
these matrices, signs and multipliers. Use \(r(g)\) for the matrix
of a positive word and \(P\) for the matrix at \(c\). At this point
we have imposed no group relations, even \(c^2=1\).
We have
\begin{equation}\label{eq:freecount}
       \dim\Rfree=D_\infty+(|\Xi|+s-1)N^2,\qquad
                  \mathcal M\ \lhook\joinrel\longrightarrow\Spec\Rfree,
\end{equation}
where the map is a closed immersion given by imposing the
marked group relations. Consider the polynomial algebra
\[
    \mathcal V=S_\infty[t_g:g\in\free_E],\qquad
    j_{\rm tr}:\mathcal V\longrightarrow\Rfree,\quad
                t_g\longmapsto\tr r(g).
\]
The variables \(t_g\) are independent, with no continuity
relations imposed on their indices. We will use Noetherianity only for the target rings and their
finite algebras.

\subsection{The limit of the operators}\label{subsec:limit}

Take \(n\to\infty\) in Proposition~\ref{prop:graph}, with
ordinary level \(c=c_n\to\infty\) and with arithmetic
levels tending to infinity sufficiently rapidly for
\eqref{eq:depth}. These are subsequences of the marked levels
of \S\ref{sec:discriminants}. Set
\[
     S_n=(\OO/p^n)[\Delta_{c_n}][\mathbf b]/(\mathbf b)^n .
\]
Use \eqref{eq:ordered} for the maps \(S_\infty\to S_n\).
Thus on a unit the image of a Galois weight variable is its
diagonal group element times the fixed character in
\eqref{eq:ordered}, evaluated by reciprocity. The kernels form
a cofinal system for the maximal ideal topology, since this
is a fixed automorphism of \(\Lambda\) followed by the usual
finite group ring quotients.

\begin{proposition}\label{prop:limit}
There are nonzero finite free \(S_\infty\)-modules \(M_1,M_\chi\)
with \(S_\infty\)-linear actions \(o_\theta\) of \(\mathcal V\),
\(\theta=1,\chi\). Write \(\TT_\theta\) for the image algebra
and put
\[
         \mathcal Y_\theta=
                       V_{\Rfree}\big(j_{\rm tr}(\ker o_\theta)\big).
\]
The following assertions hold.
\begin{enumerate}
\item The algebra \(\TT_\theta\) is finite and torsion-free
over \(S_\infty\). The map \(g\mapsto o_\theta(t_g)\) is continuous.
The operators are limits along one subsequence of the corresponding
trace operators of Proposition~\ref{prop:graph}, also for moving
words converging to \(g\).
\item The reductions of \(M_1,M_\chi\) modulo \(\vpi\) are isomorphic
as modules with \(\mathcal V\)-action, and as closed sets
\begin{equation}\label{eq:support}
            \mathcal Y_1\cap V(\vpi)
                  =\mathcal Y_\chi\cap V(\vpi).
\end{equation}
\item The point \(W_0\), with the weights of \S\ref{subsec:path0}
and \(\mathbf b=0\), belongs to \(\mathcal Y_1\).
\end{enumerate}
\end{proposition}

\begin{proof}
\firststep{Compatible choices of bases}
Before specializing \(\Delta_R\), the modules \(H_n\) are free of
one fixed positive rank over \(S_n[\Delta_R]\). Choose bases whose
specializations at \(\mathbf b=0\) are the images of a single
basis of the hyperspecial tower in Proposition~\ref{prop:control}.
This is possible by Nakayama and Proposition~\ref{prop:graph}.
For each \(g\in\free_E\), pull back by the corresponding finite
level marking. We have integral commuting operators for its
characteristic polynomial coefficients, in particular its trace,
by \S\ref{subsec:classical} and Proposition~\ref{prop:graph}.
Polynomial identities in these operators that hold on every
characteristic-zero constituent hold on the integral module by
torsion-freeness. They pass through substitution and restriction
to \(H_n\). This also holds for identities with weight or old
diagonal characters, by decomposing under the finite diagonal
groups before reduction.

\proofstep{2}{Uniform continuity}
For \(e\ge1\) fix the quotient
\(A_e=S_\infty[\Delta_R]/\mm^e\), where \(\mm\) is the maximal
ideal of \(S_\infty[\Delta_R]\).
It is a quotient of \(S_n[\Delta_R]\) for all large \(n\).
In the chosen bases all the operators at this precision thus
act in one fixed finite matrix ring. For a positive word \(g\)
the characteristic polynomial of degree \(N\) with these
coefficient operators has invertible constant coefficient, by
the determinant identity with \(g^{-1}\). Its companion matrix
over the commutative operator algebra is invertible. If \(b\) is the common rank of the free modules, this
companion matrix belongs to \(\GL_{Nb}(A_e)\). We may take
\(q_e\) to be the order of this finite group. In particular
\(q_e\) is independent of both \(n\) and \(g\).

Write \(t_n(g)\) for the trace operator. For every \(h\in\free_E\)
the sequence \(t_n(hg^a)\), \(a\ge0\), satisfies the recurrence
of this polynomial, by Cayley--Hamilton on the original
characteristic-zero constituents. The companion matrix bound
gives
\[
                         t_n(hg^{q_e})=t_n(h)
                   \quad\text{at precision } A_e .
\]
It follows that all these functions at this precision factor
through the same finite quotient of \(\free_E\). Indeed the
subgroup generated by \(q_e\)-th powers is open by the power
subgroup theorem of Nikolov and Segal \cite{NS11}, since
\(\free_E\) is finitely generated. It would suffice here that
its closure be open.

\proofstep{3}{Passage to the limit}
At precision \(A_e\) there are only finitely many functions
from the quotient just constructed to \(\Mat_b(A_e)\). Taking
successive subsequences for \(e=1,2,\ldots\) and then the
diagonal, we obtain eventual equality of these functions at
each precision. The limiting matrices commute since their
reductions commute at every precision. They therefore define
an action of \(\mathcal V\) after either specialization of the
old diagonal characters. If \(g_n\to g\), then \(g_n\) and \(g\)
have the same image in the quotient for \(e\) once \(n\) is
large. This proves convergence for moving words as well. Since
\(\TT_\theta\) is an \(S_\infty\)-submodule of a finite free
matrix module, it is finite and torsion-free. Its adic topology
is the induced one by Artin--Rees. This proves (i).

\proofstep{4}{The support in the special fibre}
The reductions of the two actions agree, by the common construction
before specializing the congruent characters of \(\Delta_R\).
Let \(v\in\ker o_1\). The entries of \(D=o_\chi(v)\) are in
\(\vpi S_\infty\). By Cayley--Hamilton on the free module of
rank \(b\), \(D^b\in\vpi\TT_\chi\), since the characteristic
polynomial coefficients of positive degree are divisible by
\(\vpi\) in \(S_\infty\). Choose \(v'\in\mathcal V\) with
\(o_\chi(v^b-\vpi v')=0\). This proves
\[
                  j_{\rm tr}(v)^b\in
                     (\vpi)+(j_{\rm tr}(\ker o_\chi)).
\]
The reverse argument gives \eqref{eq:support} after taking radicals.
This avoids interchanging formation of the operator image with
reduction.

\proofstep{5}{The initial automorphic point}
At \(\mathbf b=0\) the operators are those of the fixed tower
without auxiliary level, by Proposition~\ref{prop:graph}. The
control maps commute with all good operators and hence with
the simultaneous Galois polynomials, by approximation using
primes good at both levels. The projections of the marked
generators to \(\Pi_T\) converge by \eqref{eq:qaux} and
Lemma~\ref{lem:marked}. The same then holds for every profinite
word, by testing in finite quotients. Specializing the old and
actual diagonal unit characters to one gives a module from the
fixed first ordinary level, by control. On this fixed module
the operators are continuous functions of the Galois elements,
as seen on its finitely many characteristic-zero constituents.
The initial form of \S\ref{subsec:descent} thus gives precisely
the traces of \(W_0\) after this specialization, with its
weights by \eqref{eq:ordered}. This proves (iii).
\end{proof}

\subsection{A trace pairing over a square-zero thickening}\label{subsec:recover}

Here is the algebraic fact needed to count equations. We give it
for an abstract group, since localizing a ring at a prime will
change the topology.

\begin{lemma}\label{lem:thick}
Let \(B\) be a commutative local ring with a square-zero ideal \(I\),
let \(G\) be a group, and let \(r:G\to\GL_N(B)\) span \(\Mat_N(B)\).
Suppose \(L:B[G]\to B\) is linear, with \(L(xy)=L(yx)\), and
\[
                L\bmod I=\lambda\,\tr(r\bmod I),
                          \qquad \lambda\in(B/I)^\times .
\]
Suppose that \(\det(L(g_i h_j))_{1\le i,j\le N^2+1}=0\) for
all \(g_i,h_j\in G\). Then there are a representation
\(M:G\to\GL_N(B)\) and a unit \(\lambda'\in B^\times\) with
\[
            M\bmod I=r\bmod I,\qquad L=\lambda'\tr M.
\]
\end{lemma}

\begin{proof}
\firststep{The quotient by the radical of the trace pairing}
Choose \(N^2\) words \(b_i\) whose residual matrices form a
basis. The matrix \(G_0=(L(b_i b_j))\) is invertible, since
the trace form on the full matrix algebra is perfect in every
characteristic. The larger determinant identity extends to
elements of the group ring by multilinearity. Using the \(b_i\)
as the first rows and columns and adjoining one row and one
column gives
\[
             L(xy)=(L(xb_i))_i\,G_0^{-1}\,(L(b_jy))_j .
\]
It follows that the kernel of the split surjection
\(x\mapsto (L(xb_i))_i\) is the trace radical
\[
         K_L=\{x:L(xy)=0\text{ for all }y\in B[G]\}.
\]
By cyclicity this is a two-sided ideal. The quotient
\(\mathscr B=B[G]/K_L\) is free with basis the images of the
\(b_i\). The splitting and the formula for the radical commute
with reduction modulo \(I\). As \(r\bmod I\) is surjective on
group algebras and its trace pairing is perfect on the target,
it gives a specified isomorphism
\[
                         \mathscr B/I\mathscr B\simeq\Mat_N(B/I).
\]

\proofstep{2}{Lifting a matrix idempotent}
Lift \(e_{11}\) to \(e_0\in\mathscr B\). Then
\(e=3e_0^2-2e_0^3\) is an idempotent lifting \(e_{11}\), since
\((e_0^2-e_0)^2=0\). Right multiplication by \(e\) exhibits
\(\mathscr B e\) as a projective \(B\)-module. It is free of rank
\(N\) by locality and the first-column description modulo \(I\).
Choose a basis lifting the \(e_{i1}\). Left multiplication gives
\[
                \mathscr B\longrightarrow
                     \End_B(\mathscr B e)=\Mat_N(B),
\]
an isomorphism because it reduces to the specified isomorphism
and both sides are free of the same rank. This gives \(M\).
The functional \(L\) descends to \(\mathscr B\), since \(1\)
belongs to the group ring. On the matrix algebra it vanishes
on commutators, hence is \(L(e)\) times the trace, by the
commutators of matrix units. Its multiplier reduces to
\(\lambda\), so is a unit.
\end{proof}

\subsection{The height bound}\label{subsec:height}

\begin{proposition}\label{prop:height}
Let \(Y\) be an irreducible component of \(\mathcal Y_\theta\)
whose generic positive matrices span the full matrix algebra.
Then
\begin{equation}\label{eq:height}
                        \dim Y\ge D_\infty+sN^2=1+r_* .
\end{equation}
\end{proposition}

\begin{proof}
\firststep{The ideal of trace relations}
Fix \(\theta\), abbreviate \(\TT=\TT_\theta\) and set
\(t(g)=o_\theta(t_g)\). In the finite \(\Rfree\)-algebra
\(\mathcal A=\Rfree\otimes_{S_\infty}\TT\) put
\[
         J=(t(g)-\tr r(g):g\in\free_E).
\]
We have \(\mathcal A/J=\Rfree/(j_{\rm tr}(\ker o_\theta))\)
since \(\mathcal V\to\TT\) is surjective. By flatness of
\(\Rfree\) over \(S_\infty\), the algebra \(\mathcal A\) embeds
in a finite free \(\Rfree\)-module. Thus its minimal primes contract
to zero and its components all have dimension \(\dim\Rfree\).
It is a finite product of complete local rings.

Let \(Q\) be the prime minimal over \(J\) corresponding to \(Y\).
Choose \(N^2\) positive words whose matrices form a basis at
\(Q\) and a positive word \(u\) with nonzero trace there. Such
a word exists by spanning, since matrix trace is a nonzero
functional even if \(p\mid N\). The words may be taken in the
abstract subgroup generated by the letters. Indeed the positive
part of that subgroup is dense in \(\free_E\), and a nonzero
minor or trace in the complete local prime quotient can be
detected at finite precision.

\proofstep{2}{Replacing equality by proportionality}
Consider
\begin{equation}\label{eq:ratioideal}
   J_0=\big(t(u)\tr r(g)-t(g)\tr r(u):g\in\free_E\big)
                                                       \ \subset J .
\end{equation}
Here too it suffices to use abstract words, since the ideals in
\(\mathcal A\) are closed and both traces are continuous.
The proportionality equations avoid choosing a normalization
of a lifted trace over a ring with nilpotents. They suffice
for the height calculation because \(Q\) is minimal over
\(J_0\), as we now show. For
\(J_0\subseteq Q'\subseteq Q\) with \(Q'\) prime we have
\(t(g)=\lambda\tr r(g)\) in the fraction field of
\(\mathcal A/Q'\), where \(\lambda=t(u)/\tr r(u)\) is defined
at \(Q\) and has value one there. In characteristic zero
\(t(1)=N\) gives \(\lambda=1\). In characteristic \(p\) we use
\begin{equation}\label{eq:powertrace}
                            t(g^p)=t(g)^p
                       \qquad\bmod Q'.
\end{equation}
For this identity, the difference of the \(p\)-th power sum
and the \(p\)-th power of the first power sum, divided by \(p\),
is a symmetric polynomial with integer coefficients. It is
therefore an integral polynomial in the elementary symmetric
functions. At every finite level these coefficients are integral
operators. The difference, before division, thus lies in \(p\)
times the endomorphism ring after substitution and passage to
the image in Proposition~\ref{prop:graph}. In the limit it lies
in the closed submodule \(p\End_{S_\infty}(M_\theta)\).
As in the proof of \eqref{eq:support}, a power of the difference
lies in \(p\TT\). This proves \eqref{eq:powertrace}. Applying
it to \(u\) and using the same field identity for matrix traces
gives \(\lambda^p=\lambda\). Hence \(\lambda\in\F_p\), and its
value at \(Q\) gives \(\lambda=1\). In either case \(Q'\)
contains \(J\), proving \(Q'=Q\).

\proofstep{3}{Lifting the matrices of positive words}
Put
\[
            B=\mathcal A_Q/J_0^2\mathcal A_Q,\qquad I=J_0B .
\]
The images of \(t(g)\) define a linear functional \(L\) on
the abstract group algebra \(B[\free_E]\). It is cyclic and
satisfies the determinant condition of Lemma~\ref{lem:thick}.
Indeed the determinant vanishes on every classical constituent
because its traces come from \(N\)-dimensional matrices. Both
identities pass through the integral substitution and the limit.
The matrices \(r(g)\) span \(\Mat_N(B)\), by our choice at \(Q\).
Their trace and \(L\) are proportional by a unit modulo \(I\),
by \eqref{eq:ratioideal}. Lemma~\ref{lem:thick} gives an
abstract representation \(M\) over \(B\) lifting \(r\bmod I\)
and realizing \(L\) up to multiplication by a unit.

\proofstep{4}{Restoring the polarization}
The identities on classical constituents, including
\eqref{eq:tracedual}, give
\[
       t(c^2h)=t(h),\qquad
       t(cgc^{-1})=\eta(g)t(g^{-1})\qquad(g,h\in\free_E).
\]
The reductions of the \(M(g)\) modulo \(I\) span
\(\Mat_N(B/I)\), so the \(M(g)\) span \(\Mat_N(B)\) by
Nakayama's lemma. The first identity and invertibility of
the trace multiplier give
\(\tr((M(c^2)-1)M(h))=0\) for every \(h\in\free_E\).
Perfection of the matrix trace pairing gives \(M(c^2)=1\).
The two representations
\[
            g\longmapsto M(cgc^{-1}),\qquad
            g\longmapsto\eta(g)\,{}^tM(g)^{-1}
\]
of \(\free_E\) have the same traces and both span the matrix
algebra. There is an automorphism of this algebra sending the
second set of matrices to the first. Indeed relations are detected
by pairing against all the group elements, and multiplication
is respected. Modulo \(I\) this is conjugation by \(P\), the
original matrix at \(c\). After undoing that conjugation we
have an automorphism \(\phi\) equal to the identity modulo \(I\).
The matrix \(\sum_i\phi(e_{i1})e_{1i}\) is one modulo \(I\)
and intertwines \(e_{ij}\) with \(\phi(e_{ij})\). We obtain an
invertible \(\wt P\equiv P\bmod I\) such that
\[
          M(cgc^{-1})=\eta(g)\wt P\,{}^tM(g)^{-1}\wt P^{-1}.
\]
Applying this twice shows that \(\wt P\,{}^t\wt P^{-1}\)
is scalar, say \(\beta\). Thus \(\beta^2=1\) and \(\beta=1\bmod I\),
the latter because \(r(c^2)=1\bmod I\). If \(p\ne2\), then
\(\beta+1\) is a unit. If \(p=2\), the rank \(N\) is odd and
taking determinants gives \(\beta^N=1\). Both give \(\beta=1\).
Consequently \(\wt P\) is symmetric. Taking \(c\) to
\((\wt P,1)j\) extends \(M\) to a signed representation of
the abstract group \(\free\) reducing to the original one
modulo \(I\). Indeed \(\free_E\) has index two and the relations
of conjugation and the square of \(c\) have just been checked.

\proofstep{5}{Counting the equations}
Let \(I'\subseteq I\) be generated by the differences of
the matrix entries on \(\Xi\) between the two representations.
Modulo \(I'\) they agree on every word in the abstract subgroup
generated by \(\Xi\). In particular \(t(g)=\lambda'\tr r(g)\)
modulo \(I'\) for each positive word in this subgroup, with
the same unit \(\lambda'\) from Lemma~\ref{lem:thick}. Thus
every generator of \eqref{eq:ratioideal} coming from such a
word is zero modulo \(I'\). These generators suffice before localization by Step~2.
It follows that \(I'=I\), without any continuity assertion
for the lifted representation over the localized ring.

Conjugate the lifted representation by \(1+X\), \(X\in\Mat_N(I)\),
\(X_{11}=0\), and also multiply its pairing matrix by \(1+z\),
\(z\in I\). The operations preserve all positive traces.
The resulting changes on the letters are linear in these \(N^2\)
parameters since \(I^2=0\). The coefficient matrix has rank
\(N^2\) over the residue field of \(B\). Indeed consider the
same infinitesimal operations over the dual numbers of that
field. If all letters are unchanged, every positive abstract
word is unchanged. Then \(X\) commutes with a matrix basis and
is scalar, hence zero by \(X_{11}=0\). The variation at the
letter \(c\) now gives \(zP=0\), so \(z=0\). Choose an invertible
minor and solve over \(B\) to make the corresponding \(N^2\)
differences zero. The solutions lie in \(I\) since the right
hand sides do.

The remaining \((|\Xi|-1)N^2\) differences generate \(I\).
Lifting them to \(J_0\mathcal A_Q\) gives generators there by
Nakayama. Since \(Q\) is minimal over \(J_0\), the height theorem
gives \(\operatorname{ht}Q\le(|\Xi|-1)N^2\). The dimension
formula in the equidimensional complete local factors of
\(\mathcal A\), together with \eqref{eq:freecount}, gives
\eqref{eq:height}. The frame variables have remained free
throughout this count.
\end{proof}

\section{The equations on the support and the proof of finiteness}\label{sec:patching}

\subsection{Passing the equations to the support}\label{subsec:apply}

In \(\Spec\Rfree\) use \(\Omega'\) for the open given by
\eqref{eq:omega} on the free matrices. For the spanning condition
use the inverse image of \(H\) in \(\free_E\), and for the
discriminants use the marked words. On \(\mathcal M\) this
recovers \(\Omega\).

\begin{proposition}\label{prop:actual}
For \(\theta=1,\chi\),
\[
               \mathcal Y_\theta\cap\Omega'
                     \ \subset\ \mathcal Z_\theta\cap\Omega .
\]
Every irreducible component of \(\mathcal Y_\theta\) meeting
\(\Omega'\) is an irreducible component of \(\mathcal Z_\theta\).
\end{proposition}

\begin{proof}
\firststep{Specialization of the trace operators}
Work over an algebraic closure \(K'\) of the residue field of
a point on the left. Its trace evaluation on \(\mathcal V\)
factors through \(\TT_\theta\). Thus trace identities of the
operators hold for the positive matrices at this point. Moreover
we can test a matrix identity by multiplying by each positive
word and taking traces, since these matrices span the full matrix
algebra over \(K'\). We apply these observations in turn to the
group, inertia polynomials, ordinary flags and the auxiliary
equations.

\proofstep{2}{The group relations}
An element \(g\) in the kernel of \(\free\to\Pi^+\) is positive.
Choose \(g_n\to g\) in the corresponding finite-level kernels as
in \S\ref{subsec:markedgroups}. For every \(h\in\free_E\)
we have \(t_n(g_n h)=t_n(h)\) since the classical positive
representations factor through the relative quotients by
\S\ref{subsec:classical}. By Proposition~\ref{prop:limit}(i)
this gives \(\tr(r(g)r(h))=\tr r(h)\). Hence \(r(g)=1\).
This puts the point on \(\mathcal M\), including the equation
for the symmetric matrix at \(c\). In particular the relations
hold in the prime quotient of \(\Rfree\) itself, where all
the defining ideals are closed.

\proofstep{3}{The characteristic polynomials on inertia}
We record how to read a prescribed characteristic polynomial
without division by integers. For \(N^2\) positive words
\(b_i\) and a positive word \(g\), form the matrices
\[
          G_{ij}=t(b_i b_j),\qquad H_{ij}=t(b_i g b_j).
\]
For traces on any \(N\)-dimensional representation \(r'\) we have
\begin{equation}\label{eq:pencil}
         \det(XG-H)=\det(G)\det(X-r'(g))^N .
\end{equation}
Indeed the left hand matrix factors as the matrix of evaluation
against the \(r'(b_i)\) by the trace pairing, the matrix of
\(X\) minus left multiplication by \(r'(g)\), and the matrix
of columns \(r'(b_j)\). The middle factor acts on the \(N\)
columns independently. This also proves the identity when
the chosen words are linearly dependent.

For \(g\) an inertia element above \(p\), the characteristic
polynomial on the right is prescribed by the ordered characters
\eqref{eq:ordered}, by Lemma~\ref{lem:order}. At an old prime take
\(g\) to be the tame generator. The right hand polynomial is
given by the old diagonal operators by Lemma~\ref{lem:mixed},
and specializes to \eqref{eq:oldtype}. These are integral
operator identities on the classical spaces, so \eqref{eq:pencil}
with the prescribed polynomials holds in the limit. Elements of
a fixed local group can be represented by fixed profinite words
in its local generators, using Lemma~\ref{lem:marked}. At our
point choose \(b_i\) giving a matrix basis, hence \(\det G\ne0\).
Compare with \eqref{eq:pencil} for the actual matrices at the point.
Cancelling \(\det G\) gives equality of the \(N\)-th powers
of the two monic polynomials in \(K'[X]\). Unique factorization
then gives equality of the polynomials themselves, including
when \(p\mid N\).

\proofstep{4}{The ordinary flags}
For every ordered tuple of inertia elements above \(p\), the
matrix product in \eqref{eq:inproduct} vanishes on each classical
summand by Lemma~\ref{lem:order}. Multiplying by an arbitrary
positive word and taking the trace gives a polynomial identity
in the traces of positive words and the weight characters.
It passes to \(K'\) by Proposition~\ref{prop:limit}. Testing
against the spanning matrices gives \eqref{eq:inproduct} there.
We have already proved \eqref{eq:inchar}. Lemma~\ref{lem:flagimage}
now gives the ordinary flags since the ordered characters are
distinct on \(\Omega'\). Conjugation gives the flags in the
prescribed frames.

\proofstep{5}{The auxiliary equations}
At each auxiliary marking put \(M_w=r(\phi_w)\) and
\(U_w=r(\tau_w)\) as in \eqref{eq:poly}. We use the operator identity after
substitution. For \(0\le a<N\), \eqref{eq:mixed} and
Proposition~\ref{prop:graph} imply
\begin{equation}\label{eq:auxtrace}
       \tr\big(M_w^a (U_w-1-f_w(M_w))\big)=0
\end{equation}
in the limit. Indeed \(\tr(M_w^aU_w)\) acts by
\(\sum_i X_i^a(1+f_w(X_i))\), and the second term is the
same power-sum expression by \eqref{eq:mixed} with inertia
exponent zero. These are integral symmetric polynomial
identities, or equivalently follow from the integral Newton
identities for power sums. By Lemma~\ref{lem:marked} the
two matrices commute in the limit. Over \(K'\) the eigenvalues \(\alpha_1,\ldots,\alpha_N\)
of \(M_w\) are distinct by \(\mathfrak D\ne0\). Thus \(U_w\)
is diagonal in the same basis, with entries \(\beta_i\), say.
The equations \eqref{eq:auxtrace} read
\[
       \sum_{i=1}^N\alpha_i^a\big(\beta_i-1-f_w(\alpha_i)\big)=0
                    \qquad(0\leq a<N).
\]
The Vandermonde matrix is invertible over \(K'\). This gives
\eqref{eq:poly}, with the discriminant inverted only after
passage to the field.

The point therefore lies in the proper image defining
\(\mathcal Z_\theta\). The generic point of a component of
\(\mathcal Y_\theta\) meeting \(\Omega'\) is in \(\Omega'\),
so its closure is contained in a component of \(\mathcal Z_\theta\)
meeting \(\Omega\). The former has dimension at least \(1+r_*\)
by Proposition~\ref{prop:height}, and the latter has dimension
exactly \(1+r_*\) by Proposition~\ref{prop:comparison}. Equality
of these irreducible closed sets follows.
\end{proof}

\subsection{Passage to the given representation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\firststep{The component through \(W_0\)}
Take the points \(W_0,W_1\) obtained from a counterexample
in \S\S\ref{sec:reduction}--\ref{sec:preparation}. The point
\(W_0\) belongs to \(\mathcal Y_1\) by
Proposition~\ref{prop:limit}(iii). Its generic point is
in \(\Omega'\). By Propositions~\ref{prop:actual} and
\ref{prop:path0}, \(\mathcal Y_1\) contains a component
\(\mathcal C_{1,\boldsymbol\lambda}\) for some list
\(\boldsymbol\lambda\).
Here \(W_0\) has unipotent inertia at \(R\). At \(l_*\) the
single block persists under finite base change, since an open
subgroup of inertia contains a positive power of a regular
unipotent element. Thus one must allow \(\boldsymbol\lambda\)
to be nontrivial.

\proofstep{2}{Changing the tame type}
It follows from \eqref{eq:contain} and \eqref{eq:support}
that \(\mathcal Y_\chi\) contains
\(\mathcal C_{k,\boldsymbol\lambda}\). The generic point of
this special component lies in \(\Omega'\). Choose a component
of \(\mathcal Y_\chi\) through it. By Proposition~\ref{prop:actual}
this is an entire component of \(\mathcal Z_\chi\), and by
Proposition~\ref{prop:comparison}(ii) it is \(\mathcal C_\chi\).
In particular \(\mathcal Y_\chi\) contains
\(\mathcal C_{k,\boldsymbol 0}\) by \eqref{eq:contain}.
Applying \eqref{eq:support} again yields
\[
                 \mathcal C_{k,\boldsymbol 0}\subset\mathcal Y_1 .
\]
These are inclusions of closed sets. Proposition~\ref{prop:path1}
therefore puts \(W_1\) in \(\mathcal Y_1\), without requiring
\(W_1\) to be in the comparison open.

\proofstep{3}{Finiteness of the traces of \(W_1\)}
Evaluation of \(\mathcal V\) at the generic point of \(W_1\)
now factors through \(\TT_1\). At this point \(\vpi=0\) and
\(b_{wj}=0\) for all \(w,j\). Since \(W_1\) is unramified at
every prime above \(p\), its weight character is the augmentation.
Thus \(S_\infty\) maps to its finite residue field. Since \(\TT_1\) is finite over \(S_\infty\) by
Proposition~\ref{prop:limit}\textup{(i)}, its image in
\(\Frac\DD_1\) is a finite domain, hence a finite field
\(k'\). This single field contains \(\tr W_1(g)\) for
every \(g\in\Pi\).

\proofstep{4}{Finiteness of the image}
On \(\Pi\) the generic representation \(W_1\) is a sum of
distinct absolutely irreducible representations.
At \(2\) this already holds on \(H\). At odd \(p\), \(H\)
spans the product of the matrix blocks of \(\Ac\), and \(\Pi\)
permutes the blocks of each half transitively, preserving
the two halves. Thus its image algebra is the product of
the two full matrix algebras. In either case the trace form
on the image algebra is nondegenerate, since each factor
occurs once. Choose \(g_1,\ldots,g_b\in\Pi\) such that the matrices
\(W_1(g_i)\) form a basis of this algebra. The matrix
\[
               T=\big(\tr W_1(g_i g_j)\big)_{i,j=1}^b
\]
is invertible over \(k'\). For \(g\in\Pi\), the coordinate
column of \(W_1(g)\) in this basis is
\(T^{-1}(\tr W_1(g_i g))_{i=1}^b\), which belongs to
\((k')^b\). This proves that \(W_1(\Pi)\) is finite,
contrary to the construction of \(W_1\).
\end{proof}

\subsection{Proofs of the corollaries}

We give a direct proof of the implication from
Conjecture~\ref{conj:ufm} to Conjecture~\ref{conj:bufm} using
Theorem~\ref{thm:main}. The following observation, which arose in
the formalization, gives a bound independent of the dimension and
of the representation.

\begin{lemma}\label{lem:uniform-kernel}
Let \(G\) be a topological group and suppose that every continuous
finite-dimensional representation of \(G\) over \(\Q_p\) has
finite image. Let \(A\) be a pro-\(p\) ring. There is an integer
\(a\geq 2\), depending only on \(A\), such that for every
\(n\geq 1\) and every continuous representation
\(\rho\colon G\to\GL_n(A)\) one has
\[
                 \ker\rho=\ker(\rho\bmod p^a A).
\]
\end{lemma}

\begin{proof}
\firststep{A quotient detecting a given entry}
Write \(A[p^j]=\{x\in A\mid p^jx=0\}\). Since \(A\) is
Noetherian, we may choose \(a\geq 2\) such that
\(A[p^a]=A[p^{a+1}]\). Thus multiplication by \(p\) is injective
on \(p^aA\). Suppose that \(g\) belongs to the
kernel on the right and that \(x\) is a nonzero entry of
\(\rho(g)-1\). Thus \(p^jx\ne0\) for every \(j\geq0\).
Choose an ideal \(I\) maximal among the ideals of \(A\) containing
none of these elements. Put \(B=A/I\) and denote the image of
\(x\) by \(d\). Every nonzero ideal of \(B\) contains \(p^jd\)
for some \(j\geq0\). In particular multiplication by \(p\) is
injective on \(B\), as is seen by applying this observation to
its kernel.

\proofstep{2}{Finiteness over \(\Z_p\)}
Put \(P=\Ann_B(d)\). If \(b\notin P\), then \(p^jd\in Bbd\) for
some \(j\), so \(p^j\in bB+P\). Since \(p\) is a non-zero-divisor
on \(B/P\), every nonzero element of \(B/P\) is a non-zero-divisor.
Thus \(P\) is prime. We claim that it is the nilradical of \(B\).
For \(b\in P\), choose \(s\geq1\) with
\(\Ann_B(b^s)=\Ann_B(b^{s+1})\). If \(b^s\ne0\), write
\(p^jd=b^sz\). Then \(b^{s+1}z=0\), whence \(p^jd=0\), a
contradiction.

Every nonzero prime of \(B/P\) contains \(p\), by the
divisibility proved above. In this local domain \(p\) is a
nonzero nonunit. If the maximal ideal had height greater than
one, prime avoidance would give an element of it outside the
finitely many minimal primes over \((p)\), all of height one.
A minimal prime over this element would also have height one,
by the principal ideal theorem. It would contain \(p\) and
hence be minimal over \((p)\), a contradiction.

Thus the radical of \(pB\) is the maximal ideal of \(B\).
Some power of the maximal ideal lies in \(pB\), so \(B/pB\)
is finite and the two adic topologies agree. As a quotient
of \(A\), the ring \(B\) is complete. The map \(\Z\to B\)
therefore extends to \(\Z_p\). Lifts of an \(\F_p\)-basis of
\(B/pB\) generate \(B\) over \(\Z_p\) by successive approximation.
Since multiplication by \(p\) is injective, \(B\) is finite
free over \(\Z_p\).

\proofstep{3}{The congruence subgroup}
Choose a \(\Z_p\)-basis of \(B\). In the induced basis of
\(B^n\), reduction of \(\rho\) to \(B\) gives a continuous
representation over \(\Z_p\), since the two topologies on \(B\)
agree. After extension to \(\Q_p\) the image is finite by
hypothesis, and restriction of scalars and extension to
\(\Q_p\) are faithful here. The image \(U\) of \(\rho(g)\) in \(\GL_n(B)\) therefore
has finite order and \(U\equiv1\bmod p^2B\). If \(U\ne1\), some
power \(V\) of \(U\) has prime order \(q\). In the identity
\[
           (1+V+\cdots+V^{q-1})(V-1)=0
\]
the first factor is congruent to \(q\) times the identity modulo
\(p^2B\). It is invertible if \(q\ne p\), and is \(p\) times
an invertible matrix if \(q=p\). In either case \(V=1\), a
contradiction. Thus \(U=1\), contrary to \(d\ne0\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:equivalence}]
The lattice argument preceding Lemma~\ref{lem:curve} gives the
implication from Conjecture~\ref{conj:bufm} to
Conjecture~\ref{conj:ufm}. Conversely, suppose that
Conjecture~\ref{conj:ufm} holds. Extension of scalars from
\(\Q_p\) to \(\ol\Q_p\) gives the hypothesis of
Lemma~\ref{lem:uniform-kernel} for \(G_{K,S}\). Given \(\rho\)
as in Conjecture~\ref{conj:bufm}, choose \(a\) by that lemma.
The ring \(A/p^aA\) is a pro-\(p\) ring of positive characteristic.
Theorem~\ref{thm:main} gives finiteness of the reduced image,
and the lemma shows that reduction is injective on the image
of \(\rho\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:deformation}]
By the lattice argument preceding Lemma~\ref{lem:curve} and
Theorem~\ref{thm:main}, the representation associated with every
\(\ol{\F_p((T))}\)-valued point has finite image. Hence \(R_{\rhobar,S}^{W(k)}\) is finite over
\(W(k)\) by \cite[Theorem~1.4(1)]{Luo26Remarks}. The result
follows by base change, since the universal property gives
\[
        R_{\rhobar,S}^{\OO}\simeq
        R_{\rhobar,S}^{W(k)}\htens_{W(k)}\OO .\qedhere
\]
\end{proof}
\clearpage
\appendix

\section{The initial automorphic representation at two}\label{sec:dyadic}

We prove the assertion deferred in \S\ref{subsec:seed}.
Qian's potential automorphy theorem \cite{Qia23} assumes that the
coefficient prime is odd. We use his family at two and at an
auxiliary odd prime \(\ell\). The projective isomorphisms at the
two coefficient primes must respect the residual pairings. We also prescribe
monodromy at a prime distinct from \(2\) and \(\ell\).

\begin{proposition}\label{prop:dyadic}
For \(p=2\) the conclusions of Proposition~\ref{prop:seed}
hold, with \(E_*/E_0\) linearly disjoint from any given
finite extension of \(E_0\).
\end{proposition}

Here \(N=2m+1\ge5\), \(E_0=K_0(i)\), \(F_0=E_0^+\).
Denote the given residual polarized representation on \(G_{F_0}\)
by \(\bar s_2\). In particular its matrix part on \(G_{E_0}\)
is the reduction of \(V\oplus\triv\oplus(V^c)^\vee\).
Include in the avoidance field the finite data for
Lemma~\ref{lem:avoid} applied to \(W_1\) and take a normal
closure over \(\Q\). We may extend the residual coefficients,
initially contained in \(\F_{2^s}\) for some \(s\geq1\).

We prove Proposition~\ref{prop:dyadic} in five steps. We first
choose the degree of the pencil and compute the weights on its
Fermat fibre. The joint geometric image determines the components
of the cover parametrizing the two projective isomorphisms.
We show that one component meets every real condition, specialize
on it and apply potential automorphy at \(\ell\). A final twist
at two restores the prescribed weights and pairing.

\subsection{Step 1. Choice of degree and the integral systems}

Since \(N\) is odd, take an even multiple \(D\) of \(s\) with
\(N(2^s-1)\mid 2^D-1\). By Lemma~\ref{lem:primitive-pair}
we may take \(d_0\) to be an arbitrarily large multiple of
\(D\) and choose primes \(q_0,q_1\) with
\(\ord_{q_0}(2)=d_0\) and \(\ord_{q_1}(2)=2d_0\).
Put \(M=q_0q_1\). The primes are distinct and both exceed
\(d_0\). Take \(d_0\) large enough that \(M>100N+100\),
both primes are greater than \(N\) and both are unramified
in the avoidance field. We have
\begin{equation}\label{eq:degree}
     k_2=\F_2(\bar\zeta_M)=\F_{2^{2d_0}},\qquad
     -2^{d_0}\not\equiv1\pmod M,\qquad
     \F_{2^s}^\times\subset(k_2^\times)^N .
\end{equation}
Here \(\bar\zeta_M\) is the reduction of \(\zeta_M\) at a fixed
prime above \(2\). The order of \(2\) modulo \(M\) is
\(\mathrm{lcm}(d_0,2d_0)=2d_0\), whereas \(2^{d_0}=1\bmod q_0\).
For the last inclusion, \(N(2^s-1)\) divides \(2^{2d_0}-1\).
The subgroup of \(N\)-th powers in the cyclic group \(k_2^\times\)
therefore has order divisible by \(2^s-1\).
Let \(E_1=E_0(\zeta_M)\) and \(F_1=E_1^+\).
The intersection of \(\Q(\zeta_M)\) with the avoidance field is
unramified at \(q_0\) and \(q_1\). The two inertia groups generate
\(\Gal(\Q(\zeta_M)/\Q)\), so this intersection is \(\Q\).
Thus the base change preserves the avoidance condition.

Write \(\PP^j\) for projective \(j\)-space. We use the Dwork family
\[
 \sum_{i=1}^{M}X_i^M=Mt\prod_{i=1}^{M}X_i
 \quad\text{in }\PP^{M-1},\qquad
           t\in T=\PP^1\setminus(\mu_M\cup\{\infty\}).
\]
In this appendix \(T\) denotes the parameter curve and \(S\)
below is a set of residues modulo \(M\).
The group
\[
       H_0=\{(\xi_i)\in\mu_M^M:\textstyle\prod_i \xi_i=1\}
/\mu_M
\]
acts by \(X_i\mapsto \xi_i X_i\) on the smooth projective
family over \(E_1\), with the diagonal copy of \(\mu_M\)
acting trivially. In
\(\Z/M\) set
\[
      S=\{1,2,M-3\}\ \cup\
                 \{(M-N+4)/2,\ldots,(M+N-4)/2\}.
\]
The second set consists of consecutive integers. Thus
\(|S|=N\), \(0\notin S\), and \(\sum_{b\in S} b=0\bmod M\).
Take as exponents \(a_i\) the nonzero residues outside
\(-S\), each once, and \(N+1\) zeroes. They sum to zero
modulo \(M\). Use the character \(\prod_i \xi_i^{a_i}\)
of \(H_0\). This is the odd-rank character of
\cite{Qia23}, where the rank and degree are denoted by \(n,N\).
The multiplicative stabilizer of \(S\) in \((\Z/M)^\times\) is
trivial. Indeed, a multiplier preserving \(S\) belongs to \(S\)
since \(1\in S\).
Neither \(2\) nor \(-3\) works, as seen on multiplying \(2\).
For a multiplier in the middle interval its product with
\((M+1)/2\in S\) lies within \(N\) of \(M/4\) or \(3M/4\)
in least nonnegative residues. This too is impossible.

For \(a=2\) and for an auxiliary prime \(a=\ell\equiv1\bmod M\)
to be chosen, take the character part of middle \'etale cohomology in
degree \(M-2\), with coefficients in the integers of
\(\Q_a(\zeta_M)\) for a fixed embedding. Denote its integral
local system by \(\mathscr V_a\), its reduction by
\(\ol{\mathscr V}_a\). A further subscript \(t\) denotes the
stalk at a geometric point above the parameter \(t\), with
the action of the absolute Galois group of the field of
definition of the parameter. These systems have rank \(N\).
We give the rank and weight calculation below. The
integral construction at \(2\) follows directly on the
characteristic-zero base. Integral middle cohomology of a
smooth complex hypersurface is torsion-free by the integral
Lefschetz hyperplane theorem in homology one degree lower and
the universal coefficient theorem. Comparison and smooth
proper base change give the integral lattices, and the
character projector is integral because the group order is
odd and prime to \(\ell\). In particular the lattice at
\(2\) is constructed before any inversion of \(2\).
Poincar\'e duality gives a perfect pairing with the inverse
character summand.

These two local systems yield polarized representations of
\(\pi_1(T/F_1)\), where the notation denotes the arithmetic
\'etale fundamental group of the curve over \(F_1\), with subgroup
\(\pi_1(T/E_1)\). The geometric group is the
kernel of the projection to \(G_{F_1}\). To see the polarization, use the rational base point
\(0\) and a complex conjugation \(c\). On the full cohomology
the cup product pairing \(\langle\, ,\,\rangle\) is alternating with multiplier \(\eps_a^{2-M}\).
The nonidentity CM coset interchanges the two character parts,
since it inverts \(\mu_M\) on the geometric automorphisms,
with the coefficient ring held constant. Hence
\[
                  B_c(v,w)=\langle v,cw\rangle
\]
is a perfect symmetric pairing on the selected summand, by
oddness of \(M-2\) and \(\eps_a^{2-M}(c)=-1\).
Its inverse matrix is \(P_c\) in \eqref{eq:polar} with
multiplier \(\eps_a^{2-M}\). This gives the polarized
representation integrally, and hence also after reduction.

\paragraph{The Fermat fibre.}
At zero the larger group \(\mu_M^M/\mu_M\) acts. Extensions
of our character to it are represented by the tuples
\((a_i+b)_i\) for \(b\bmod M\). On primitive middle cohomology
a tuple gives a line if all its coordinates are nonzero, and
gives zero otherwise, by the Fermat hypersurface calculation
in \cite[Lemma 3.1 and its proof]{Kat09}. The nonzero tuples are
exactly those with \(b\in S\), giving the asserted rank.

Fix a primitive root \(\zeta_M\) on the base and write
\(\xi_M\) for its image in the coefficient field used to define
the character. For an embedding \(\tau\colon E_1\hookrightarrow\ol\Q_a\),
write \(\tau(\zeta_M)=\xi_M^w\) and put
\(u=w^{-1}\) in \((\Z/M)^\times\). Under pullback the
eigenvalue \(\xi_M^{a_i+b}\) is
\(\tau(\zeta_M)^{u(a_i+b)}\). Set
\(c_u=M^{-1}\sum_{b\in S}[ub]\), where \([x]\) denotes the
least nonnegative residue. By \cite[Lemma 3.1]{Kat09} the
Hodge type at \(\tau\) of the line indexed by \(b\) is
\((M-2-r,r)\), where
\begin{equation}\label{eq:fermattype}
 \begin{aligned}
 r&=M^{-1}\sum_i [u(a_i+b)]-1\\
  &=(M-3)/2+c_u-\#\{b'\in S:[ub']>[ub]\}.
 \end{aligned}
\end{equation}
Indeed the multiset of exponents is obtained from all residues
by deleting \(-S\) and adjoining \(N\) more zeroes. Subtract
\(\sum_{b'\in S}[u(b-b')]\) from \(M(M-1)/2\) and add \(N[ub]\).
This gives the second line. We have \(c_u\in\Z\) and
\(c_u+c_{-u}=N\). With our convention on \(\eps\) the
labelled weight is \(M-2-r\), the value of the first line of
\eqref{eq:fermattype} with \(u\) replaced by \(-u\), since
no coordinate of the tuple vanishes. The weights are therefore
consecutive, and their minima at conjugate embeddings add to
\(M-N-1\). The Hodge bundles of a smooth projective family in characteristic
zero commute with base change. On each of them the character
idempotent cuts out a direct summand of constant rank, since
\(T\) is geometrically connected. Apply the functorial
Hodge--Tate decomposition \cite[Corollary~1.8]{Sch13}
to a smooth fibre and then apply this idempotent. Thus the
same calculation gives the labelled weights at both coefficient
primes for every smooth fibre.

\subsection{Step 2. Geometric monodromy}\label{subsec:geomtwo}

\begin{lemma}\label{lem:dyadicimage}
The geometric image of \(\ol{\mathscr V}_2\) is
\(\SL_N(k_2)\). For all sufficiently large \(\ell\equiv1\bmod M\)
the joint geometric image of the two residual systems is
\(\SL_N(k_2)\times\SL_N(\F_\ell)\).
\end{lemma}

\begin{proof}
\firststep{Descent to the quotient of the parameter line}
Following \cite{Qia23}, descend along the power map
\(t\mapsto t'=t^M\) over \(\PP^1\setminus\{0,1,\infty\}\). Number the coordinates so
that \(a_M=0\). Replacing \(X_M\) by \(X'_M=tX_M\) realizes
the family there as the pullback of
\[
     \sum_{i<M} X_i^M+(t')^{-1}(X'_M)^M
               = M X'_M\prod_{i<M} X_i .
\]
The isomorphism respects the \(H_0\)-action, giving descent
for the integral local system. Fix a complex embedding taking
\(\zeta_M\) to \(e^{2\pi i/M}\). On the descended character
summand write \(B^{-1},C,A\) for the positive turns around
\(0,1,\infty\), with \(B^{-1}CA=1\). The turn at zero lifts
from \(t\) to \(\zeta_M t\). In the coordinate \(X'_M=tX_M\)
the identification on points multiplies \(X_M\) by
\(\zeta_M^{-1}\), so transport on cohomology is pullback by
multiplication by \(\zeta_M\). Specializing at zero on the
cover, we get the eigenvalue \(\zeta_M^b\) on the Fermat line
indexed by \(b\), since \(a_M=0\).

\proofstep{2}{The local monodromies}
We use \cite[Lemma~3.3]{Qia23} on the complex Betti fibre.
In the notation of \S3 of that paper the rank is \(N\), the
degree is \(M\), and one may take any odd auxiliary prime
larger than \(M\). Indeed \(N\ge5\) is odd, \(M>100N+100\),
and both prime factors of \(M\) exceed \(N\). The character
and the descent above are precisely those of loc.\ cit.,
up to permutation of the coordinates. We obtain
\[
 \det(X-B)=\prod_{b\in S}(X-\zeta_M^{-b}),\qquad
 \det(X-A)=(X-1)^N,\qquad
 \operatorname{rank}(C-1)=1 .
\]
In particular \(\det A=\det B=1\), by the sum of the elements
of \(S\). These are identities on the common Betti summand
over \(\Q(\zeta_M)\). The integral character projector over
\(\Z[\zeta_M,1/M]\) and comparison carry the two polynomials
and the vanishing of the \(2\times2\) minors of \(C-1\) to
both coefficient lattices.

Since \(B-A=(C-1)A\), its image is a line. The \(A\)-stable
span of this line is \(B\)-stable, and the induced operators
on the quotient coincide. Their characteristic polynomials
divide coprime polynomials, so the quotient is zero.
Thus \(A\) has a cyclic vector and a single unipotent block.
The same holds for \(A^M\) in characteristic zero, since
\(1+A+\cdots+A^{M-1}\) is invertible.

\proofstep{3}{Reduction at the two coefficient primes}
Reduce on the given cohomology lattices, at either coefficient
prime \(a=2,\ell\). Write \(A_a,B_a\) for the reductions.
Since \(a\nmid M\), reduction preserves the order of \(\zeta_M\).
Thus \(B_a\) has \(N\) distinct eigenvalues, none equal to \(1\),
and the characteristic polynomials of \(A_a,B_a\) are coprime. All
\(2\times2\) minors of \(B-A\) vanish integrally. Hence
\(B_a-A_a\) has rank one, as rank zero would contradict
coprimality. Thus \(\bar C_a=B_aA_a^{-1}\) is a transvection of
order \(a\). Indeed \(\bar C_a-1\) has rank one and square zero,
the latter by \(\det \bar C_a=1\).

The subgroup generated by \(A_a,B_a\) acts absolutely
irreducibly. Over an algebraic closure, an invariant subspace
annihilated by \(B_a-A_a\) is zero by coprimality. Any other
invariant subspace contains the image of \(B_a-A_a\). Applying
the first argument on the quotient proves the assertion.
Furthermore \(A_a\) has \(a\)-power order and \(B_a^M=1\).
Thus \(\bar C_a\) generates the group as a normal subgroup, since
the two generators have equal images and coprime orders in
the quotient by its normal closure.

\proofstep{4}{The two special linear groups}
We apply \cite[Theorem 1.4]{Ebe24}. At two, descent to a proper
subfield would imply \(2^i S=S\) for some \(0<i<2d_0\),
by the roots of \(B\), contradicting the stabilizer property
and the order of \(2\) modulo \(M\). The same reasoning
excludes a subfield subgroup enlarged by scalars. Indeed a
transvection has trace \(1\) in this odd dimension in
characteristic two. A scalar making a subfield matrix into
a transvection must therefore itself belong to that subfield,
and the transvections generate. A unitary group would
give \(-2^{d_0} S=S\), since the field conjugate of the
spectrum is its inverse. This contradicts \eqref{eq:degree}.
Odd dimension at least five and the size of the field
exclude the symplectic, orthogonal, symmetric and exceptional
cases in that classification. In the monomial case the group has
a quotient isomorphic to the symmetric group on \(N\) letters.
In this quotient \(B_2\) is trivial, since \((M,N!)=1\).
The quotient would be cyclic, a contradiction. This proves
that the image at two is \(\SL_N(k_2)\). At \(\ell\) the field
\(\F_\ell\) is prime of odd order and the dimension is odd
and at least five. The same classification gives
\(\SL_N(\F_\ell)\).

\proofstep{5}{The joint image after pullback}
The loop about \(1\) lies in the kernel of the winding map to \(\Z/M\)
defining the power cover. Its joint image is \((\bar C_2,\bar C_\ell)\).
Since the orders are coprime, its powers include both
\((\bar C_2,1)\) and \((1,\bar C_\ell)\). The kernel is normal in the
fundamental group of the three-punctured line, whose projections
onto the two special linear groups are surjective. The normal
generation just proved therefore puts each factor in the
image of the kernel. Filling in \(t=0\) preserves the image
since both systems extend across that point.
\end{proof}

\subsection{Step 3. A component of the isomorphism space}

Fix a non-CM elliptic curve \(\mathcal E/\Q\) and let
\(U_\ell=H^1_{\mathrm{\acute et}}(\mathcal E_{\ol\Q},\F_\ell)\).
Thus \(\det U_\ell=\bar\eps_\ell^{-1}\). Choose
\(\ell\equiv1\bmod M\) large enough for
Lemma~\ref{lem:dyadicimage}, with
\(\ell>\max\{2(N+1),[E_1:\Q]+1\}\).
By \cite{Ser72} we may also require that \(U_\ell\)
have image \(\GL_2(\F_\ell)\). The subgroup
\(H=U_\ell(G_{E_1})\) has index at most \([E_1:\Q]\).
Its determinant is nontrivial, since the kernel of the
determinant has index \(\ell-1\). In particular
\(\zeta_\ell\notin E_1\). Every element of order \(\ell\)
acts trivially on the cosets of \(H\), since there are
fewer than \(\ell\) cosets. Thus \(H\) contains both
unipotent root subgroups, which generate \(\SL_2(\F_\ell)\).
Taking the kernel of the determinant gives
\(U_\ell(G_{E_1(\mu_\ell)})=\SL_2(\F_\ell)\).

The \((N-1)\)-st symmetric power \(D=\Sym^{N-1}U_\ell\) of \(\GalQ\)
admits an invertible symmetric matrix \(J\) satisfying
\[
            D(g)J\,{}^tD(g)=\bar\eps_\ell^{1-N}(g)J .
\]
Use the invariant pairing on the even symmetric power
of a two-dimensional space, where \((N-1)!\) is invertible.
Take \(\bar s_\ell\) on \(G_{F_1}\) with matrix part
\(D|_{G_{E_1}}\), multiplier
\(\delta_{E_1/F_1}\bar\eps_\ell^{1-N}\) and symmetric
matrix \(D(c)J\) at \(c\). Write \(k_\ell=\F_\ell\).
For \(a=2,\ell\), pull back \(\bar s_a\) to
\(\pi_1(T/F_1)\). We seek simultaneous projective
isomorphisms with \(\ol{\mathscr V}_a\) including the data
at \(c\).

More precisely, project \(\ol{\mathscr V}_a\) and \(\bar s_a\)
to \(\PGL_N(k_a)\rtimes\langle j\rangle\), where \(j\)
acts by inverse transpose. Denote their projections by
\(d_a\) and \(s_a\), respectively. Let \(\gamma\in\pi_1(T/F_1)\)
act on \(\PGL_N(k_a)\) by
\[
                    g\longmapsto d_a(\gamma)g s_a(\gamma)^{-1}.
\]
This preserves the identity coset of the semidirect product
since the two component characters coincide. Take the finite
\'etale cover of \(T/F_1\) attached to the product of these
two sets under the fibre functor \cite[\S7]{SGA1}.
Both \(\bar s_a\) are trivial on the geometric fundamental group. By Lemma~\ref{lem:dyadicimage}, the geometric orbits are
therefore the orbits of the two special linear groups acting
independently by left multiplication. The determinants identify
the set of geometric components with
\[
        C_2\times C_\ell,\qquad
        C_a=k_a^\times/(k_a^\times)^N .
\]

The group \(G_{E_1}\) acts trivially on these components.
We verify this at \(0\) since the geometric determinants are
trivial. Take a prime of \(E_1\) of good reduction away from \(2\ell M\),
with odd residue cardinality \(Q\). For geometric
Frobenius \(\Frob\) at this prime, write \(\Delta=\det(\mathscr V_{a,0}(\Frob))\).
We show that \(\Delta\) is an \(N\)-th power in
\(\Q_a(\zeta_M)\). We include the calculation to keep track of
the field of definition of the root, cf.\ \cite{Qia23}.
Fix a nontrivial additive character \(\psi\) of \(\F_Q\), set
\(\chi_M(y)=y^{(Q-1)/M}\) with a compatible identification
of roots of unity, and use
\[
                   g(j)=-\sum_{y\ne0}\chi_M(y)^j\psi(y).
\]
Here \(M\mid Q-1\) because reduction is injective on \(\mu_M\).
The full diagonal action on the Fermat fibre therefore commutes
with Frobenius. For the line indexed by \(b\), put \(u_i=a_i+b\)
and let diagonals act on cohomology by pullback. The Lefschetz
formula \cite[Theorem~1.1]{Hoy14} and the character idempotent give the alternating
trace on this character as
\[
 \frac{1}{M^M}\sum_{\boldsymbol\zeta\in\mu_M^M}
      \Big(\prod_i\zeta_i^{-u_i}\Big)
      \#\operatorname{Fix}(\boldsymbol\zeta\circ\Phi_Q),
\]
where \(\Phi_Q\) raises coordinates to the \(Q\)-th power.
The fixed points have multiplicity one since the differential
of \(\Phi_Q\) is zero.
Each fixed projective point has \(Q-1\) nonzero representatives
on the cone satisfying \(\zeta_i x_i^Q=x_i\). Contributions
with some \(x_i=0\) disappear on averaging since \(u_i\ne0\).
Otherwise \(y_i=x_i^M\in\F_Q^\times\) and
\(\zeta_i=\chi_M(y_i)^{-1}\). The \(M\) choices in each coordinate
cancel the denominator of the average over \(\mu_M^M\), the
common scalars acting trivially. Thus the alternating trace is
\[
 \frac{1}{Q-1}
    \sum_{\substack{y_i\ne0\\\sum_i y_i=0}}\prod_i\chi_M(y_i)^{u_i}
      =\frac{(-1)^M}Q\prod_i g(u_i).
\]
The equality follows by additive orthogonality. The frequency
zero contributes zero and the nonzero frequencies contribute
equally since \(\sum_i u_i=0\bmod M\). Only middle cohomology
contributes to this nontrivial character, with sign
\((-1)^{M-2}\). This proves the single-line formula.
The same orthogonality calculation, now with the \(N\)
exponents \(b\in S\), gives
\[
 C_Q:=\prod_{b\in S}g(b)=
 \frac{(-1)^NQ}{Q-1}
 \sum_{\substack{y_b\ne0\\\sum_b y_b=0}}
            \prod_{b\in S}\chi_M(y_b)^b\ \in\ \Q_a(\zeta_M).
\]
Here we used \(\sum_{b\in S} b=0\bmod M\). Put \(g(0)=1\),
as also follows from the definition. Multiplying the single-line
formula and accounting for the exponents removed from the full
list gives
\[
 Q^N\Delta\prod_{b,b'\in S}g(b-b')
       =\Big(C_Q\prod_{u\bmod M}g(u)\Big)^N.
\]
Square this identity and reverse the arguments in one copy of
each product. Since \(g(u)g(-u)=Q\) for \(u\ne0\), by the Gauss
sum identity and \(\chi_M(-1)=1\), we obtain
\begin{equation}\label{eq:gauss}
             \Delta^2=(C_Q^2 Q^{M-N-2})^N .
\end{equation}
The class of \(\Delta\) modulo \(N\)-th powers in
\(\Q_a(\zeta_M)^\times\) is killed by both \(2\) and \(N\).
It is therefore trivial. Since \(\Delta\) is a unit, an
\(N\)-th root is a unit as well and reduces to a root in \(k_a\).

The determinant of the target at two is an \(N\)-th power
by \eqref{eq:degree}. At \(\ell\) this holds by taking
determinants in the similitude identity for \(D\) and using
oddness of \(N\) again. Chebotarev now proves the assertion.

At every real prime there is a real point over \(0\) on
the product cover. Indeed the fixed point condition at a
complex conjugation is that the two symmetric matrices
in \eqref{eq:polar} be carried to each other up to scalar
by \(g\). This follows by taking the action
\(g\mapsto P_d\,{}^tg^{-1}P_s^{-1}\). Here \(P_d,P_s\) are
the pairing matrices at that complex conjugation for the two
projective representations, taken up to scalar. We give a
common argument over both finite fields. In odd
dimension a nonsingular symmetric bilinear form \(B\) cannot
be alternating, since a nonsingular alternating space is a
sum of planes. We claim that \(B\) has a diagonal matrix
\(\operatorname{diag}(1,\ldots,1,t)\). More generally this
holds in any dimension for a nonsingular nonalternating
symmetric form over a finite field.

Indeed, in dimension at least two, take \(v\) of norm
\(a=B(v,v)\ne0\). If \(v^\perp\) is alternating, choose
\(z,w\in v^\perp\) with \(B(z,w)=-a\), possible by
nondegeneracy of the complement. Then \(v+z,v+w\) are
orthogonal and both have norm \(a\). Thus in all cases we
have an orthogonal pair with nonzero norms \(a,b\).
On this plane choose \(x,y\) with \(ax^2+by^2=1\).
Such a pair exists since each of the two sets of values
\(ax^2\) and \(1-by^2\) has more than half the elements
of the field. The vector of coordinates \((x,y)\) has norm
one, and its orthogonal complement contains the vector
\((by,-ax)\) of norm \(ab\). We can therefore apply induction
to this complement. The assertion in dimension one is
immediate. Finally, scaling one form to match the determinant
square class of the other is possible in odd dimension.
The two last entries then differ by a square, proving the
required projective congruence.

On \(C_a\) complex conjugation has the form
\(x\mapsto D_a/x\), where \(D_a\) is the class of
\(\det(P_d)/\det(P_s)\) in \(C_a\). The equation \(x^2=D_a\) has exactly one solution in \(C_a\)
since \(|C_a|\) is odd. As the action factors through
\(\Gal(E_1/F_1)\), this solution is independent of the real
prime of \(F_1\). The real points just constructed therefore
all lie on the same geometric component. It descends to a smooth
geometrically connected curve \(T'/F_1\), finite \'etale
and surjective over \(T\).

\subsection{Step 4. Specialization and change of coefficient prime}

Choose a prime \(\ell_*\) away from \(2\ell M\) and the
original ramification. Use \cite[Proposition 3.1.1]{BLGGT14}
on \(T'\), taking both base fields there equal to \(F_1\).
Keep all real primes real. At all primes above \(2,\ell_*\)
require \(v(t)<0\), where \(v(t)=\ord_v(t)\), and at those above \(\ell\) require
\(v(t)>0\). At each such finite prime choose a parameter
with the required valuation and a geometric point of \(T'\)
above it. Pass to a finite local Galois extension defining
this point. The inverse image of the valuation condition
is a nonempty Galois-stable open set. In the avoidance field
include \(E_1\), the original avoidance data, the field
cut out by \(U_\ell\) and \(\mu_\ell\), taking Galois closure.
This gives a totally real extension \(F_2/F_1\) and a point
of \(T'(F_2)\) with parameter \(t\). Put \(E_2=E_1F_2\).
By disjointness, \(\zeta_\ell\notin E_2\) and the image
of \(U_\ell\) on \(G_{E_2(\mu_\ell)}\) still contains
\(\SL_2(\F_\ell)\).

At the point obtained above choose linear representatives
of the two projective isomorphisms. In these bases
\begin{equation}\label{eq:projective}
      \ol{\mathscr V}_{a,t}|_{G_{E_2}}
              =\bar\tau_a\cdot\bar s_a|_{G_{E_2}}
                   \quad(a=2,\ell)
\end{equation}
on matrix parts for continuous characters \(\bar\tau_a\).
The point on the cover also identifies the two lines of
pairing matrices at \(c\). This last assertion uses descent
to \(F_2\).

Write \(R_a\) for the characteristic-zero fibre of
\(\mathscr V_a\) at this parameter. The representation
\(R_\ell\) is totally odd polarized with multiplier
\(\eps_\ell^{2-M}\). It is unramified almost everywhere
and at all primes above \(\ell\) it is crystalline, regular
and ordinary. Fix \(v\mid\ell\) and write \(q_v=\ell^{f_v}\)
for the residue cardinality, with \(f_v\) the residue degree. Since \(\ell\equiv1\bmod M\),
the embeddings at \(v\) agree on \(\Q(\zeta_M)\).
Write \(b,b+1,\ldots,b+N-1\) for the weights there.
At the Fermat point the full diagonal group is defined
over \(\Q_\ell\) and its characters take values in
\(\Q_\ell\). The \(N\) lines above our character are
therefore crystalline characters over \(\Q_\ell\).
By weak admissibility their slopes are \(b,\ldots,b+N-1\),
with the same normalization after base change to \(E_{2,v}\)
using \(\varphi^{f_v}\) and \(v_\ell(q_v)=f_v\).

Since \(v(t)>0\) and \(\ell\nmid M\), the chosen fibre
and the Fermat fibre have smooth proper models with identical
special fibre and identical \(H_0\)-action there. By functorial
crystalline comparison \cite{Tsu99}, their isocrystals on
the character part are isomorphic. For the lift we know
the labelled weights independently from \eqref{eq:fermattype}.
After twisting by \(\eps_\ell^b\), both slopes and weights
are \(0,\ldots,N-1\). The argument of Lemma~\ref{lem:order}
gives weak admissibility of every initial slope subobject
and hence the ordinary flag. Undoing the twist preserves
ordinarity, which implies potential diagonalizability by
\cite[Lemma 1.4.3(1)]{BLGGT14}. By \eqref{eq:projective}
its reduction on \(G_{E_2(\mu_\ell)}\) is absolutely
irreducible, since the symmetric power of degree
\(N-1<\ell\) is absolutely irreducible on
\(\SL_2(\F_\ell)\). Indeed invariance under the two opposite
unipotent subgroups implies invariance under the coefficients
of their polynomial actions, by interpolation of degree
\(N-1<\ell\). In any nonzero binary form, extract the highest
nonzero coefficient in the translation variable to obtain a
pure power. Translation in the other direction and invertibility
of the binomial coefficients give every monomial.
We can thus apply
\cite[Theorem 4.5.1]{BLGGT14} with both initial CM fields
equal to \(E_2\), since the bound on constituent dimensions
there is at most \(N\). We obtain a CM extension \(E_*/E_2\)
and a regular algebraic polarized cuspidal \(\pi_D\) over
\(E_*\) with \(r_\ell(\pi_D)\simeq R_\ell|_{G_{E_*}}\).
Include in this last avoidance field the compositum with
all preceding avoidance data. By the tower law \(E_*/E_0\)
is disjoint from the given extension, and \(E_*=E_*^+(i)\).

At a prime over \(q=2\) or \(\ell_*\), the monodromy of
\(R_\ell\) has a single block. For clarity, the
specialization argument of \cite[proof of Lemma 1.15,
pp.~793--794]{HSBT10} applies here as follows. With
\(W=W(\ol{\F}_q)\) denoting the Witt ring and \(z=1/t\), the local system is
lisse over \(W[[z]][1/z]\), since \(q\nmid M\ell\) and
\(1-z^M\) is a unit. The fundamental group diagram there
maps the geometric inertia at \(z=0\) onto its prime-to-\(q\)
quotient, the fundamental group of this punctured base.
For the integral normalization of \(v\), specialization acts
on tame inertia by multiplication by \(v(z)>0\). Indeed, write
\(z=u\varpi^{v(z)}\), with \(\varpi\) a local uniformizer and
\(u\) a unit. For every \(d\) prime to \(q\), the unit has a
\(d\)-th root over the maximal unramified extension by Hensel's
lemma. On the cover obtained by adjoining \(z^{1/d}\), inertia
therefore acts through the \(v(z)\)-th power of its action on
\(\varpi^{1/d}\).
The geometric monodromy is a power \(A^M\) of the matrix
in \S\ref{subsec:geomtwo}, up to orientation. Thus its
logarithm has nilpotency index \(N\). Its unipotent action
factors through the \(\Z_\ell\) coordinate, where the
additional multiplication by \(v(z)\) preserves that
index. This proves the assertion including at two.

Local-global compatibility
\cite[Theorem 2.1.1(2)]{BLGGT14} gives Steinberg twists
of \(\pi_D\) at all these primes. At the good primes the
two realizations \(R_\ell,R_2\) are compatible for embeddings
agreeing on \(\Q(\zeta_M)\). Indeed the traces of powers of
Frobenius composed with each diagonal automorphism are
independent of the coefficient prime by the Lefschetz
trace formula \cite[Theorem~1.1]{Hoy14}. One subtracts the
powers of the hyperplane class outside the middle degree
\cite[proof of Theorem~8.1]{Del74}
and applies the character projector. Consequently
\[
               (R_2|_{G_{E_*}})^{\sspart}\simeq r_2(\pi_D)
\]
by Chebotarev and Brauer--Nesbitt. Now use the same
local-global compatibility at \(\ell_*\) with coefficients at
two. The right hand side has monodromy of index \(N\),
so has no nontrivial direct sum decomposition even over an
algebraic closure. The full \(R_2|_{G_{E_*}}\) is therefore
absolutely irreducible, and its original integral model
with pairing is available.

\subsection{Step 5. Matching the weight and the polarization}

The weights of \(R_2\) at an embedding \(\tau\) are
\(a_\tau,\ldots,a_\tau+N-1\) for some integer \(a_\tau\).
This follows from \eqref{eq:fermattype} and de Rham comparison
applied to the character projector. From the polarization,
\[
                      a_\tau+a_{\tau c}=M-N-1 .
\]
Work over \(E_*\) and take the \(2\)-adic realization
\(\lambda_0\) of an algebraic Hecke character of weights
\(-a_\tau\), with the conventions of \cite[Appendix A.2]{BLGGT14}.
To verify existence, put \(P(x)=\prod_\tau\tau(x)^{-a_\tau}\).
It suffices to show that \(P\) is trivial on the units congruent
to \(1\) modulo a suitable ideal. Write \(w\) for the number of
roots of unity in \(E_*\). For any unit \(u\), all conjugates of \(u/u^c\)
have absolute value one. Its positive powers are algebraic
integers of bounded degree with bounded conjugates, so two
coincide. Thus \(u^w=(u^c)^w\). The constant conjugate
sum of the exponents gives
\[
       P(u)P(u^c)=\mathrm N_{E_*/\Q}(u)^{\,N+1-M}=1 .
\]
In particular \(P(u)^{2w}=1\). Choose a rational prime
\(q>4w\). For \(u\equiv1\bmod q\mathcal O_{E_*}\), the
value \(P(u)\) reduces to \(1\) at a prime above \(q\)
in the normal closure. Reduction is injective on roots of
unity of order prime to \(q\), so \(P(u)=1\).
The monomial therefore defines a character of the principal
ray subgroup. Extend it to the ideals prime to the modulus
using divisibility of \(\ol\Q^\times\). The ray class group
is finite, so only finitely many roots have to be chosen.

Restrict \(\bar\tau_2\) to \(G_{E_*}\) and let
\(\lambda_1\) be \(\lambda_0\) times the inverse of
the Teichm\"uller lift of \(\bar\tau_2\bar\lambda_0\).
Lift the basis change in \eqref{eq:projective} to the
valuation ring. Then \(R_2\lambda_1\) has the desired
reduction and weights \(0,\ldots,N-1\). Set
\[
      W=R_2\lambda_1\eps^m,\qquad
      \theta=\eps^{N+1-M}\lambda_1\lambda_1^c,\qquad
      \chi=\det W .
\]
The pairing matrix gives \(W^c\simeq W^\vee\theta\).
By the central character formula for \(r_2(\pi_D)\) and
the description of the twists, \(\chi\) is the realization
of an algebraic Hecke character. Its weight at every embedding
is \(\sum_{j=0}^{N-1}(j-m)=0\), so the ideal character
factors through a ray class group. Hence \(\chi\) has
finite order. Taking determinants gives
\(\theta^N=\chi\chi^c\), so \(\theta\) also has finite order.

To determine its reduction, recall that \(\bar\eps=1\)
at two. The projective matching identifies the residual
matrices on \(G_{E_*}\) after the twist and identifies
the two lines of pairing matrices at \(c\). Comparing
\eqref{eq:polar} for the two systems, we can cancel the
nonzero scalar relating their pairing matrices. The target
multiplier on \(G_{E_*}\) is trivial, whence
\(\bar\theta=1\). Thus \(\theta\) has \(2\)-power order,
since a principal unit of odd finite order is trivial.

Write \(k\) for the residue field after the finite coefficient
extensions used to define \(W\) and its pairing. Choose a
multiple \(b\) of \(\#k-1\) with
\(Nb\equiv1\bmod\ord(\theta)\), where \(\ord(\theta)\) denotes
the order of \(\theta\). Such a choice is possible because
\(N(\#k-1)\) is odd and \(\ord(\theta)\) is a power of two. Then \(\chi^{-b}\) reduces to the
trivial character and
\(\theta(\chi\chi^c)^{-b}=1\).

Let \(\pi_*\) be the twist of \(\pi_D\) corresponding to
\(\lambda_1\chi^{-b}\). It is cuspidal of weight zero
and conjugate self-dual by the identity
\(r_2(\pi_*)^c\simeq r_2(\pi_*)^\vee\eps^{1-N}\) and
strong multiplicity one. The Steinberg twists persist.
The perfect integral pairing for \(r_2(\pi_*)\eps^m\)
can be rescaled by a unit to give the prescribed residual
matrix at \(c\), by the projective matching. With multiplier
\(\delta_{E_*/F_*}\) it gives the required polarized model.
Together with Lemmas~\ref{lem:avoid} and
\ref{lem:singleblock} this proves Proposition~\ref{prop:dyadic}.
\hfill\(\square\)

\begingroup
\rightskip=0pt plus 2em\relax
\linespread{0.93}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup
\end{document}